\documentclass[a4paper,leqno]{amsart}
\ifdefined\pdfinfoomitdate\pdfinfoomitdate=1\fi
\ifdefined\pdftrailerid\pdftrailerid{}\fi
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,booktabs,microtype,needspace}
\usepackage[a4paper,textwidth=151mm,textheight=235mm,headsep=16pt,headheight=14pt,centering]{geometry}
\usepackage[unicode,bookmarksnumbered,hidelinks]{hyperref}
\hypersetup{pdftitle={Two primes and three powers of two},pdfsubject={Linnik--Goldbach problem},pdfkeywords={Goldbach problem, circle method, linear sieve, exponential sums over primes}}
\newtheorem{theorem}{Theorem}
\newtheorem{prop}{Proposition}
\newtheorem{lemma}{Lemma}
\numberwithin{equation}{section}
\newcommand{\R}{\mathbb R}
\newcommand{\T}{\mathbb T}
\newcommand{\Z}{\mathbb Z}
\newcommand{\E}{\mathbb E}
\newcommand{\ep}{\varepsilon}
\newcommand{\1}{\mathbf 1}
\newcommand{\dd}{\,\mathrm d}
\newcommand{\eul}{\gamma_{\!E}}
\newcommand{\cA}{\mathcal A}
\newcommand{\cB}{\mathcal B}
\newcommand{\cR}{\mathcal R}
\newcommand{\cU}{\mathcal U}
\newcommand{\cD}{\mathcal D}
\newcommand{\SSQ}{\mathfrak S_Q}
\newcommand{\pmin}{P^{-}}
\newcommand{\pmax}{P^{+}}
\newcommand{\av}[2]{\left\langle #1\right\rangle_{#2}}
\newcommand{\mR}{\operatorname{Re}}
\renewcommand{\Im}{\operatorname{Im}}
\newcommand{\meas}{\operatorname{meas}}
\newcommand{\sgn}{\operatorname{sgn}}
\newcommand{\arcosh}{\operatorname{arcosh}}
\newcommand{\arxiv}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{doi:\nolinkurl{#1}}}
\newcommand{\file}[1]{\texttt{#1}}
\newcommand{\subhead}[1]{\par\medskip\noindent\textit{#1.}\enspace}
\allowdisplaybreaks[1]
\theoremstyle{remark}
\newtheorem*{remark}{Remark}

\newcommand{\github}[2][]{%
  \href{https://github.com/#2#1}{GitHub:\,\nolinkurl{#2}}}

\begin{document}

\title[Two primes and three powers of two]{Two primes and three powers of two}

\author{Aolin Han}

\address{Aolin Han, Mathematical Research Center, Shandong University, Jinan, Shandong 250100, China}

\email{alhan@mail.sdu.edu.cn}

\date{December 20, 2026}



\begin{abstract}
Assuming the generalized Riemann hypothesis for Dirichlet $L$-functions, we
prove that every sufficiently large even integer $N$ can be written as the
sum of two distinct odd primes and three distinct positive powers of two.
More precisely, let $r_3^*(N)$ denote the number of ordered representations
of $N$ as the sum of two distinct odd primes exceeding $N/(\log N)^{10}$
and three distinct powers $2^\nu\le N/(\log N)^{20}$ ($\nu\ge1$). Then
$10^{-6}NL^3/(\log N)^2<r_3^*(N)\le CN\log N$, where
$L=\lfloor\log_2\,(N/(\log N)^{20})\rfloor$ and $C>0$ is an absolute
constant. In particular, $r_3^*(N)\asymp N\log N$.
\end{abstract}

\maketitle

\section{Introduction}\label{intro}

In his classic papers of 1951 and 1953, Linnik \cite{L1,L2} studied
representations of a large even integer $N$ in the form
\begin{equation}\label{problem}
 N=p_1+p_2+2^{\nu_1}+\cdots+2^{\nu_k},
\end{equation}
where $p_1,p_2$ are primes and $\nu_1,\ldots,\nu_k$ are positive integers.
Because sums of $k$ powers of two up to $N$ form a sparse set of size only
$O((\log N)^k)$, the equation \eqref{problem} serves as a close
approximation to Goldbach's problem. Linnik proved that some fixed integer
$k$ suffices for all sufficiently large even $N$, first under the
generalized Riemann hypothesis for Dirichlet $L$-functions (GRH) and
subsequently unconditionally. Gallagher \cite{G} later gave a simpler proof
and obtained an asymptotic formula of order $N(\log_2 N)^k/(\log N)^2$ as
$k$ increases. Related problems in which primes are replaced by higher
powers of primes have also been extensively studied: see Liu, Liu and Zhan
\cite{LLZ1,LLZ2}, Liu and Liu \cite{LL00}, and Liu and L\"u \cite{LLu}
(establishing $165$ powers of $2$) for sums of four squares of primes, as
well as Liu and Liu \cite{LL01} for sums of eight cubes of primes.

Neither Linnik nor Gallagher computed an explicit admissible value for $k$
in \eqref{problem}. The first numerical bounds were established in 1998 by
Liu, Liu and Wang, who obtained $k=770$ under GRH \cite{LLW1} and $k=54000$
unconditionally \cite{LLW2}, and shortly thereafter lowered the conditional
bound to $k=200$ \cite{LLW}. Major further reductions were achieved by
Heath-Brown and Puchta
\cite{HBP}, Pintz and Ruzsa \cite{PR1,PR2}, and Johnston and Trudgian
\cite{JT}. More recently, the weighted estimates of Li and Liu
\cite[Theorems 1.1 and 1.2]{LL} yielded $k=6$ unconditionally and $k=5$
under GRH, after which Droll \cite{D4} established $k=4$ under GRH. 
For three powers of two, the conditional treatment in \cite{EH3} assumes
both GRH and the Elliott--Halberstam conjecture; while finalizing the
present paper, we noticed that a Lean~4 formalization establishing the
existence of representations for $k=3$ under GRH had just been posted on the Open Conjecture Platform
\cite{OCP}. Our work was carried out independently.

In this paper we determine, under GRH, the exact order of magnitude of the
number of representations in \eqref{problem} for $k=3$, even when the
powers of two are confined to a range negligible compared with the primes
and all five summands are required to be distinct. Throughout, the letter
$p$ in sums and products is reserved for primes, $\log$ denotes the natural
logarithm, and
$\log_2 x=(\log x)/\log 2$. Put
\begin{equation}\label{range}
 I=I_N=\bigl(N(\log N)^{-10},\,N\bigr],\qquad
 L=\bigl\lfloor\log_2\,\bigl(N(\log N)^{-20}\bigr)\bigr\rfloor ,
\end{equation}
and let $r_3^*(N)$ count the ordered five-tuples
$(p_1,p_2,\nu_1,\nu_2,\nu_3)$ satisfying \eqref{problem} with $k=3$, where
$p_1,p_2$ are odd primes and
\[
 p_1,p_2\in I,\quad p_1\ne p_2,\qquad
 1\le\nu_j\le L,\quad \nu_i\ne\nu_j\quad(i\ne j).
\]
\needspace{4\baselineskip}
\noindent Our main result is as follows.

\begin{theorem}\label{mainthm}
Assume the generalized Riemann hypothesis for
Dirichlet $L$-functions. There exist an absolute constant $C>0$ and a positive
integer $N_0$ such that, for every even integer $N\ge N_0$,
\begin{equation}\label{mainbound}
 r_3^*(N)>10^{-6}\frac{NL^3}{(\log N)^2}
\end{equation}
and
\[
 10^{-6}N\log N<r_3^*(N)\le C N\log N .
\]
\end{theorem}

\begin{remark}
In particular, $r_3^*(N)\asymp N\log N$, even though every counted
representation satisfies
\[
 2^{\nu_1}+2^{\nu_2}+2^{\nu_3}\le\frac{3N}{(\log N)^{20}}
 =o\bigl(\min(p_1,p_2)\bigr).
\]
Since each unordered solution with $p_1<p_2$ and $\nu_1<\nu_2<\nu_3$
corresponds to $2!\,3!=12$ ordered five-tuples counted by $r_3^*(N)$, the
number of such unordered representations likewise has exact order of
magnitude $N\log N$.
\end{remark}

To place our argument in context, let $e(x)=\exp(2\pi i x)$ and put
\[
 S_0(\alpha)=\sum_{p\in I}e(p\alpha),\qquad
 z(\alpha)=\frac1L\sum_{\nu=1}^{L}e(2^\nu\alpha).
\]
If repetitions among the primes or exponents are allowed, the number of
solutions of \eqref{problem} with $p_i\in I$ and $1\le\nu_j\le L$, divided
by $L^k$, is equal to
\[
 \int_0^1 S_0(\alpha)^2\,z(\alpha)^k\,e(-N\alpha)\dd\alpha .
\]
For $k\ge2$ and $r\ge0$, the absolute value of the contribution from
any measurable subset of $[0,1]$ on which $|z(\alpha)|\le r$ is at most
\begin{equation}\label{old}
 r^{k-2}\int_0^1 \bigl|S_0(\alpha)\,z(\alpha)\bigr|^2\dd\alpha .
\end{equation}
Multiplied by $L^2$, the integral in \eqref{old} counts the solutions of
$p_1-p_2=2^{\nu_2}-2^{\nu_1}$. This count is $O(N)$, or equivalently
$O(NL^2/(\log N)^2)$, by the method of Romanoff \cite{R}. An explicit
constant was obtained by Liu, Liu and Wang \cite[Lemma~4]{LLW}
(see also \cite{LLW1,LLW2}). When $k=3$, however, the
saving in \eqref{old} is only a single factor of $r$, and local
irregularities in the number of representations of $a=p+2^\nu$ inflate the
unweighted second moment relative to the square of the mean.

To overcome this difficulty, we attach a periodic weight $w(a)$ to each
sum $a=p+2^\nu$ according to the proportion of exponents $\nu$ admissible
modulo a fixed product of odd primes. For example, if $3\mid a$, then both
parities of $\nu$ satisfy $3\nmid(a-2^\nu)$, whereas if $3\nmid a$, only
one parity is admissible; the precise choice of $w(a)$ in
Section~\ref{choose} damps these local fluctuations and brings the
off-diagonal second moment close to the square of the first moment. Next,
following an idea of Li and Liu \cite{LL}, we subtract a small positive
multiple $b$ of the corresponding weighted count for two powers of $2$.
On the circle this replaces the last factor $z(\alpha)$ by
$z(\alpha)-b$, while preserving a lower bound for the three-power count
because the subtracted term is non-negative. Finally, after removing an
arithmetic-progression model $g$ for the primes, we bound the resulting
mean square on the level sets $V_i=\{\alpha:|z(\alpha)-b|>r_i\}$ by
transferring from $g$ to a linear-sieve divisor sum $W$ whose sifting
level increases with $r_i$.

Throughout our analytic estimates for primes in progressions, GRH denotes
the assertion that for every Dirichlet character $\chi$ of positive modulus,
\begin{equation}\label{dirichlet-grh}
 L(\rho,\chi)=0,\quad 0<\mR\rho<1
       \quad\Longrightarrow\quad \mR\rho=\tfrac12 .
\end{equation}
Here the modulus of $\chi$ is permitted to
grow with $N$. We also use the classical nonvanishing of $L(s,\chi)$ on
$\mR s=1$, apart from the simple pole at $s=1$ for principal characters
\cite{Dav}. A proof of \eqref{dirichlet-grh} has been announced by
Alp\"oge and formalized in Lean~4 \cite{GRH}, with independent checks of
the Lean~4.35 edition reported by Sutherland \cite{MIT}. In both
Theorem~\ref{mainthm} and its accompanying formal proof we take
\eqref{dirichlet-grh} as a hypothesis.

The rest of the paper is arranged as follows. In Section~\ref{outline} we
define the weighted representation function and reduce its lower bound to
two mean-square estimates, namely a global bound over the full circle
(Proposition~\ref{global}) and a family of restricted bounds over the
level sets $V_i$ (Proposition~\ref{restricted}). Proposition~\ref{global}
is proved in Section~\ref{averages}, while Proposition~\ref{restricted} is
established across Sections~\ref{progress}--\ref{roughsec}: exponential
sums over primes on arithmetic progressions are treated in
Section~\ref{progress}, trigonometric majorants for the large-value sets
$V_i$ are constructed in Section~\ref{polys}, the duality transfer to the
divisor sum $W$ is carried out in Section~\ref{transfer}, and the
resulting correlations over sifted integers are estimated in
Section~\ref{roughsec}. Section~\ref{conclusion} combines the numerical
bounds and removes equal summands to complete the proof of
Theorem~\ref{mainthm}.

In Appendix~\ref{pairapp} we derive \eqref{movinginput} from the
dispersion estimates of \cite{MR} and combine it with Buchstab's identity
to bound prime pairs in a fixed class (Lemma~\ref{pairlemma}). Appendices
\ref{localapp}--\ref{verifyapp} contain the proofs of the local moment
bounds, the three-dimensional reduction of the quadratic sieve integrals,
and the rational verification of the numerical constants. In the
accompanying Lean~4 formalization
(\github{AolinHAN/Linnik-Goldbach-K3}),
\file{Statement.lean} states Theorem~\ref{mainthm} and
\file{LinnikGoldbach.lean} gives its formal proof,
\file{Paper.theorem\_one}.

\section{A weighted representation function}\label{outline}

Let $\T=\R/\Z$ denote the unit circle equipped with Haar measure of total
mass one. For finitely supported functions $f$ and $g$ on $\Z$, we write
\[
 \widehat f(\alpha)=\sum_{n\in\Z} f(n)\,e(n\alpha),\qquad
 (f*g)(n)=\sum_{m\in\Z} f(n-m)\,g(m).
\]
Denoting by $\delta_h$ the unit point mass at $h\in\Z$, we put
\begin{equation}\label{weights}
 P(n)=(\log N)\,\1_{\{n\in I,\ n\ \text{prime}\}},\qquad
 D=\frac1L\sum_{j=1}^L\delta_{2^j},\qquad b=0.024 ,
\end{equation}
so that $\widehat D(\alpha)=z(\alpha)$. Given a non-negative bounded
periodic function $w$ on $\Z$, to be specified in Section~\ref{choose},
we set
\begin{equation}\label{signed}
 A(n)=w(n)\,(P*D)(n),\qquad
 \cR(N)=\frac1{2N}\bigl\{(A*A*D)(N)-b(A*A)(N)\bigr\}.
\end{equation}
Thus $w$ is evaluated at $a=p+2^\nu$. By Fourier inversion,
\[
 \cR(N)=\frac1{2N}\int_\T\widehat A(\alpha)^2\,
               \bigl(z(\alpha)-b\bigr)\,e(-N\alpha)\dd\alpha .
\]
Since $A$ is non-negative, $(A*A)(N)\ge0$, and hence
\[
 \cR(N)\le\frac{(A*A*D)(N)}{2N}.
\]
A positive lower bound for $\cR(N)$ therefore yields a lower bound for the
number of representations, allowing repetitions for the present.

\subsection{The choice of the weight}\label{choose}

For any positive odd integer $q$, let $o_q$ denote the multiplicative
order of $2$ modulo $q$ (with $o_1=1$), and put
\begin{equation}\label{density}
 u_q(a)=\frac q{\varphi(q)o_q}
              \sum_{j=1}^{o_q}\1_{(a-2^j,q)=1}.
\end{equation}
We write $\E_q$ for the uniform average over $a\bmod q$. Since each
exponent $j$ admits $\varphi(q)$ residue classes $a\bmod q$ with
$(a-2^j,q)=1$, we have $\E_q u_q=1$. Moreover, if $q\mid q'$ and $q'$ is
odd and squarefree, then the average of $u_{q'}(a')$ over the $q'/q$
residue classes $a'\bmod q'$ above $a\bmod q$ is equal to $u_q(a)$: indeed,
lifting the sum in \eqref{density} to the common period $o_{q'}$, each new
prime $p\mid(q'/q)$ excludes one of the $p$ classes modulo $p$ for each
$j$, and the factor $p/(p-1)$ restores the mean.

We fix the parameters
\begin{equation}\label{constants}
 q_0=\prod_{2<p\le50000}p,\quad Q=2q_0,\quad
 \lambda=0.03465,\quad \tau_0=0.00078,\quad \xi=0.001 .
\end{equation}
Put $X(a)=u_{q_0}(a)$ and choose the periodic weight
\begin{equation}\label{w}
 w(a)=\frac1{X(a)+\lambda}.
\end{equation}
Writing $\E_0=\E_{q_0}$ for brevity, we define the three local moments
\begin{equation}\label{moments}
 m=\E_0\,(wX),\qquad B_2=\E_0\,(w^2X),\qquad
 A_2=\E_0\,\bigl\{w^2(X^2+\tau_0X)\bigr\}.
\end{equation}
Here the term $\tau_0 X$ allows for the variance contributed by odd primes
exceeding $50000$, which is bounded by the following elementary lemma
proved in Appendix~\ref{localapp}.

\begin{lemma}\label{loc}
We have $\E_0 w<1.408$. Moreover, if $q$ is the product of all odd primes
up to any real number $Y\ge50000$, then for every residue class
$a\bmod q_0$ we have
\begin{equation}\label{variance}
 \frac{q_0}{q}\sum_{\substack{a'\bmod q\\a'\equiv a\bmod q_0}}
        \bigl(u_q(a')-X(a)\bigr)^2\le\tau_0 X(a).
\end{equation}
\end{lemma}

Since $w$ has period $q_0$, averaging first over $a'\equiv a\pmod{q_0}$ and
using \eqref{variance} gives, for every such $q$,
\begin{equation}\label{weightid}
 \E_q\,(wu_q)=m,\qquad \E_q\,(w^2u_q^2)\le A_2,\qquad
 \E_q\,(w^2u_q)=B_2 .
\end{equation}
In particular, for any integer $c$, the reflected function
$a\mapsto(wu_q)(c-a)$ has the same mean $m$ and second moment as $wu_q$,
so applying Cauchy's inequality to $wu_q-m$ and its reflection about $c/2$
yields
\begin{equation}\label{reflect}
 2m^2-A_2\le \E_q\,\bigl\{(wu_q)(a)\,(wu_q)(c-a)\bigr\}\le A_2 .
\end{equation}

The choice \eqref{w} is suggested by Cauchy's inequality: for any real
function $v$ on $\Z/q_0\Z$,
\[
 \bigl\{\E_0\,(vX)\bigr\}^2\le
 \E_0\,\bigl\{v^2X(X+\lambda)\bigr\}\,
 \E_0\,\Bigl(\frac{X}{X+\lambda}\Bigr),
\]
so that for fixed $\E_0\,(vX)$ the first factor on the right is least when
$v$ is proportional to $(X+\lambda)^{-1}$ where $X>0$. Moreover, from
$w(X+\lambda)=1$, $\E_0 X=1$ and Lemma~\ref{loc} we have
\begin{equation}\label{ab}
 A_2+(\lambda-\tau_0)B_2=m,\qquad
 m=1-\lambda\E_0w>0.9512 .
\end{equation}
The period $q_0$ of $w$ remains fixed throughout.

\subsection{The two mean squares}

As usual, let $\varphi(n)$ and $\mu(n)$ denote Euler's totient function and
the M\"obius function, and for $r\ge1$ let
\[
 c_r(n)=\sum_{a\bmod r}^{*}e\Bigl(\frac{an}{r}\Bigr)
\]
be Ramanujan's sum, where the asterisk indicates summation over reduced
residue classes modulo $r$. Put $R=\lfloor N^{1/2-\xi}\rfloor$ and define
\begin{equation}\label{model}
 g(n)=\1_{1\le n\le N}\,\frac Q{\varphi(Q)}\,\1_{(n,Q)=1}
          \sum_{\substack{r\le R\\(r,Q)=1}}\frac{\mu(r)\,c_r(n)}{\varphi(r)}.
\end{equation}
Here the factor $(Q/\varphi(Q))\,\1_{(n,Q)=1}$ retains the congruence
conditions at the primes dividing $Q$. Let $F$ denote the Fourier transform
of $w\cdot((P-g)*D)$, and for a measurable set $V\subset\T$ put
\begin{equation}\label{error}
 E_N(V)=\frac1{2N}\int_V|F(\alpha)|^2\dd\alpha .
\end{equation}

Hereafter $N$ tends to infinity through even integers unless otherwise
stated, and GRH \eqref{dirichlet-grh} is assumed throughout. We shall
deduce Theorem~\ref{mainthm} from the following two propositions.

\begin{prop}\label{global}
As $N\to\infty$ through even integers, we have
\begin{align}
 \cR(N)&\ge 2m^2-(1+b)A_2-
    \frac1{2N}\int_\T |F(\alpha)|^2\,|z(\alpha)-b|\dd\alpha+o(1),
       \label{lower}\\
 E_N(\T)&\le 2.415 A_2+\left(\frac14+\frac\xi2\right)(\log2)\,B_2+o(1).
       \label{full}
\end{align}
\end{prop}

\begin{prop}\label{restricted}
For $1\le i\le104$, define the sifting exponents and level sets
\begin{equation}\label{levels}
 t_i=\frac{60+2(i-1)}{800},\qquad
 V_i=\bigl\{\alpha\in\T:|z(\alpha)-b|>r_i\bigr\},
\end{equation}
where the strictly increasing radii $r_i$ (paired with $t_i$) and the
non-negative constants $U_i,D_i$ are specified in
Section~\ref{conclusion} and Appendix~\ref{verifyapp}. Then, for each
$1\le i\le104$,
\begin{equation}\label{restrictedineq}
 E_N(V_i)\le U_i A_2+\tfrac12(\log2)\,D_i B_2+o(1).
\end{equation}
\end{prop}

To combine Propositions~\ref{global} and \ref{restricted}, set
$r_{105}=1+b$ and $\Delta_i=r_{i+1}-r_i>0$ ($1\le i\le104$). Since
$|z(\alpha)|\le1$, we have $|z(\alpha)-b|\le1+b=r_{105}$, and therefore
\begin{equation}\label{stepfunction}
 |z-b|\le r_1+\sum_{i=1}^{104}\Delta_i\,\1_{V_i}
\end{equation}
on $\T$ (including when $|z-b|$ equals one of the $r_i$). Multiplying
\eqref{stepfunction} by $|F(\alpha)|^2/(2N)$, integrating over $\T$, and
inserting
\eqref{lower}, \eqref{full} and \eqref{restrictedineq}, we obtain
\begin{equation}\label{combined}
 \cR(N)\ge 2m^2-K_A A_2-K_B B_2+o(1),
\end{equation}
where
\begin{align}
 K_A&=1+b+2.415r_1+\sum_{i=1}^{104}\Delta_i U_i,
       \label{KA}\\
 K_B&=(\log2)\left\{\left(\frac14+\frac\xi2\right)r_1
                 +\frac12\sum_{i=1}^{104}\Delta_i D_i\right\}. \label{KB}
\end{align}
Since $A_2,B_2\ge0$, it follows from \eqref{ab} that
$K_A A_2+K_B B_2\le1.9017m$ provided
\[
 K_A\le1.9017\qquad\text{and}\qquad K_B\le1.9017(\lambda-\tau_0).
\]
We verify both inequalities in Section~\ref{conclusion}.

\section{The ordinary mean square}\label{averages}

In this section we establish Proposition~\ref{global}. For
any non-zero integer $h$, let
\begin{align}
 \SSQ(h)
 &=\prod_{p\nmid Q}\left(1-\frac1{(p-1)^2}\right)
      \prod_{\substack{p\mid h\\p\nmid Q}}\frac{p-1}{p-2}
   =\sum_{(r,Q)=1}\frac{\mu^2(r)\,c_r(h)}{\varphi(r)^2}.
                 \label{sing}
\end{align}
Here the factor at $p=2$ is absent because $2\mid Q$, and the equality
between the Euler product and the series follows by multiplicativity from
$c_p(h)=-1$ for $p\nmid h$ and $c_p(h)=p-1$ for $p\mid h$. Expanding the
product over $p\mid h$, $p\nmid Q$, gives the multiplicative coefficients
\[
 a(d)=\mu^2(d)\prod_{p\mid d}\frac1{p-2}\quad(2\nmid d),\qquad a(1)=1.
\]

We first record an order-sum estimate of the kind introduced by Romanoff
\cite{R} and refined in \cite[Lemma~4]{LLW} (see also \cite{D4}). Write
$\E_{j,k}$ for $L^{-2}\sum_{1\le j,k\le L}$. Whenever we average a divisor
sum or singular series over shifts $h$, any summand with $h=0$ is assigned
the value zero prior to evaluation, while the denominator remains $L^2$.

\begin{lemma}\label{orders}
The series $\sum_{2\nmid d}a(d)/o_d$ converges. Furthermore, if either
$h=2^j-2^k$ or $h=N-2^j-2^k-\delta$ with $\delta\in\{0,2^\nu\}$, then
\begin{equation}\label{ordertail}
 \lim_{J\to\infty}\limsup_{N\to\infty}
 \E_{j,k}\,\Biggl(\sum_{\substack{2\nmid d,\ d>J\\h\ne0,\ d\mid h}}a(d)\Biggr)=0,
\end{equation}
uniformly with respect to $\delta$ (with $1\le\nu\le L$ when
$\delta=2^\nu$).
\end{lemma}
\begin{proof}
If an odd integer $d$ satisfies $o_d\le v$, then $d$
divides $\prod_{1\le j\le v}(2^j-1)$, whose logarithm is $O(v^2)$. On the
other hand, for any odd integer $M\ge1$ with $\log M\ll v^2$ ($v\ge2$), we
have
\[
 \sum_{d\mid M}a(d)
  =\prod_{p\mid M}\left(1+\frac1{p-2}\right)\ll\log(2v);
\]
indeed, Mertens' product estimate bounds the contribution of primes
$p\le v^3$ by $O(\log(2v))$, whereas at most $O(v^2)$ primes exceeding
$v^3$ can divide $M$, so their contribution to the logarithm of the Euler product is $O(v^{-1})$.
Hence $\sum_{2\nmid d,\,o_d\le v}a(d)\ll\log(2v)$, and dyadic summation
over $v$ yields $\sum_{2\nmid d}a(d)/o_d<\infty$.

To establish \eqref{ordertail}, fix $k$ and $\delta$, and write
$h=\pm(m_0-2^j)$ as a function of $j\in\{1,\ldots,L\}$. Omitting the at
most one index $j$ for which $h=0$, we observe that any given odd $d$
divides $m_0-2^j$ for at most $L/o_d+1$ values of $j$. Let $M$ denote the
odd part of $\prod_{1\le j\le L,\,m_0\ne2^j}|m_0-2^j|$. Since each factor
is at most $3N$ for large $N$, we have $M\le(3N)^L$ and thus
$\log M=O(L^2)$ uniformly in $k$ and $\delta$. Separating the term $L/o_d$
from the $+1$ remainder in $L/o_d+1$ and applying the divisor bound of
the previous paragraph to $M$, we find that the inner average over $j$ does
not exceed
\[
 \sum_{\substack{2\nmid d\\d>J}}\frac{a(d)}{o_d}
          +O\Bigl(\frac{\log(2L)}L\Bigr),
\]
uniformly in $k$ and $\delta$. Letting $N\to\infty$ (so that $L\to\infty$)
and then $J\to\infty$ completes the proof.
\end{proof}

\subsection{Two correlations}

We now evaluate the correlations of $P$ and $g$ in residue classes modulo
$Q$. For a given integer shift $h$, let either $n'=n+h$ or $n'=h-n$, and
let
\[
 J_0=\bigl\{n\in\R:1\le n\le N\ \text{and}\ 1\le n'\le N\bigr\}
\]
be the interval of admissible values. If $n\equiv r\pmod Q$, write
$n'\equiv r'\pmod Q$ with $r'=r+h$ or $h-r$, respectively.

\begin{lemma}\label{corr}
Suppose that $0<|h|\le N$ and that the interval $J_0$ defined above has
length $|J_0|=N+O(N(\log N)^{-20})$. Then, uniformly in $h$ and in residue
classes $r\bmod Q$ with $(rr',Q)=1$, we have
\begin{equation}\label{mixed}
 \sum_{\substack{1\le n,n'\le N\\ n\equiv r\bmod Q}}
       H_1(n)\,H_2(n')
       =\frac{NQ}{\varphi(Q)^2}\SSQ(h)+o(N)
\end{equation}
whenever $(H_1,H_2)$ is $(g,g)$, $(P,g)$ or $(g,P)$. Furthermore, for
every reduced class $(r,Q)=1$,
\begin{equation}\label{diag}
 \sum_{n\equiv r\bmod Q}\bigl(P(n)-g(n)\bigr)^2
   =\left(\frac12+\xi+o(1)\right)\frac{N\log N}{\varphi(Q)}.
\end{equation}
If $(r,Q)>1$ (or $(r',Q)>1$ in \eqref{mixed}), the corresponding sum
vanishes for all sufficiently large $N$.
\end{lemma}
\begin{proof}
Note first that if $(r,Q)>1$, then $g(n)=0$ by definition and any prime
$n\in I$ satisfies $n>N(\log N)^{-10}>Q$ for large $N$, so $P(n)=0$ as
well; the final assertion of the lemma is therefore immediate.

Substituting the divisor identity $c_l(n)=\sum_{d\mid(l,n)}d\,\mu(l/d)$ into
\eqref{model}, we rewrite the inner sum of $g(n)$ as a divisor sum:
\begin{equation}\label{divexp}
 \sum_{\substack{l\le R\\(l,Q)=1}}\frac{\mu(l)\,c_l(n)}{\varphi(l)}
 =\sum_{\substack{d\mid n,\ d\le R\\(d,Q)=1}}\omega_d,\qquad
 \omega_d=d\sum_{\substack{l\le R,\ d\mid l\\(l,Q)=1}}
              \frac{\mu(l)\,\mu(l/d)}{\varphi(l)} .
\end{equation}
Writing $l=dk$ and using the elementary bound $l/\varphi(l)\ll\log(2l)$,
we see that
\[
 |\omega_d|\ll\log(2R)\sum_{k\le R/d}\frac1k\ll\log^2(2R).
\]
Set $\beta_d=\omega_d/d$ for $(d,Q)=1$ and $\beta_d=0$ otherwise. By
M\"obius inversion, for every $u\le R$ we have
\[
 \sum_{\substack{d\le R\\ u\mid d}}\beta_d
  =\sum_{\substack{l\le R,\ u\mid l\\(l,Q)=1}}
      \frac{\mu(l)}{\varphi(l)}
       \sum_{u\mid d\mid l}\mu(l/d)
   =\1_{(u,Q)=1}\,\frac{\mu(u)}{\varphi(u)}.
\]

Consider now \eqref{mixed} for $(H_1,H_2)=(g,g)$. Before multiplication by
the two prefactors $Q/\varphi(Q)$, each pair of divisors $d,e\le R$
coprime to $Q$ imposes the congruences $n\equiv r\pmod Q$, $d\mid n$ and
$e\mid n'$. By the Chinese remainder theorem, for either choice of sign
$n'=n+h$ or $n'=h-n$, these congruences are compatible if and only if
$(d,e)\mid h$, in which case they specify a single residue class modulo
$Q[d,e]$, where $[d,e]$ is the least common multiple. Hence the pair
$(d,e)$ contributes
\[
 \omega_d\omega_e\left\{
   \frac{|J_0|}{Q[d,e]}\,\1_{(d,e)\mid h}+O(1)\right\}.
\]
Summing the $O(1)$ remainders over $d,e\le R$ yields
$O_Q(R^2\log^4 N)=O_Q(N^{1-2\xi}\log^4 N)=o(N)$. Using
$[d,e]=de/(d,e)$ together with the identity
$\sum_{u\mid m}c_u(h)=m\,\1_{m\mid h}$, we evaluate the main-term density
sum as
\[
 \sum_{d,e\le R}\beta_d\beta_e\sum_{u\mid(d,e)}c_u(h)
  =\sum_{u\le R}c_u(h)
       \Biggl(\sum_{\substack{d\le R\\u\mid d}}\beta_d\Biggr)^{\!2}
  =\sum_{\substack{u\le R\\(u,Q)=1}}
       \frac{\mu^2(u)\,c_u(h)}{\varphi(u)^2},
\]
multiplied overall by $|J_0|Q/\varphi(Q)^2$.

Next consider $(H_1,H_2)=(P,g)$. When $N$ is sufficiently large, every
prime $n\in I$ satisfies $n>N(\log N)^{-10}>R$. Consequently, no divisor
$d\le R$ of $n'=\pm n+h$ can satisfy $(d,h)>1$: a common prime factor
$p_0\mid(d,h)$ would divide $n$, forcing the prime $n$ to equal
$p_0\le d\le R$, a contradiction. For $(d,hQ)=1$, the conditions
$n\equiv r\pmod Q$ and $d\mid n'$ merge into a single reduced residue
class modulo $Qd$. Under GRH \eqref{dirichlet-grh}, the explicit formula
\cite{Dav} gives an error of $O(\sqrt N\log^2 N)$ for Chebyshev's
$\psi$-function in any reduced class modulo $l\le N^2$, uniformly at both
endpoints of any subinterval $J\subset I$; removing prime powers of
exponent at least two and applying partial summation with $1/\log u$
yields
\begin{equation}\label{pnt}
 \#\bigl\{p\in J:p\equiv a\pmod l\bigr\}
   =\frac1{\varphi(l)}\sum_{n\in J}\frac1{\log n}
        +O\bigl(\sqrt N\log^2 N\bigr),
\end{equation}
since replacing the logarithmic integral over $J$ by the discrete sum
costs only $O(1/\log N)$. Writing the error in \eqref{pnt} in the slightly
coarser form $O(N^{0.5001}/\log N)$, taking $J=I\cap J_0$, and summing
over $d\le R$ with weight $(\log N)\omega_d$, we obtain a total remainder
$O_Q(RN^{0.5001}\log^2 N)=o(N)$ and a main term
\[
 \frac{Q}{\varphi(Q)^2}\sum_{n\in J}\frac{\log N}{\log n}
      \sum_{\substack{d\le R\\(d,hQ)=1}}\frac{\omega_d}{\varphi(d)}.
\]
To recognize the inner sum over $d$, observe the multiplicative identity
\[
 \frac d{\varphi(d)}\,\1_{(d,h)=1}
      =\sum_{u\mid d}\frac{\mu(u)\,c_u(h)}{\varphi(u)},
\]
which is immediately verified on prime powers. Multiplying by $\beta_d$,
summing over $d\le R$, and invoking our inversion formula for $\beta_d$,
we recover the exact same truncated Ramanujan series over $u\le R$ as in
the $(g,g)$ case. The symmetric case $(H_1,H_2)=(g,P)$ follows at once on
interchanging the roles of $n$ and $n'$ (replacing $h$ by $-h$ in the
difference case).

It remains to extend the truncated series over $u\le R$ to all $u$ coprime
to $Q$. Writing $\tau(|h|)$ for the number of positive divisors of $|h|$
and using $r/\varphi(r)\ll r^{1/8}$ together with
$|c_r(h)|\le\sum_{d\mid(r,|h|)}d$, we find on setting $r=dk$ that
\[
 \sum_{r\ge1}\frac{\mu^2(r)\,r^{1/4}\,|c_r(h)|}{\varphi(r)^2}
 \ll\sum_{d\mid |h|}d\sum_{k\ge1}(dk)^{-3/2}\ll\tau(|h|).
\]
Hence the tail of \eqref{sing} beyond $R$ is bounded by
$O(R^{-1/4}\tau(|h|))\le N^{-0.05}$ for large $N$, uniformly in
$1\le|h|\le N$. Meanwhile, the product bound in the proof of
Lemma~\ref{orders} gives $\SSQ(h)\ll_Q\log\log(3|h|+3)$, and on
$J=I\cap J_0$ our length hypothesis $|J_0|=N+O(N(\log N)^{-20})$ ensures
that
\[
 \sum_{n\in J}\frac{\log N}{\log n}
          =N\Bigl\{1+O\Bigl(\frac{\log\log N}{\log N}\Bigr)\Bigr\}.
\]
Combining these estimates establishes \eqref{mixed}.

Finally, to prove the diagonal asymptotic \eqref{diag}, we specialize the
difference calculation to $h=0$. Put
$B(l)=\1_{(l,Q)=1}\,\mu^2(l)/\varphi(l)$. Since $c_l(0)=\varphi(l)$, the
$(g,g)$ density sum at $h=0$ reduces to $\sum_{l\le R}B(l)$. Defining
\[
 C(d)=\frac1d\sum_{v\mid d}\mu(d/v)\,v\,B(v),\qquad
 H_m=\sum_{k=1}^m\frac1k,
\]
M\"obius inversion gives $\sum_{l\le R}B(l)=\sum_{d\le R}C(d)\,H_{\lfloor R/d\rfloor}$.
The function $C$ is multiplicative: on prime powers one computes
\[
 C(p)=-C(p^2)=\frac1{p(p-1)}\quad(p\nmid Q),\qquad
 C(p)=-\frac1p,\ \ C(p^2)=0\quad(p\mid Q),
\]
while $C(p^k)=0$ for all $k\ge3$. Thus $\sum_{d\ge1}|C(d)|<\infty$ and
$\sum_{d\ge1}C(d)=\prod_{p\mid Q}(1-1/p)=\varphi(Q)/Q$. Since
$H_{\lfloor R/d\rfloor}/\log N\to 1/2-\xi$ for each fixed $d$ and stays
uniformly bounded, dominated convergence yields
\[
 \sum_{l\le R}B(l)=\frac{\varphi(Q)}Q\log R+o(\log N).
\]
In the cross term $\sum_{n\equiv r\bmod Q}P(n)\,g(n)$, any prime $n\in I$
exceeds $R$ for large $N$, so only $d=1$ contributes to \eqref{divexp},
with $\omega_1=\sum_{l\le R}B(l)$. Consequently, both $\sum g(n)^2$ and
$\sum P(n)\,g(n)$ over $n\equiv r\pmod Q$ have leading term
$N\log R/\varphi(Q)=(1/2-\xi+o(1))N\log N/\varphi(Q)$, whereas
$\sum P(n)^2=(\log N)\sum P(n)=(1+o(1))N\log N/\varphi(Q)$ by \eqref{pnt}.
Expanding $(P-g)^2=P^2-2Pg+g^2$ yields \eqref{diag}.
\end{proof}

To bound the full energy $E_N(\T)$, we also require an upper bound for
correlations of $P$ with itself in a prescribed residue class modulo $Q$.

\begin{lemma}\label{pairlemma}
Let $Q=2\prod_{2<p\le Y}p$ for a fixed real number $Y\ge2$. Uniformly for
even integers $h$ satisfying $0<|h|\le N(\log N)^{-20}$ and residue
classes $r\bmod Q$ with $(r(r+h),Q)=1$, we have
\begin{equation}\label{pair}
 \sum_{n\equiv r\bmod Q} P(n)\,P(n+h)
 \le (3.415+o(1))\frac{NQ}{\varphi(Q)^2}\SSQ(h).
\end{equation}
\end{lemma}

Lemma~\ref{pairlemma} is proved in Appendix~\ref{pairapp}; note that the
strict numerical inequality in \eqref{pairend} allows one to drop the
$o(1)$ term in \eqref{pair} for all sufficiently large $N$. In the minimal
case $Q=2$, the right-hand side of \eqref{pair} reads $6.830N\SSQ(h)$.

\subsection{Proof of Proposition \ref{global}}\label{glproof}

We now turn to the proof of Proposition~\ref{global}. For $h=2^j-2^k\ne0$
($1\le j,k\le L$), write $a=n+2^j=n'+2^k$. Multiplying the main term of
\eqref{mixed} by $w(a)^2$, summing over all classes $r\equiv a-2^j\pmod Q$
with $(a-2^j,Q)=(a-2^k,Q)=1$, and dividing by $2N$, we obtain
\begin{equation}\label{diff}
 \frac{Q}{2\varphi(Q)^2}\SSQ(h)
       \sum_{\substack{a\bmod Q\\(a-2^j,Q)=(a-2^k,Q)=1}} w(a)^2 .
\end{equation}
When $h=N-\delta-2^j-2^k$ with $\delta\in\{0,2^\nu\}$, we have instead
$n'+2^k=N-\delta-a$; the same summation gives \eqref{diff} with the second
condition replaced by $(N-\delta-a-2^k,Q)=1$ and $w(a)^2$ replaced by
$w(a)\,w(N-\delta-a)$. Since
$2^j\le N(\log N)^{-20}$ for $1\le j\le L$, the length hypothesis
$|J_0|=N+O(N(\log N)^{-20})$ of Lemma~\ref{corr} holds in both cases.

To connect \eqref{diff} with the moments of Section~\ref{choose}, let us
first truncate the Euler product for $\SSQ(h)$ in \eqref{sing} at an
auxiliary bound $Y\ge50000$, and put $q=\prod_{2<p\le Y}p$. For each prime
$p\mid(q/q_0)$, the weight $w$ is independent of $a\bmod p$, while the
two conditions $p\nmid(a-2^j)$ and $p\nmid(a-2^k)$ (or
$p\nmid(N-\delta-a-2^k)$ in the sum case) exclude two residue classes of
$a\bmod p$, which coincide if and only if $p\mid h$. Their normalized
local density is therefore
\[
 \left(\frac p{p-1}\right)^2
       \left(1-\frac{2-\1_{p\mid h}}p\right),
\]
which matches the local Euler factor of \eqref{sing} at $p$. At the prime
$p=2$, since $N$, $2^j$, $2^k$ and both possible values of $\delta$ are
even, both coprimality conditions modulo $2$ simply restrict
$a$ to be odd. Since every class modulo $q_0$ has a unique odd lift modulo
$Q=2q_0$ and $Q/(2\varphi(Q)^2)=q_0/\varphi(q_0)^2$, the Chinese remainder
theorem identifies the $Y$-truncated version of \eqref{diff} with
\[
 \E_q\,\left\{w(a)^2\left(\frac q{\varphi(q)}\right)^2
             \1_{(a-2^j,q)=1}\,\1_{(a-2^k,q)=1}\right\},
\]
and analogously in the additive case.

Holding $Y$ (and hence $q$) fixed, we now average $j$ and $k$ over
$\{1,\ldots,L\}$. Replacing this range by complete periods modulo $o_q$
incurs an error of $O_q(L^{-1})$, uniformly in $N$ and $\delta$; in the
difference case, restoring the diagonal terms $j=k$ likewise costs
$O_q(L^{-1})$. The averaged $Y$-truncated expressions thus evaluate, up to
$O_q(L^{-1})$, to
\[
 \E_q\,(w^2 u_q^2)\qquad\text{and}\qquad
 \E_q\,\bigl\{(wu_q)(a)\,(wu_q)(N-\delta-a)\bigr\},
\]
respectively. To remove the prime cutoff $Y$, expand the product over
$p\mid h$, $p\nmid Q$, in \eqref{sing} as $\sum_{d\mid h,\,(d,Q)=1}a(d)$.
Every divisor omitted by the $Y$-truncation has at least one prime factor
exceeding $Y$, and so satisfies $d>Y$. By Lemma~\ref{orders}, the
expectation over $(j,k)$ of this divisor tail vanishes if we first take
$\limsup_{N\to\infty}$ and then let $Y\to\infty$, while the convergent
first product in \eqref{sing} differs from its $Y$-truncation by $o_Y(1)$.
In particular, $\E_{j,k}\,(\1_{h\ne0}\,\SSQ(h))$ remains bounded as
$N\to\infty$, which also ensures that any uniform relative $o(1)$ error,
such as that in \eqref{pair}, contributes $o(1)$ after averaging. We may
therefore apply the moment bounds \eqref{weightid} and \eqref{reflect}
directly to the untruncated averages, incurring only an $o(1)$ error as
$N\to\infty$.

Decompose $A=G+H$, where $G=w\cdot(g*D)$ and $H=w\cdot((P-g)*D)$, so that
$\widehat H=F$ and $A*A=G*G+2G*H+H*H$. When we substitute this
decomposition into $\cR(N)$ in \eqref{signed}, all cross terms involving
$G*H$ vanish up to $o(1)$ by \eqref{mixed}, because $(g,P)$ and $(g,g)$
share the exact same main term. For the main terms $(G*G*D)(N)/(2N)$ (corresponding
to $\delta=2^\nu$ averaged over $\nu$) and $-b(G*G)(N)/(2N)$
(corresponding to $\delta=0$), we apply the lower and upper bounds of
\eqref{reflect}, respectively, obtaining at least $2m^2-A_2-bA_2+o(1)$.
Finally, the quadratic discrepancy term $(H*H*D-b\,H*H)(N)/(2N)$ equals
\[
 \frac1{2N}\mR\int_\T F(\alpha)^2\,\bigl(z(\alpha)-b\bigr)\,e(-N\alpha)\dd\alpha ,
\]
which is bounded below by $-(2N)^{-1}\int_\T |F(\alpha)|^2\,|z(\alpha)-b|\dd\alpha$.
This establishes \eqref{lower}.

To prove \eqref{full}, we also record an upper bound for the mean square
of $A$ itself. Denote by $d_N$ the average of \eqref{diff} over all
$1\le j,k\le L$ with $j\ne k$ (normalized by $L^{-2}$); the argument above
has already shown that $d_N\le A_2+o(1)$. For the diagonal contribution
$j=k$, which occurs with proportion $1/L$, we combine the three diagonal
asymptotics from the proof of Lemma~\ref{corr} with the local average
\[
 \frac1{L\varphi(Q)}\sum_{j=1}^L\sum_{r\bmod Q}^{*}w(r+2^j)^2
           =\E_0\,(w^2X)+o(1)=B_2+o(1)
\]
and the limit $(\log N)/L\to\log2$. Invoking \eqref{pair} for $A^2$ and
\eqref{mixed} for $2AG-G^2$ on the off-diagonal terms, we obtain
\begin{align}
 \frac1{2N}\sum_{a\in\Z} A(a)^2
   &\le 3.415d_N+\tfrac12(\log2)\,B_2+o(1),\label{primeenergy}\\
 \frac1{2N}\sum_{a\in\Z}\bigl\{2A(a)\,G(a)-G(a)^2\bigr\}
   &=d_N+\left(\frac14-\frac\xi2\right)(\log2)\,B_2+o(1).\label{correctenergy}
\end{align}
By Parseval's identity,
\[
 E_N(\T)=\frac1{2N}\sum_{a\in\Z}\bigl(A(a)-G(a)\bigr)^2
 =\frac1{2N}\sum_{a\in\Z}A(a)^2
  -\frac1{2N}\sum_{a\in\Z}\bigl\{2A(a)\,G(a)-G(a)^2\bigr\}.
\]
Subtracting \eqref{correctenergy} from \eqref{primeenergy} leaves a
positive multiple $2.415d_N\le2.415A_2+o(1)$ of the common off-diagonal
quantity $d_N$, and yields \eqref{full}. This completes the proof of
Proposition~\ref{global}.\qed

\section{Exponential sums on arithmetic progressions}\label{progress}

To estimate the restricted mean square $E_N(V_i)$, we need two bounds for
exponential sums over primes. Near rationals of small denominator we
compare the prime sum directly with $\widehat g$; on the remaining arcs we
test it against geometric sums whose common difference may grow with $N$,
and make use of the sparsity of $V_i$ along rational grids with a large odd
divisor.

For $\alpha\in\T$ and any integer $h\ge1$, we define
\[
 B(\alpha)=\min_{q\in\Z,\ q\ge1}\bigl\{q+N\|q\alpha\|\bigr\},\qquad
 D_h(\alpha)=\sum_{j=1}^h e(j\alpha),
\]
where $\|x\|$ denotes the distance from $x$ to the nearest integer, and
we adopt the convention $D_0(\alpha)=0$. Testing $q=1$ shows that the
minimum defining $B(\alpha)$ may be restricted to $1\le q\le N+1$, while
Dirichlet's approximation theorem ensures that $1\le B(\alpha)\le3\sqrt N$
for every $N\ge1$. Moreover, for any rational shift $v=a/q_v$ with
$q_v\ge1$,
\begin{equation}\label{translate}
 q_v^{-1}B(\alpha)\le B(\alpha+v)\le q_v B(\alpha).
\end{equation}
Indeed, $\|q_vq(\alpha+v)\|\le q_v\|q\alpha\|$ gives the upper bound on
replacing $q$ by $q_vq$, and applying the same inequality to the shift
$-v$ yields the lower bound.

\subsection{A mean value theorem}

Let $\Lambda$ denote von Mangoldt's function, extended by zero outside the
positive integers; as usual, a summation condition $n\le N$ on $\Lambda$
is understood as $1\le n\le N$. For each positive integer $d$, we set
\[
 S(\alpha)=\sum_{n\le N}\Lambda(n)\,e(n\alpha),\qquad
 u_d^*(n)=\1_{1\le n\le N}\,\frac d{\varphi(d)}\,\1_{(n,d)=1}.
\]
The following stepped mean-value estimate corresponds to
\cite[\file{SteppedVariance}]{EH3} (see also \cite[Propositions~3.3 and
3.4]{D4}). Unlike the full statement of \cite{EH3}, we require only GRH
\eqref{dirichlet-grh}; we present the deduction from Selberg's short-interval
integral in order to keep the uniformity in $d$ and $H$ completely
explicit. Throughout, $C$ denotes a positive absolute constant whose value
may vary from one occurrence to the next.

\begin{lemma}\label{step}
For every integer $N\ge2$ and all positive integers $d,H$ satisfying
$dH\le N$, we have
\begin{equation}\label{stepestimate}
 \int_\T \bigl|S(\alpha)-\widehat{u_d^*}(\alpha)\bigr|^2\,
                    |D_H(d\alpha)|^2\dd\alpha\ll NH(\log N)^5 .
\end{equation}
\end{lemma}
\begin{proof}
For each Dirichlet character $\chi\bmod d$, put
\[
 E_\chi(y)=\sum_{n\le y}\Lambda(n)\,\chi(n)-\delta_\chi y,
\]
where $\delta_\chi=1$ if $\chi$ is principal and $\delta_\chi=0$
otherwise. Under GRH \eqref{dirichlet-grh}, the explicit formula
\cite{Dav} yields the uniform pointwise bound
\begin{equation}\label{character}
 E_\chi(y)\ll \sqrt y\,\log^2(2dy)\qquad(y\ge1).
\end{equation}
Set $h=dH$. Applying Selberg's mean-value bound for characters in short
intervals, in the form established for all (possibly imprimitive)
characters in \cite[\file{SelbergUnweighted}]{EH3}, we have for all
integers $X\ge1000$, $1\le d\le X$ and $1\le h\le X/100$,
\begin{equation}\label{selberg}
 \int_{X/8}^{2X}\bigl|E_\chi(y+h)-E_\chi(y)\bigr|^2\dd y
 \ll Xh(\log X)^2 .
\end{equation}
For integer $h$ the linear terms in this difference contribute the
constant $-\delta_\chi h$. Thus, for $a\in\Z$ and $a-h\le y<a-h+1$,
$E_\chi(y+h)-E_\chi(y)=E_\chi(a)-E_\chi(a-h)$. For any dyadic scale
$X=1000h\cdot2^j\le N$ ($j\ge0$) and any integer $a$ with $X\le a<2X$, the
unit interval $[a-h,a-h+1)$ is contained in $[X/8,2X]$, whence
\begin{equation}\label{dyadicwindows}
 \sum_{X\le a<2X}\bigl|E_\chi(a)-E_\chi(a-h)\bigr|^2
       \ll Xh(\log X)^2 .
\end{equation}

For each $a\in\Z$, define the truncated window
$J_a=(a-h,a]\cap[1,N]\cap\Z$. Summing \eqref{dyadicwindows} over dyadic
$X$ covers all $a$ in the range $1000h\le a\le N$. The remaining non-empty
windows $J_a$ arise only from $1\le a<\min(1000h,N+1)$ and from the right
boundary $N<a<N+h$; there are $O(h)$ such windows in all, and for each of
them \eqref{character} applied at the two endpoints of $J_a$ (with
$E_\chi(0)=0$) bounds the squared discrepancy by $O(N\log^4(2N))$. Summing
over all $a\in\Z$ therefore yields
\begin{equation}\label{windows}
 \sum_{a\in\Z}\Biggl|\sum_{n\in J_a}\Lambda(n)\,\chi(n)
                   -\delta_\chi\#J_a\Biggr|^2\ll Nh(\log N)^5 .
\end{equation}

Averaging \eqref{windows} over all $\varphi(d)$ characters $\chi\bmod d$
gives, by orthogonality, the sum over reduced classes $r\bmod d$ of the
squared errors around $\#J_a/\varphi(d)$. Within each reduced class, the
sum of $u_d^*(n)$ over $n\in J_a$ differs from $\#J_a/\varphi(d)$ by at
most $d/\varphi(d)$, so for a fixed $a$ the sum over reduced classes of
the squared differences is $\ll\varphi(d)(d/\varphi(d))^2=d^2/\varphi(d)\ll h\log(2N)$.
In the non-reduced classes $(r,d)>1$, the function $u_d^*$ vanishes while
$\Lambda(n)$ is supported on powers of primes dividing $d$, whose total
weight in $[1,N]$ is $O(\log^2 N)$. Combining these contributions over the
$O(N+h)=O(N)$ non-empty windows $J_a$, we deduce that
\[
 \sum_{a\in\Z}\sum_{r\bmod d}
   \Biggl|\sum_{\substack{n\in J_a\\ n\equiv r\bmod d}}
          \bigl(\Lambda(n)-u_d^*(n)\bigr)\Biggr|^2\ll Nh(\log N)^5 .
\]
Extend $\Lambda(n)-u_d^*(n)$ by zero outside $[1,N]$. Every progression
$n_0,n_0+d,\ldots,n_0+(H-1)d$ of length $H$ and difference $d$ appears in
the double sum above for precisely the $d$ window endpoints
$a=n_0+(H-1)d,\ldots,n_0+Hd-1$. Dividing by $d$ and applying Parseval's
identity on $\T$ yields \eqref{stepestimate}.
\end{proof}

\subsection{Rational approximations}

Fix the major-arc exponent $\rho=1/100$. We next verify that, for every
fixed rational shift $v\in\mathbb Q$, the progression model $\widehat g$
matches $S$ in mean square where $B(\alpha)\le N^\rho$:
\begin{equation}\label{small}
 \int_{B(\alpha)\le N^\rho}\bigl|S(\alpha+v)-\widehat g(\alpha+v)\bigr|^2
               \dd\alpha=o(N).
\end{equation}
To prove \eqref{small}, put $Y=N^\rho$. For each integer $1\le d\le Y$,
the set of $\alpha\in\T$ satisfying $\|d\alpha\|\le Y/N$ has measure at
most $2Y/N$, so the domain of integration in \eqref{small} has total
measure at most $2Y^2/N=2N^{2\rho-1}$. By \eqref{translate}, every point
$\alpha$ in this domain satisfies $B(\alpha+v)\le N^{2\rho}$ once $N$ is
large enough, and may therefore be written as
\[
 \alpha+v=\frac ar+\beta,\qquad (a,r)=1,\qquad
 1\le r\le N^{2\rho},\qquad N|\beta|\le N^{2\rho}.
\]

For integers $0\le X\le N$, denote by $S_X$ and $\widehat g_X$ the partial
sums of $S$ and $\widehat g$ truncated at $n\le X$ (keeping $Q$ and $R$
fixed in the definition of $g$). By \eqref{character} and character
orthogonality, the error in $\sum_{n\le X,\,n\equiv b\bmod r}\Lambda(n)$
is at most $N^{0.51}$ for large $N$, uniformly in $X$ and in reduced
classes $(b,r)=1$. Subtracting the $\varphi(r)$ reduced classes from the
unrestricted sum $\psi(X)$ shows that the non-reduced classes carry total
weight at most $(1+\varphi(r))N^{0.51}$. Since $c_r(a)=\mu(r)$, summing
over residue classes modulo $r$ gives
\[
 \left|S_X(a/r)-\frac{\mu(r)}{\varphi(r)}X\right|
 \le 3rN^{0.51}\le N^{0.55}
\]
for all sufficiently large $N$ and all $0\le X\le N$.

To obtain the corresponding formula for $\widehat g_X(a/r)$, observe by
multiplicativity across the prime divisors of $Q$ that
\[
 \frac Q{\varphi(Q)}\,\1_{(n,Q)=1}
 =\sum_{t\mid Q}\frac{\mu(t)\,c_t(n)}{\varphi(t)},
\]
so that \eqref{model} expands as
\[
 g(n)=\1_{1\le n\le N}
       \sum_{t\mid Q}\sum_{\substack{l\le R\\(l,Q)=1}}
            \frac{\mu(tl)\,c_{tl}(n)}{\varphi(tl)} .
\]
For any modulus $m\ge1$, substituting $c_m(n)=\sum_{d\mid(m,n)}d\,\mu(m/d)$
gives
\[
 \sum_{1\le n\le X}c_m(n)\,e(an/r)
   =\sum_{d\mid m}d\,\mu(m/d)\left\{\frac Xd\,\1_{r\mid d}+O(r)\right\}
   =X\,\1_{m=r}+O\bigl(rm\tau(m)\bigr),
\]
because the progression of multiples of $d$ has exponential sum $X/d+O(1)$
when $r\mid d$ and $O(r)$ otherwise, while
$\sum_{r\mid d\mid m}\mu(m/d)=\1_{m=r}$. Since $r\le N^{2\rho}\le R$ for
large $N$, a squarefree $r$ arises as $m=tl$ precisely once, namely for
$t=(r,Q)$ and $l=r/t\le R$, producing the identical main term
$X\mu(r)/\varphi(r)$. Using $R\le N^{0.499}$ and
$m\tau(m)/\varphi(m)\ll_\ep m^\ep$, we see that the accumulated error in
$\widehat g_X(a/r)$ is likewise at most $N^{0.55}$ for large $N$. Partial
summation of $(S_X-\widehat g_X)(a/r)$ against $e(n\beta)$ now yields
\[
 \bigl|S(\alpha+v)-\widehat g(\alpha+v)\bigr|
       \le 2N^{0.55}(1+8N|\beta|)\le18N^{0.57},
\]
and multiplying the square of this bound by the measure $2N^{2\rho-1}$
bounds the integral in \eqref{small} by $648N^{0.16}=o(N)$.

On the remaining minor arcs $B(\alpha)>N^\rho$, we exploit the lacunarity
of the powers of $2$ by means of a finite Riesz product, showing that $V_i$
meets any rational grid whose denominator has a moderately large odd
divisor in only a small proportion of points; for a related block
decomposition see \cite[Section~2]{WP}.

\begin{lemma}\label{tube}
Let $v\in\mathbb Q$ be fixed and let $V=V_i$ for some $1\le i\le104$.
With $\ep_1=10^{-7}$, we have
\begin{equation}\label{tubes}
 \int_{V\cap\{B(\alpha)>N^\rho\}}
           \left(\frac{N^{1+\ep_1}}{B(\alpha+v)}\right)^{\!2}\dd\alpha
             \ll_v N^{1-2\ep_1}.
\end{equation}
\end{lemma}
\begin{proof}
Set $m=\lfloor L/512\rfloor$ and $\delta_1=5\cdot10^{-7}$, so that
$2^m\le N^{0.002}$ and $1024m\ge\log N$ for large $N$. We first prove that
whenever an integer $q\ge1$ possesses an odd divisor $d\ge2^m$, one has,
uniformly for all $\beta\in\R$,
\begin{equation}\label{disc}
 \frac1q\#\bigl\{a\bmod q:\beta+a/q\in V\bigr\}
                   \le 2048 N^{-\delta_1}.
\end{equation}

To establish \eqref{disc}, write $T_m(x)=\sum_{j=0}^{m-1}e(2^jx)$ and
consider the four non-negative Riesz products
\[
 R_c(x)=\prod_{j=0}^{m-1}\bigl\{1+0.01\mR\bigl(c\,e(2^jx)\bigr)\bigr\},
                  \qquad c\in\{1,-1,\mathrm i,-\mathrm i\}.
\]
Every non-constant term obtained on expanding $R_c(2^u x)$ ($u\ge0$) has
frequency $2^u k$ for a non-zero integer $k$ formed as a signed sum of
distinct powers $2^j$ ($0\le j<m$). Because the largest chosen power
exceeds the sum of all smaller ones, $0<|k|<2^m$; hence $d\nmid k$, and
since $d$ is odd and divides $q$, $q\nmid 2^u k$. Averaging over $a\bmod q$
therefore annihilates all non-constant frequencies and leaves
\[
 \frac1q\sum_{a\bmod q} R_c\bigl(2^u(\beta+a/q)\bigr)=1 .
\]
On the other hand, if $|T_m(x)|>0.2m$, at least one of the four choices of
$c$ satisfies $\mR(cT_m(x))>0.1m$. Using the elementary inequality
$\log(1+t)\ge t-2t^2$ for $|t|\le0.01$, we deduce for this $c$ that
\[
 R_c(x)\ge\exp\bigl(0.01\cdot0.1m-2(0.01)^2m\bigr)
 =\exp(0.0008m)\ge N^{\delta_1}.
\]
Now every $\alpha\in V_i$ satisfies $|z(\alpha)|\ge|z(\alpha)-b|-b>r_1-b>0.24$.
Partitioning the first $512m$ terms of $Lz(\alpha)$ into $512$ consecutive
blocks of length $m$ starting at $u=1,1+m,\ldots,1+511m$, we see that at
least one block must satisfy $|T_m(2^u\alpha)|>0.2m$, since the remaining
$L-512m\le511$ exponents contribute at most $511$ in modulus and
$0.2L+511<0.24L$ for large $N$. Consequently, at every point
$\alpha=\beta+a/q\in V$, the sum of $R_c(2^u\alpha)$ over the $4$ values
of $c$ and the $512$ block offsets $u$ is at least $N^{\delta_1}$;
averaging over $a\bmod q$ yields \eqref{disc}.

Now decompose the minor-arc range $N^\rho<B(\alpha)\le N+1$ into dyadic
shells $Y/2<B(\alpha)\le Y$ with $N^\rho<Y\le2(N+1)$. Any $\alpha$ in such
a shell satisfies $\|q\alpha\|\le Y/N$ for some denominator
$1\le q\le\min(Y,N+1)$. For a fixed $q$, the strip
$\{\alpha\in\T:\|q\alpha\|\le Y/N\}$ has measure at most $2Y/N$ and is
invariant under translation by $a/q$. We separate the denominators $q\le Y$
into two classes:
\begin{itemize}
\item If $q$ has an odd divisor $d\ge2^m$, averaging $\1_V$ over the $q$
shifts $a/q$ via \eqref{disc} bounds the measure of $V$ inside the strip
by $2048N^{-\delta_1}\cdot(2Y/N)$; summing over at most $Y$ such
denominators contributes at most $4096Y^2 N^{-1-\delta_1}$.
\item Otherwise, $q$ has the form $2^j d$ with $d<2^m$ odd and
$2^j\le N+1$. There are fewer than $2^m\log_2\,(2N+2)<N^{0.005}$ such
denominators for large $N$, and since $Y>N^\rho=N^{0.01}$ gives
$N^{0.005}\le YN^{-\delta_1}$, their strips have total measure at most
$N^{0.005}\cdot(2Y/N)\le 2Y^2 N^{-1-\delta_1}$.
\end{itemize}
Adding the two bounds shows that $V\cap\{Y/2<B(\alpha)\le Y\}$ has measure
at most $4098Y^2 N^{-1-\delta_1}$. Since \eqref{translate} gives
$B(\alpha+v)\ge(2q_v)^{-1}Y$ on this shell, the integrand in
\eqref{tubes} does not exceed $(2q_v N^{1+\ep_1}/Y)^2$. Multiplying by the
measure bound and summing over the $O(\log N)$ dyadic values of $Y$ yields
$\ll_v N^{1+2\ep_1-\delta_1}\log N\ll_v N^{1-2\ep_1}$, as $\delta_1=5\ep_1$.
\end{proof}

We close this section with two standard bounds for geometric sums and two
mean-square comparisons. First, for any non-negative integers $H_l$ with
$lH_l\le N$, we have
\begin{align}
 \bigl|\widehat{u_d^*}(\alpha)\bigr|&\ll N^{o(1)}\frac{N}{B(\alpha)}
                           &&(1\le d\le N),\label{u}\\
 \sum_{1\le l\le K}|D_{H_l}(l\alpha)|
    &\ll\log(2N)\left\{K+\frac{N}{B(\alpha)}\right\}
                           &&(1\le K\le N).\label{type1}
\end{align}
To see \eqref{u}, expand $\1_{(n,d)=1}=\sum_{l\mid(n,d)}\mu(l)$; each
divisor $l\mid d$ contributes a geometric progression of length
$H_l=\lfloor N/l\rfloor$, and the elementary inequality
$|D_{H_l}(l\alpha)|\le\min(H_l,(2\|l\alpha\|)^{-1})$ implies
\[
 |D_{H_l}(l\alpha)|\,\bigl\{l+N\|l\alpha\|\bigr\}\le N+\frac N2,
\]
so summing over $l\mid d$ and using $\tau(d)d/\varphi(d)=N^{o(1)}$ gives
\eqref{u} uniformly in $1\le d\le N$.

To verify \eqref{type1}, let $A(T)$ count the indices $1\le l\le K$ for
which $|D_{H_l}(l\alpha)|\ge T$, where $1\le T\le N$. We claim that
\[
 T A(T)\le 10 K+\frac{5N}{B(\alpha)}.
\]
Write $y_l=l\alpha-m_l$ with $m_l\in\Z$ chosen so that $|y_l|=\|l\alpha\|$,
and set $X=\max(1/K,T/N)$. Every index $l$ counted by $A(T)$ satisfies
$T\le H_l\le N/l$ (hence $Xl\le1$) as well as $T|y_l|\le1$. Choose
$q\in\{1,\ldots,K\}$ so as to minimize $\delta=Xq+T|y_q|$. Assuming as we
may that $A(T)>0$, we have $TB(\alpha)/N\le\delta\le2$. For every $l$
counted by $A(T)$, the determinant $qy_l-ly_q=lm_q-qm_l=j$ is an integer
satisfying
\[
 |j|\le q|y_l|+l|y_q|\le\frac qT+K|y_q|\le\frac{K\delta}{T},
\]
since $KX\ge1$. Set $\epsilon_0=1$ if $y_q\ge0$ and $\epsilon_0=-1$ if
$y_q<0$. For each fixed $j$, the quantities $1+Xl+\epsilon_0 Ty_l$ lie in
$[0,3]$; moreover, for any two indices $l'>l$ on the same line
$qy_l-ly_q=j$, we have $q(y_{l'}-y_l)=(l'-l)y_q$, so $y_{l'}-y_l$ shares
the sign of $y_q$ and their spacing satisfies
\[
 X(l'-l)+\epsilon_0 T(y_{l'}-y_l)
 =X(l'-l)+T|y_{l'}-y_l|
 \ge X(l'-l)+T\bigl\|(l'-l)\alpha\bigr\|\ge\delta
\]
by the minimality of $\delta$ (as $1\le l'-l\le K$). Thus each of the at
most $1+2K\delta/T$ lines contains at most $1+3/\delta\le5/\delta$ points,
proving the claimed bound for $TA(T)$. Summing $2TA(T)$ over
$T=1,2,4,\ldots\le N$ and allowing $K$ for summands below $1$ yields
\eqref{type1}.

Inserting $\1_{(n,Q)=1}=\sum_{t\mid(n,Q)}\mu(t)$ into the divisor
expansion \eqref{divexp} of $g(n)$ (where $\omega_d=0$ unless $(d,Q)=1$, so
that each pair $(d,t)$ specifies a progression of difference $dt$) and
applying \eqref{type1} at $t\alpha$ together with
$B(\alpha)\le tB(t\alpha)$, we obtain
\[
 |\widehat g(\alpha)|\ll_Q (\log N)^3\left\{R+\frac{N}{B(\alpha)}\right\}.
\]
Since $R^2\le N^{0.998}$, Lemma~\ref{tube} implies that
$\int_{V\cap\{B(\alpha)>N^\rho\}}|\widehat g(\alpha+v)|^2\dd\alpha=o(N)$
for every fixed $v\in\mathbb Q$. Finally, we note the global comparison
\begin{equation}\label{Sprime}
 \int_\T\bigl|\widehat P(\alpha)-S(\alpha)\bigr|^2\dd\alpha=o(N).
\end{equation}
Indeed, write $\psi(x)=\sum_{n\le x}\Lambda(n)$ and
$\vartheta(x)=\sum_{p\le x}\log p$. Every prime $p\in I$ satisfies
$\log p\ge\tfrac12\log N$ for large $N$ and $\log N-\log p\le10\log\log N$,
so that
\[
 (\log N-\log p)^2\le\frac{200(\log\log N)^2}{\log N}\log p .
\]
By Parseval's identity, the integral in \eqref{Sprime} does not exceed
\[
 \frac{200(\log\log N)^2}{\log N}\psi(N)
 +(\log N)\bigl\{\psi\bigl(N(\log N)^{-10}\bigr)+\psi(N)-\vartheta(N)\bigr\},
\]
which is $o(N)$ by Chebyshev's elementary estimates $\psi(x)\ll x$ and
$\psi(x)-\vartheta(x)\ll\sqrt x\,\log x$.

\section{Large values of the sum over powers of two}\label{polys}

In this section and the next two, we fix an index $1\le i\le104$ and
write $t=t_i$, $r=r_i$ and $V=V_i$ as in \eqref{levels}. For any
trigonometric polynomial $H(\alpha)=\sum_{j\in\Z}h_j\,e(j\alpha)$, we write
$\|H\|_{\mathrm A}=\sum_{j\in\Z}|h_j|$ for its $\ell^1$-Fourier norm and
$\deg H=\max\{|j|:h_j\ne0\}$ for its degree. In order to control the
bilinear kernel in \eqref{row} below, we require a positive majorant of
$\1_V$ whose mean and $\ell^1$-Fourier norm are simultaneously controlled
at an arbitrary scale $Z\le N^{t+\eta}$.

\begin{prop}\label{majorants}
Set $\eta=\kappa=10^{-6}$. Then
\begin{equation}\label{measure}
 \meas(V)\ll N^{-t-\kappa}.
\end{equation}
Furthermore, put $\gamma=10^{-7}$. For every integer $Z$ in the range
$N^\gamma\le Z\le N^{t+\eta}$, there exists a real trigonometric
polynomial $H=H_{N,Z}$ satisfying
\begin{equation}\label{major}
 H\ge\1_V,\qquad Z\int_\T H(\alpha)\dd\alpha\ll Z^{-\kappa},
 \qquad \|H\|_{\mathrm A}\ll Z^{1-\kappa},\qquad \deg H\le N .
\end{equation}
The same bounds hold for any translate of $V$.
\end{prop}

\subsection{Exponential moments}

Let $J=64$ and consider the $2J=128$ equally spaced
directions $\theta=j\pi/J$ ($-J<j\le J$). Define
\[
 \phi_\theta(x)=\cos(2\pi x-\theta)=\mR\bigl(e^{-i\theta}\,e(x)\bigr),\qquad
 h_\theta=r\cos\Bigl(\frac{\pi}{2J}\Bigr)+b\cos\theta.
\]
For every $\alpha\in V$, the complex number $z(\alpha)-b$ has modulus
exceeding $r$ and forms an angle of at most $\pi/(2J)$ with at least one
ray $e^{i\theta}$; for that direction $\theta$, projecting $z(\alpha)=(z(\alpha)-b)+b$
onto $e^{i\theta}$ gives
\begin{equation}\label{dir}
 \frac1L\sum_{\nu=1}^L\phi_\theta(2^\nu\alpha)>h_\theta.
\end{equation}
Because $\phi_{-\theta}(-x)=\phi_\theta(x)$ and $h_{-\theta}=h_\theta$,
conjugation reduces the numerical computations to the $65$ directions
$0\le j\le J$ (compare \cite[Section~7]{HBP} and \cite{EH3}).

For each tilt parameter $s=k/100$ ($-200\le k\le200$), let $P_\theta(s)$
denote the certified upper pressure value constructed in
Appendix~\ref{verifyapp}. We first show that
\begin{equation}\label{exp}
 \int_\T \exp\Biggl(s\sum_{\nu=0}^{n-1}\phi_\theta(2^\nu x)\Biggr)\dd x
             \ll_{\theta,s}\exp\bigl(nP_\theta(s)\bigr)\qquad(n\ge0).
\end{equation}
To prove \eqref{exp}, introduce the positive transfer operator associated
with the doubling map on $\T$:
\[
 T f(x)=\frac12\sum_{2y\equiv x\bmod1}e^{s\phi_\theta(y)}\,f(y).
\]
Suppose that $f$ is a continuous test function on $\T$ satisfying
$1\le f\le C$ and the pointwise sub-eigenfunction bound
$Tf\le e^{P_\theta(s)}f$; the explicit trigonometric test functions
certified in Appendix~\ref{verifyapp} satisfy these conditions with
$C=200$. Then, for every non-negative continuous function $G$ on $\T$,
splitting into $y$ and $y+1/2$ and using the measure-preserving property
of $x\mapsto2x\bmod1$ yields
\[
 \int_\T f(x)\,e^{s\phi_\theta(x)}\,G(2x)\dd x
    =\int_\T Tf(x)\,G(x)\dd x
    \le e^{P_\theta(s)}\int_\T f(x)\,G(x)\dd x.
\]
Iterating this inequality $m$ times and using $1\le f\le C$ at the two
ends, we obtain
\begin{equation}\label{future}
 \int_\T \exp\Biggl(s\sum_{\nu=0}^{m-1}\phi_\theta(2^\nu x)\Biggr)\,
         G(2^m x)\dd x
       \le C e^{mP_\theta(s)}\int_\T G(x)\dd x ,
\end{equation}
which immediately implies \eqref{exp} upon setting $G=1$.

Define the discrete Legendre transform
\[
 I_\theta(x)=\max_{-200\le k\le200}
      \left\{\frac{k}{100}x-P_\theta\,\Bigl(\frac{k}{100}\Bigr)\right\}.
\]
Let $X_n=X_n(x)$ denote the arithmetic mean of $\phi_\theta(2^\nu x)$ over
either a single block or two disjoint blocks of consecutive exponents of
combined length $n$, where $x$ is distributed uniformly on $\T$. By
invariance under doubling we may shift the first block to start at
$\nu=0$. If the two blocks have lengths $m$ and $n-m$ separated by a gap
$a\ge0$, applying \eqref{future} first with
$G(x)=\exp(s\sum_{\nu=a}^{a+n-m-1}\phi_\theta(2^\nu x))$ and then a second
time to $\int_\T G(x)\dd x$ gives
\[
 \E e^{nsX_n}\le C^2 e^{nP_\theta(s)} ,
\]
uniformly in the block lengths and the gap $a$. Consequently, for any
continuous real-valued function $U$ on $[-1,1]$,
\begin{equation}\label{laplace}
 \E\,\exp\bigl\{nU(X_n)\bigr\}\le 401 C^2
      \exp\Bigl(n\max_{[-1,1]}(U-I_\theta)\Bigr),
\end{equation}
uniformly in the block configuration: indeed, on the subset of $\T$ where
the maximum defining $I_\theta(X_n)$ is attained at a given tilt $s$, we
have $U(X_n)\le\max_{[-1,1]}(U-I_\theta)+sX_n-P_\theta(s)$, and summing
the resulting exponential bound over all $401$ grid values of $s$ proves
\eqref{laplace}.

\subsection{Choice of an algebraic polynomial}

We next construct a one-variable algebraic polynomial whose normalized
square majorizes $\1_{[h_\theta,\infty)}$ on $[-1,1]$, has small
expectation via \eqref{laplace}, and has degree small enough to limit the
number of Fourier frequencies generated upon substitution of $X_n$.

Let $T_j(\cos v)=\cos(jv)$ denote the $j$-th Chebyshev polynomial of the
first kind. For each pair $(t,\theta)$, the certificate table
\file{masks.txt} supplies rational parameters $c,d$ and coefficients
$a_2,\ldots,a_{18}$. From these we determine $a_1$ and the normalized
degree parameter $\beta$ by the two linear relations
\begin{equation}\label{beta}
 \sum_{\substack{1\le j\le18\\2\nmid j}}j a_j=0,\qquad
 2\beta=\sum_{\substack{1\le j\le18\\2\mid j}}j a_j ,
\end{equation}
and define on $[-1,1]$ the potential profile $V_0$ and zero-density weight
$w_0$ by
\[
 V_0(y)=\sum_{j=1}^{18}a_jT_j(y),\qquad
 w_0(y)=\beta-\frac12\sum_{j=1}^{18}j a_j T_j(y).
\]
Because $T_j(\pm1)=(\pm1)^j$, the relations \eqref{beta} ensure that
$w_0(1)=w_0(-1)=0$, so that $w_0(y)=(1-y^2)W_0(y)$ for a polynomial $W_0$
of degree at most $16$. In every row of the table we have $d>0$,
$0<\beta<1/3$ (which will ensure $0<\rho<1$ in our frequency count below),
and the strict positivity conditions
\begin{equation}\label{bern}
 V_0''(y)>0,\qquad W_0(y)>0\qquad(-1\le y\le1);
\end{equation}
finite rational tests verifying \eqref{bern} and all subsequent numerical
conditions are detailed in Appendix~\ref{verifyapp}.

Setting $y=(x-c)/d$, we extend $V_0$ to a continuous potential $U(x)$ on
$\R$ by putting
\begin{equation}\label{potential}
 U(x)=
 \begin{cases}
 V_0(y), & |y|\le1,\\[3pt]
 2\beta g+\displaystyle\sum_{j=1}^{18}a_j(\sgn y)^j e^{-jg},
           & |y|>1,\quad g=\arcosh |y|.
 \end{cases}
\end{equation}
The weight $w_0(\cos v)\dd v/(2\pi)$ on the circle has mass $\beta$.
We shall recover the differences $U(x)-U(h_\theta)$ from the logarithms
of the squared distance ratios for the zeros $c+d\cos v$, using a
discretization at roots of unity. On each of the two exterior
rays $(-\infty,c-d]$ and $[c+d,\infty)$, the graph of $U$ lies below its
tangent line at the nearer endpoint $c\mp d$, and on $[c+d,\infty)$ the
function $U$ is non-decreasing; both properties are verified directly in
Appendix~\ref{verifyapp}.

For $0<\beta<1/3$, introduce the binary signed-digit entropy function
\begin{equation}\label{entropy}
 {\mathcal H}(\beta)=(1-\beta)\log(1-\beta)-\beta\log\beta
      -(1-2\beta)\log(1-2\beta)+\beta\log2 .
\end{equation}
The numerical inequalities certified across all rows of the table are
\begin{align}
 h_\theta&>c+d,\qquad
 J_\theta=U(h_\theta)-\max_{[-1,1]}(U-I_\theta),\notag\\
 \frac{J_\theta}{\log2}&\ge t+\Delta,\qquad
 \frac{{\mathcal H}(\beta)-J_\theta}{\log2}\le t-\Delta,
 \qquad \Delta=9791\cdot10^{-9}.                         \label{witness}
\end{align}

\subsection{Placing the zeros}

Fix $\theta$, write $h=h_\theta$ for brevity, and put $\ep=\kappa\log 2$.
We now construct a monic real polynomial $p_n$ of degree $k\le n\beta$,
having all its zeros strictly below $h$, such that for all sufficiently
large $n$,
\begin{equation}\label{poly}
 Q_n(x)=\frac{p_n(x)^2}{p_n(h)^2}\ge\1_{[h,\infty)}(x)\quad(x\in\R),\qquad
 Q_n(x)\le e^{n\{U(x)-U(h)+\ep\}}\quad(-1\le x\le1).
\end{equation}
Since all zeros of $p_n$ lie to the left of $h$, every linear factor is
positive and increasing on $[h,\infty)$, which makes the first inequality
in \eqref{poly} immediate. We establish the second inequality uniformly on
$[-1,1]$, including in the vicinity of the zeros of $p_n$.

To each $x\in\R$ associate the Joukowski parameter $v\in\mathbb C$ defined
by
\[
 2(x-c)v=d(1+v^2),\qquad 0<|v|\le1 ,
\]
namely $v=e^{i\arccos y}$ when $|y|\le1$ and $v=(\sgn y)e^{-g}$ when
$|y|>1$, with $y=(x-c)/d$ and $g=\arcosh|y|$ as in \eqref{potential}.
Since $h>c+d$, the parameter $w\in\mathbb C$ corresponding to $x=h$
satisfies $0<w<1$. Notice that in all cases
\[
 V_1(v)=\sum_{j=1}^{18}a_j\mR(v^j)\qquad\text{satisfies}\qquad
 U(x)=-2\beta\log|v|+V_1(v).
\]

Fix parameters $w<\rho<1$ and $K\ge18$ (to be chosen shortly in terms of
$\ep$ alone), and set
\[
 E=\frac{\rho^{K+1}}{1-\rho},\qquad
 L_K(v,z)=-2\sum_{j=1}^K\frac{\mR(v^j)\,\mR(z^j)}j .
\]
For any $|z|=1$ and any complex $v$ with $|v|\le\rho$, expanding
$\log(1-vz)$ and $\log(1-v\bar z)$ in power series and noting that
$\mR(v^j z^j)+\mR(v^j\bar z^j)=2\mR(v^j)\,\mR(z^j)$ gives the truncation
bound
\[
 \bigl|\log|1-vz|+\log|1-v\bar z|-L_K(v,z)\bigr|\le2E .
\]
For $u=c+d\mR z$ ($|z|=1$), the Joukowski relation yields the algebraic
identity $2|x-u|\,|v|=d\,|1-vz|\,|1-v\bar z|$. Furthermore, for every
$|\zeta|\le1$ and $0<\rho<1$ we have $\rho|1-\zeta|\le|1-\rho\zeta|$
(since $|1-\rho\zeta|^2-\rho^2|1-\zeta|^2=(1-\rho)(1+\rho-2\rho\mR\zeta)\ge(1-\rho)^2>0$).
Applying this at $\zeta=vz$ and $\zeta=v\bar z$ when $|v|\le1$, dividing
by $2|h-u|\,w=d\,|1-wz|\,|1-w\bar z|$, and invoking the truncation bound at
$\rho v$ and at $w$, we obtain
\begin{align*}
 \left|\frac{x-u}{h-u}\right| &\le\exp F(v,z),\\
 F(v,z)&=\log w-\log|v|-2\log\rho+4E
              +L_K(\rho v,z)-L_K(w,z).
\end{align*}
Observe also that because $|v|\le1$, $\rho<1$, $E>0$ and
$|L_K(\cdot,z)|\le2K$, we have the uniform lower bound
$F(v,z)\ge\log w-4K$ for all $x\in\R$ and $|z|=1$, even when $x=u$.

Now set $M=K+19$ and let $z$ run over the $M$-th roots of unity, assigning
to each root the non-negative weight $b_z=w_0(\mR z)/M\ge0$ (positivity
follows from \eqref{bern}). Because the product $w_0(\mR z)\,\mR(z^j)$
involves frequencies at most $18+K<M$, discrete Fourier orthogonality modulo
$M$ yields
\[
 \sum_{z^M=1} b_z=\beta,\qquad
 \sum_{z^M=1} b_z\,\mR(z^j)=
 \begin{cases}-ja_j/4,&1\le j\le18,\\0,&18<j\le K.\end{cases}
\]
Summing $F(v,z)$ against $2b_z$ therefore gives
\[
 2\sum_{z^M=1} b_z\,F(v,z)
 \le U(x)-U(h)+\sum_{j=1}^{18}|a_j|(1-\rho^j)
                  -4\beta\log\rho+8\beta E .
\]
We first choose $\rho\in(w,1)$ sufficiently close to $1$ and then fix
$K\ge18$ sufficiently large so that the final three error terms on the
right sum to at most $\ep/2$; both $\rho$ and $K$ (and hence $M$) are
independent of $n$ and $x$.

Finally, define $p_n(x)=\prod_{z^M=1}(x-c-d\mR z)^{\lfloor nb_z\rfloor}$,
combining multiplicities whenever $\mR z=\mR\bar z$. Then
$\deg p_n=\sum_z\lfloor nb_z\rfloor\le n\beta$, and all zeros lie in
$[c-d,c+d]\subset(-\infty,h)$. Writing
$\lfloor nb_z\rfloor=nb_z-\{nb_z\}$ with $0\le\{nb_z\}<1$ and using the
lower bound $F(v,z)\ge\log w-4K$ (noting that $4K-\log w>0$) to control
the negative of the fractional-part terms, we conclude that
\[
 Q_n(x)\le\exp\Biggl(2\sum_{z^M=1}\lfloor nb_z\rfloor\,F(v,z)\Biggr)
 \le\exp\bigl\{n\bigl(U(x)-U(h)+\ep/2\bigr)+2M(4K-\log w)\bigr\}.
\]
For all sufficiently large $n$, the constant $2M(4K-\log w)$ is at most
$n\ep/2$, which proves \eqref{poly}. Substituting \eqref{poly} into
\eqref{laplace} (with $C=200$) immediately gives
\begin{equation}\label{qn}
 \E Q_n(X_n)\le 401\cdot200^2\exp\bigl\{-n(J_\theta-\ep)\bigr\}.
\end{equation}

\subsection{The number of frequencies}

To bound $\|Q_n(X_n)\|_{\mathrm A}$, we first estimate the number of
distinct Fourier frequencies appearing in $p_n(X_n)$ prior to squaring.
Define the minimum signed-binary length $l:\Z\to\Z_{\ge0}$ by $l(0)=0$,
$l(1)=1$, $l(-m)=l(m)$, and for $m\ge1$,
\[
 l(2m)=l(m),\qquad l(2m+1)=1+\min\bigl\{l(m),\,l(m+1)\bigr\}.
\]
These recurrence relations remain valid for all $m\in\Z$. A straightforward
induction on $m\ge0$, splitting into even and odd parities, shows that
$|l(m+1)-l(m)|\le1$, whence $l(2m\pm1)\ge l(m)$ and
$l(4m\pm1)=1+l(m)$. Another induction on $a\ge0$ then gives
$l(m\pm2^a)\le l(m)+1$, which implies that any integer expressible as a
signed sum of at most $k$ powers of two satisfies $l(m)\le k$.

For any parameter $0<\rho<1$, define the generating sums
\[
 W_m=\sum_{|j|\le 2^m}\rho^{l(j)}\quad(m\ge0),\qquad
 v=\frac{1+\sqrt{1+8\rho}}2 .
\]
The even indices in $W_{m+2}$ are $2j$ with $|j|\le2^{m+1}$. The odd
ones are covered by $4j\pm1$ with $|j|\le2^m$, including two extra
endpoints. Since $l(4j\pm1)=1+l(j)$, we obtain
\[
 W_{m+2}\le W_{m+1}+2\rho W_m,\qquad W_m\le5v^m ,
\]
the second inequality following by induction from $W_0=1+2\rho\le3$,
$W_1=1+4\rho\le5$ and the characteristic equation $v^2=v+2\rho$.

Now suppose that $X_n$ is formed from two blocks starting at exponents
$a,b$ with lengths $m_1,m_2$ satisfying $m_1+m_2=n$ (allowing $m_2=0$).
Since $\deg p_n=k\le n\beta$, every frequency of $p_n(X_n)$ has the form
$2^a j_1+2^b j_2$, where the integers $j_1,j_2$ satisfy
\[
 |j_i|\le k2^{m_i}\quad(i=1,2),\qquad l(j_1)+l(j_2)\le k .
\]
Putting $q=1+\lfloor\log_2\,(k+1)\rfloor$, so that $k<2^q\le2(k+1)$, we see
that $|j_i|\le2^{m_i+q}$ and $1\le\rho^{-k}\,\rho^{l(j_1)+l(j_2)}$. Hence
the number of distinct frequencies of $p_n(X_n)$ does not exceed
\[
 \rho^{-k} W_{m_1+q} W_{m_2+q}
 \le 25v^{n+2q}\,\rho^{-k}
 \le 100(k+1)^2\,v^n\rho^{-k},
\]
since $v<(1+3)/2=2$ gives $v^q\le2^q\le2(k+1)$. Specializing to
\[
 v=\frac{1-\beta}{1-2\beta},\qquad
 \rho=\frac{v^2-v}{2}=\frac{\beta(1-\beta)}{2(1-2\beta)^2},
\]
we observe that $0<\beta<1/3$ ensures
$1-\rho=(1-3\beta)(2-3\beta)/(2(1-2\beta)^2)>0$, so $0<\rho<1$, while
$k\le n\beta$ gives $\rho^{-k}\le\rho^{-n\beta}$ and
$\log v-\beta\log\rho=\mathcal H(\beta)$. Thus $p_n(X_n)$ contains at most
\begin{equation}\label{support}
 100(k+1)^2\exp\bigl\{n{\mathcal H}(\beta)\bigr\}
\end{equation}
distinct frequencies.

\subsection{Proof of Proposition \ref{majorants}}

Given $Z$ in the range $N^\gamma\le Z\le N^{t+\eta}$, set
\[
 n=\min\bigl\{L,\,\lfloor(\log_2 Z)/t\rfloor\bigr\},
\]
and consider the $L$ cyclic windows of length $n$ taken from the exponent
set $\{1,\ldots,L\}$. Because each exponent belongs to exactly $n$ cyclic
windows, if \eqref{dir} holds for some direction $\theta$, at least one
cyclic window must have window average exceeding $h_\theta$. Notice also
that any cyclic window wrapping around $L$ splits into two disjoint
consecutive blocks of total length $n$, to which \eqref{qn} and
\eqref{support} apply verbatim. Defining $H(\alpha)$ to be the sum of
$Q_{n,\theta}(X_n(\alpha))$ over all $128$ directions $\theta$ and all $L$
cyclic windows, we immediately obtain $H\ge\1_V$ from \eqref{poly}.

To bound $\|H\|_{\mathrm A}$, write $M_n$ for the number of frequencies in
$p_n(X_n)$. By Cauchy's inequality and Parseval's identity,
$\|p_n(X_n)\|_{\mathrm A}^2\le M_n\,\E|p_n(X_n)|^2$, and submultiplicativity
of $\|\cdot\|_{\mathrm A}$ together with \eqref{qn} and \eqref{support}
gives
\[
 \|Q_n(X_n)\|_{\mathrm A}
 \le \frac{\|p_n(X_n)\|_{\mathrm A}^2}{p_n(h_\theta)^2}
 \le \frac{M_n\,\E|p_n(X_n)|^2}{p_n(h_\theta)^2}
 \ll(n+1)^2\exp\bigl\{n\bigl({\mathcal H}(\beta)-J_\theta+\ep\bigr)\bigr\}.
\]
To translate the exponential bounds in $n$ into powers of $Z$, note that
for all sufficiently large $N$,
\[
 t\le\frac{\log Z}{n\log 2}\le t+2\kappa :
\]
the left inequality is immediate from $n\le(\log_2 Z)/t$, while the right
follows from $(\log N)/L\to\log2$ and $Z\le N^{t+\kappa}$ when $n=L$, and
from $(\log_2 Z)/t<n+1$ together with $n\gg_\gamma L\to\infty$ when
$n<L$. By \eqref{witness}, our margin satisfies
$\Delta-\ep/\log2=\Delta-\kappa>8\kappa$, leaving a saving of at least
$8\kappa$ in the base-$2$ exponent of both $\E Q_n(X_n)$ and
$\|Q_n(X_n)\|_{\mathrm A}$. Absorbing the $128L$ summands and all
polynomial factors in $n$ into $2^{\kappa n}$ for large $N$, we find that
\[
 \int_\T H(\alpha)\dd\alpha\le 2^{-n(t+7\kappa)},\qquad
 \|H\|_{\mathrm A}\le 2^{n(t-7\kappa)} .
\]
Since $(1+\kappa)(t+2\kappa)<t+7\kappa$ and $t-7\kappa<(1-\kappa)t$ (as
$t<1$ and $\kappa=10^{-6}$), these bounds imply both
$Z\int_\T H\ll Z^{-\kappa}$ and $\|H\|_{\mathrm A}\ll Z^{1-\kappa}$.
Furthermore, each squared polynomial $Q_n(X_n)$ has degree at most
$2k\cdot2^L\le2L\cdot2^L<N$ for large $N$. Because translation on $\T$
preserves positivity, the mean, the degree and the $\ell^1$-Fourier norm,
the same conclusions hold for any translate of $V$. Finally, specializing
\eqref{major} to $Z=\lfloor N^{t+\eta}\rfloor\ge\tfrac12 N^{t+\kappa}$ and
using $\meas(V)\le\int_\T H$ yields \eqref{measure}.\qed

\section{A divisor sum for a restricted mean square}\label{transfer}

With the trigonometric majorants of Proposition~\ref{majorants} in hand, we
now replace the progression model $g$ on $V=V_i$ by a divisor sum $W$
supported on integers having no prime factor below
$N^t$. Let $\pmin(n)$ and $\pmax(n)$ denote the least and greatest prime
factors of a positive integer $n$, with the conventions $\pmin(1)=+\infty$
and $\pmax(1)=1$, and write $\log_N x=(\log x)/\log N$. With $t=t_i$ fixed
as in Section~\ref{polys}, we put
\[
 h=\frac{1+t}{2},\qquad Z_0=N^t .
\]
Let $c_*:\R\to\R$ be the bounded step function specified in
Appendix~\ref{quadapp} for row $i$; it vanishes outside $[0,h)$. We define
the sifted divisor model
\begin{equation}\label{W}
 W(n)=(\log N)\,\1_{n\in I}\,\1_{\pmin(n)\ge Z_0}
             \sum_{d\mid n}\mu(d)\,c_*(\log_N d).
\end{equation}
In the present section we use only that $c_*$ is bounded and vanishes
off $[0,h)$. The specific
numerical profile of $c_*$ enters in Section~\ref{roughsec}. Our use of
cyclic windows together with a positive bilinear kernel owes much to the
work of Droll \cite{D4,DE}.

\begin{prop}\label{transferprop}
For $V=V_i$, $t=t_i$ and $W$ defined by \eqref{W}, we have
\begin{equation}\label{replace}
 E_N(V)\le\frac1{2N}\sum_{a\in\Z}w(a)^2\,
                      \bigl(((P-W)*D)(a)\bigr)^2+o(1).
\end{equation}
\end{prop}

\subsection{A test function}

Denote by $F_W$ the Fourier transform of $w\cdot((P-W)*D)$. For any
square-integrable function $f$ on $\T$ vanishing outside $V$, the identity
$|F|^2=|F_W|^2+|F-f|^2-|F_W-f|^2+2\mR((F-F_W)\overline f)$ yields the
duality inequality
\begin{equation}\label{duality}
 \int_V |F(\alpha)|^2\dd\alpha
 \le \int_\T |F_W(\alpha)|^2\dd\alpha+\int_V |F(\alpha)-f(\alpha)|^2\dd\alpha
               +2\left|\int_\T \bigl(F(\alpha)-F_W(\alpha)\bigr)\,
                               \overline{f(\alpha)}\dd\alpha\right|.
\end{equation}
Since $\int_\T |F_W|^2\dd\alpha$ equals the sum on the right-hand side of
\eqref{replace} before division by $2N$, Proposition~\ref{transferprop}
will follow once we construct a test function $f$ supported on $V$ for
which the last two terms in \eqref{duality} are $o(N)$.

Because $w$ has fixed period $q_0$, we may expand it into its finite
Fourier series $w(n)=\sum_{v\in\cA}w_v\,e(nv)$ over the rational set
$\cA=\{a/q_0:0\le a<q_0\}$. Set $V'=V\cap\{B(\alpha)>N^\rho\}$, fix
$\ep=\ep_1=10^{-7}$ as in Lemma~\ref{tube}, and define
\begin{align*}
 \Omega_v&=\bigl\{\alpha\in V':|S(\alpha+v)|>2N^{1+\ep}/B(\alpha+v)\bigr\},\\
 f(\alpha)&=\sum_{v\in\cA}w_v\,z(\alpha+v)\,
                        S(\alpha+v)\,\1_{\Omega_v}(\alpha).
\end{align*}
To compare $F$ with $f$ on $V$, write
\[
 F(\alpha)=\sum_{v\in\cA}w_v\,z(\alpha+v)\,
                        \bigl(\widehat P(\alpha+v)-\widehat g(\alpha+v)\bigr).
\]
Here $\#\cA=q_0$ is fixed and $|z|\le1$. Replacing $\widehat P$ by $S$
costs $o(N)$ in squared $L^2(\T)$ norm by \eqref{Sprime}. On the major-arc slice
$V\setminus V'$, the difference $S(\alpha+v)-\widehat g(\alpha+v)$ has
mean square $o(N)$ by \eqref{small}. On the minor-arc slice $V'$, the
estimate following \eqref{type1} gives
$\int_{V'}|\widehat g(\alpha+v)|^2\dd\alpha=o(N)$, while on
$V'\setminus\Omega_v$ the definition of $\Omega_v$ and Lemma~\ref{tube}
give $\int_{V'\setminus\Omega_v}|S(\alpha+v)|^2\dd\alpha\ll_v N^{1-2\ep}=o(N)$.
Combining these estimates with the global bound $\int_\T|F|^2\dd\alpha\ll N$
from \eqref{full}, we obtain
\begin{equation}\label{approxf}
 \int_V|F(\alpha)-f(\alpha)|^2\dd\alpha=o(N),\qquad
 \int_\T|f(\alpha)|^2\dd\alpha\ll N.
\end{equation}
Furthermore, by \eqref{u}, for all sufficiently large $N$ and every
$\alpha\in\Omega_{v'}$ we have $|\widehat{u_d^*}(\alpha+v')|\le N^{1+\ep}/B(\alpha+v')<\tfrac12|S(\alpha+v')|$,
and therefore
\begin{equation}\label{trim}
 |S(\alpha+v')|\le 2\bigl|S(\alpha+v')-\widehat{u_d^*}(\alpha+v')\bigr|
               \qquad(1\le d\le N).
\end{equation}

Turning to the inner product in \eqref{duality}, we expand
\[
 F(\alpha)-F_W(\alpha)=\sum_{v\in\cA}w_v\,z(\alpha+v)\,
                          \bigl(\widehat W(\alpha+v)-\widehat g(\alpha+v)\bigr).
\]
Since $f$ is supported on $V'$, Cauchy's inequality together with
$\int_{V'}|\widehat g(\alpha+v)|^2\dd\alpha=o(N)$ and \eqref{approxf}
eliminates the $\widehat g$ terms. It remains only to show that, for each
fixed $v\in\cA$,
\begin{equation}\label{test}
 \int_\T \widehat W(\alpha+v)\,z(\alpha+v)\,\overline{f(\alpha)}
                  \dd\alpha=o(N).
\end{equation}

\subsection{Decomposition of the divisor sum}

Set $\gamma=10^{-7}$ and $Z_1=N^\gamma$, noting that $3\gamma<\kappa$ and
$2\gamma<\eta$. Writing $n=dm$ in \eqref{W}, the condition
$\pmin(n)\ge Z_0$ factors as $\1_{\pmin(d)\ge Z_0}\,\1_{\pmin(m)\ge Z_0}$.
We expand the roughness indicator $\1_{\pmin(m)\ge Z_0}$ by a stopped
Buchstab inclusion--exclusion identity at threshold $Z_1$:
\begin{align}
 \1_{\pmin(m)\ge Z_0}
 &=\sum_{\substack{s\mid m,\ \pmax(s)< Z_0\\s<Z_1}}\mu(s)\notag\\
 &\quad+\sum_{\substack{s\mid m,\ \pmax(s)< Z_0\\
                      s/\pmin(s)<Z_1\le s}}
                 \mu(s)\,\1_{\pmin(m/s)\ge\pmin(s)}.            \label{stop}
\end{align}
To verify \eqref{stop} directly, put $p_s=Z_0$ when $s=1$ and
$p_s=\pmin(s)$ when $s>1$. Every squarefree divisor $s<Z_1$ of $m$ with
$\pmax(s)<Z_0$ for which $p=\pmin(m/s)<p_s$ pairs with $u=sp$: the two
terms carry opposite signs $\mu(u)=-\mu(s)$, while $p<p_s$ ensures that
$u$ is squarefree with $\pmin(u)=p\le\pmin(m/u)$ and $u/\pmin(u)=s<Z_1$.
Conversely, every squarefree $u>1$ with $\pmax(u)<Z_0$,
$u/\pmin(u)<Z_1$ and $\pmin(m/u)\ge\pmin(u)$ arises uniquely in this way
from $s=u/\pmin(u)$, contributing to the first sum when $u<Z_1$ and
surviving in the second sum precisely when $u\ge Z_1$. The only unpaired
summand is $s=1$ when $\pmin(m)\ge Z_0$, confirming \eqref{stop}.

Substituting the first sum of \eqref{stop} into $\widehat W(\alpha)$
produces a Type~I exponential sum $W_{\rm I}(\alpha)$ indexed by the outer
divisor $l=ds<N^{h+\gamma}$ (since $d<N^h$ on the support of $c_*$), with
outer coefficients bounded by $O((\log N)\tau(l))$ and an inner sum over
$r=n/l$ equal to the difference of two geometric progressions of lengths
at most $N/l$. Applying \eqref{type1} therefore gives, for large $N$,
\[
 |W_{\rm I}(\alpha)|\le
          N^{h+2\gamma}+\frac{N^{1+\ep_1}}{B(\alpha)}.
\]
Because $2h=1+t$ and $\kappa=10\gamma$, combining the measure bound
\eqref{measure} with Lemma~\ref{tube} yields
\begin{equation}\label{typeIintegral}
 \int_{V'}|W_{\rm I}(\alpha+v)|^2\dd\alpha
 \ll N^{2h+4\gamma-t-\kappa}+N^{1-2\ep_1}
 =N^{1-6\gamma}+N^{1-2\ep_1}=o(N).
\end{equation}
By Cauchy's inequality and \eqref{approxf}, the Type~I contribution to
\eqref{test} is $o(N)$.

In the second sum of \eqref{stop}, every contributing $s$ satisfies
$Z_1\le s<Z_1 Z_0$. Put $k=n/s=dm/s$. Since $\pmin(d)\ge Z_0>\pmax(s)\ge\pmin(s)$,
the condition $\pmin(m/s)\ge\pmin(s)$ is equivalent to
$\pmin(k)\ge\pmin(s)$, while the divisor sum
$\sum_{d\mid k,\,\pmin(d)\ge Z_0}\mu(d)\,c_*(\log_N d)$ depends on $k$
alone. After decoupling the multiplicative and prime-factor comparisons
between $k$ and $s$, the resulting Type~II contribution to
$\widehat W(\alpha)$ splits into a linear combination of bilinear forms
\begin{equation}\label{typeII}
 T(\alpha)=\sum_{M\le k<2M}a_k\sum_{Z\le s<2Z} b_s\,e(ks\alpha),
 \qquad |a_k|,|b_s|\le N^{o(1)},
\end{equation}
where $M,Z$ are positive integers satisfying $MZ\le N$ and
$N^\gamma\le Z\le N^{t+\eta}$, and the sum of the absolute values of the
combining scalars is $O((\log N)^C)$.

Partition $s$ into dyadic intervals $[Z,2Z)$ starting at
$\lceil Z_1\rceil$ and $k$ into intervals $[M,2M)$ starting at $1$.
Keep only rectangles meeting the original support. Each contains
\emph{some} pair with $MZ\le ks\le N$ and $Z\le s<Z_1Z_0<N^{t+\eta}$,
so $MZ\le N$ throughout the decomposition. Impose $k,s\le N$
individually and absorb all conditions on $s$ alone into $b_s$. The
remaining cross-conditions $ks\in I$ and $\pmin(s)\le\pmin(k)$ reduce to
differences and products of integer comparisons $b(s)\le a(k)$ with values
in $\{0,1,\ldots,N+1\}$: specifically, $ks\le X$ is written as
$s\le\lfloor X/k\rfloor$, and for $\pmin(s)\le\pmin(k)$ we replace
$\pmin(1)$ by $N+1$. For any non-negative integers $a,b$, putting
$a'=\lfloor a/2\rfloor$ and $b'=\lfloor b/2\rfloor$ gives the binary
reduction identity
\[
 \1_{b\le a}=\1_{b'\le a'}-\1_{a'=b'}\,\1_{2\mid a}\,\1_{2\nmid b}.
\]
Choosing any integer $R_0>N+1$, we expand the equality indicator
$\1_{a'=b'}$ into separated phases via
\[
 \1_{a'=b'}=\frac1{R_0}\sum_{j\bmod R_0}e\Bigl(\frac{ja'}{R_0}\Bigr)\,
                                         e\Bigl(-\frac{jb'}{R_0}\Bigr).
\]
Iterating the binary reduction $\ell=1+\lfloor\log_2\,(N+1)\rfloor$ times
reduces $\1_{b\le a}$ to $\1_{0\le0}=1$ plus $\ell$ separated phase averages,
giving a representation with sum of absolute coefficients at most
$1+\ell$. Combining the two comparisons for $ks\in I$ with the comparison
$\pmin(s)\le\pmin(k)$ costs at most $2(1+\ell)^2$ per rectangle across at
most $\ell^2$ rectangles, establishing the decomposition into forms
\eqref{typeII}.

\subsection{The bilinear sums}

To bound the correlation of a Type~II sum $T$ against $z\overline f$,
introduce the normalized Fej\'er kernel
$K_{2M}(x)=(2M)^{-1}|D_{2M}(x)|^2$ and, writing $s\sim Z$ for
$Z\le s<2Z$, form the non-negative symmetric kernel
\[
 {\mathcal K}(x,y)=\sum_{s,s'\sim Z} K_{2M}(sx-s'y).
\]
For a given shift $v\in\cA$, let $H$ be the majorant of $\1_V$ at scale
$Z$ furnished by Proposition~\ref{majorants}, put $H_v(y)=H(y-v)$ so that
$H_v\ge\1_{V+v}$, and define the smoothed row sum
\[
 \cB_v(x)=\int_\T{\mathcal K}(x,y)\,H_v(y)\dd y .
\]
Writing $H_v(y)=\sum_{|j|\le N}h_j\,e(jy)$ and substituting the Fourier
expansion $K_{2M}(u)=\sum_{|l|<2M}(1-|l|/(2M))\,e(lu)$, we observe that a
frequency $l$ survives integration in $y$ only when $ls'=j$, leaving a
shifted geometric sum of length $Z$ over $s\sim Z$. Separating the zero
frequency $j=0$ (which contributes $Z^2 h_0$) yields
\begin{equation}\label{row}
 \bigl|\cB_v(x)-Z^2h_0\bigr|
 \le\sum_{0<|j|\le N}|h_j|
       \sum_{\substack{s'\sim Z,\ s'\mid j\\ |j|/s'<2M}}
               \bigl|D_Z\bigl((|j|/s')x\bigr)\bigr|.
\end{equation}

Every quotient $l=|j|/s'$ appearing in \eqref{row} satisfies
$lZ\le|j|\le N$. Because $f(\alpha)$ involves shifts $v'\in\cA$ that may
differ from $v$, we group the geometric sum $D_Z(l(\alpha+v))$ into blocks
of length $q_0$: writing $Z=q_0m+a$ with $0\le a<q_0$ (so $m\ge1$ for
large $N$) and using $q_0(v-v')\in\Z$, we obtain
\[
 \bigl|D_Z\bigl(l(\alpha+v)\bigr)\bigr|
       \le q_0\Bigl\{1+\bigl|D_m\bigl(q_0l(\alpha+v')\bigr)\bigr|\Bigr\}
\]
for every $v,v'\in\cA$. Next, adding the $H=1$ term to the dyadic window
majorant of \cite[\file{DyadicWindow}]{EH3} gives, for all $x\in\T$ and
$m\ge1$,
\begin{equation}\label{dyadic}
 1+|D_m(x)|\le 33\sum_{\substack{H\le m\\ H=2^k,\ k\ge0}}
                              \frac{|D_H(x)|^2}{H}.
\end{equation}
Indeed, set $u=|e(x)-1|$. When $u>1/2$, we have $|D_m(x)|\le2/u<4$, so the
$H=1$ term on the right already exceeds $1+|D_m(x)|$. When $u\le1/2$, let
$H=2^k\le m$ be the largest power of two satisfying $Hu\le1/2$. Since
$|e(jx)-1|\le ju$, summing over $0\le j<H$ gives $|D_H(x)|\ge H-uH(H-1)/2>H/2$,
while either $m<2H$ (so $|D_m(x)|\le m<2H$) or $2Hu>1/2$ (so
$|D_m(x)|\le2/u<8H$). Thus $1+|D_m(x)|\le 1+8H$. For $H\ge2$ the
terms indexed by $1$ and $H$ in \eqref{dyadic} suffice, and for $H=1$
the single term $33|D_1(x)|^2=33$ suffices.

Applying \eqref{dyadic} at $x=q_0l(\alpha+v')$ with common difference
$d=q_0l$ (which satisfies $dH\le q_0lm\le lZ\le N$) and combining the
trimming bound \eqref{trim} on $\Omega_{v'}$ with Lemma~\ref{step}, we
deduce that
\[
 \int_{\Omega_{v'}}|S(\alpha+v')|^2\,\bigl|D_Z\bigl(l(\alpha+v)\bigr)\bigr|\dd\alpha
                \ll_{q_0} N(\log N)^6.
\]
Since $|f(\alpha)|^2\ll_w\sum_{v'\in\cA}\1_{\Omega_{v'}}(\alpha)\,|S(\alpha+v')|^2$,
integrating \eqref{row} at $x=\alpha+v$ against $|f(\alpha)|^2$ and
invoking the divisor bound together with \eqref{approxf} and \eqref{major}
gives
\begin{equation}\label{rowsum}
 \int_\T |f(\alpha)|^2\,\cB_v(\alpha+v)\dd\alpha
    \ll Z^2 h_0 N+N^{1+o(1)}\,\|H_v\|_{\mathrm A}
    \ll N^{1+o(1)} Z^{1-\kappa}.
\end{equation}

We can now complete the estimate for each Type~II piece $T$. Write
$E=V'+v$ and $g_v(x)=\overline{z(x)}\,f(x-v)$, and set
$\sigma=\gamma\kappa/100=10^{-15}$. For all sufficiently large $N$, the
coefficients $|a_k|$, $|b_s|$ and the sum of absolute combining scalars in
\eqref{typeII} are each bounded by $N^\sigma$. Applying Cauchy's
inequality over $M\le k<2M$ and majorizing $\1_{M\le k<2M}$ on $\Z$ by the
tent weight $2(1-|k-M|/(2M))_+$, whose Fourier series is
$2e(Mx)\,K_{2M}(x)$, we obtain
\begin{align*}
 \left|\int_E T(x)\,\overline{g_v(x)}\dd x\right|^2
 &\le M N^{2\sigma}\sum_{M\le k<2M}
 \Biggl|\sum_{s\sim Z} b_s\int_E e(ksx)\,\overline{g_v(x)}\dd x\Biggr|^2\\
 &\le 2M N^{4\sigma}\iint_{E^2}
          \bigl|g_v(x)\,g_v(y)\bigr|\,{\mathcal K}(x,y)\dd x\dd y\\
 &\le 2M N^{4\sigma}\int_E |g_v(x)|^2\,\cB_v(x)\dd x ,
\end{align*}
where the last step uses $2|g_v(x)g_v(y)|\le|g_v(x)|^2+|g_v(y)|^2$, the
symmetry of $\mathcal K$, and $\1_E\le H_v$. Quantifying the $N^{o(1)}$
factors in \eqref{rowsum} at precision $N^\sigma$ (noting that
$Z\ge N^\gamma$ and \eqref{major} yield $Zh_0\le N^{-99\sigma}$ and
$\|H_v\|_{\mathrm A}\le ZN^{-99\sigma}$ for large $N$), we find that the
integral in \eqref{rowsum} is at most $2ZN^{1-97\sigma}$. Because
$|g_v(\alpha+v)|\le|f(\alpha)|$ and $MZ\le N$, it follows that
\[
 \left|\int_E T(x)\,\overline{g_v(x)}\dd x\right|^2
 \le 4MZN^{1-93\sigma}\le N^{2-92\sigma}.
\]
Taking square roots and multiplying by at most $N^\sigma$ for the linear
combination of Type~II rectangles bounds the Type~II part of \eqref{test}
by $N^{1-45\sigma}=o(N)$. Together with \eqref{duality}, \eqref{approxf}
and Parseval's identity, this establishes \eqref{replace}.\qed

\section{A mean square over sifted integers}\label{roughsec}

\subsection{Products of primes}

We now estimate the sum on the right-hand side of
\eqref{replace}. Expanding $(((P-W)*D)(a))^2$ over pairs of binary
exponents $(j,k)$ gives diagonal terms $j=k$, which lead to a single sum
over integers with no small prime factor, and off-diagonal terms $j\ne k$,
for which we sieve a translate of the same sequence while keeping the
residue class modulo $Q$.

As usual, arithmetic weights are understood to vanish outside their stated
support. For each integer $n\in I$, let $T(n)$ denote the unordered tuple
of normalized prime logarithms $\log_N p$ over the prime factors $p$ of
$n$, counted with multiplicity. For $t=t_i$ as in \eqref{levels} and a
symmetric function $\Phi$, define the simplex section functional
\begin{equation}\label{sectionmeasure}
 \av{\Phi}t=
 \sum_{1\le k\le1/t}\frac1{k!}
 \int_{\substack{x_j\ge t\\x_1+\cdots+x_k=1}}
 \Phi(x_1,\ldots,x_k)\,
       \frac{\dd x_1\cdots\dd x_{k-1}}{x_1\cdots x_k},
\end{equation}
where the $k=1$ summand is simply $\Phi(1)$. For each $k\ge1$, we assume
that $\Phi(x_1,\ldots,x_k)$ is a bounded, non-negative, symmetric step
function determined by finitely many linear threshold cuts on partial sums
$\sum_{j\in J}x_j$; in a neighbourhood of the hyperplane
$x_1+\cdots+x_k=1$, only non-empty proper subsets
$\emptyset \subsetneq J\subsetneq\{1,\ldots,k\}$ are permitted among these
cuts (in particular, for $k=1$, $\Phi$ is constant near $1$).

Both here and in Appendix~\ref{pairapp}, $F_*$ and $f_*$ denote the
continuous upper and lower linear sieve functions, characterized by the
delay-differential system
\begin{equation}\label{sieve}
 \begin{aligned}
 sF_*(s)&=2e^{\eul} &&(1\le s\le3),&
 f_*(s)&=0 &&(s\le2),\\
 \bigl(sF_*(s)\bigr)'&=f_*(s-1) &&(s>3),&
 \bigl(sf_*(s)\bigr)'&=F_*(s-1) &&(s>2),
 \end{aligned}
\end{equation}
where $\eul$ is Euler's constant. We freely use the standard inequalities
$f_*(s)\le1\le F_*(s)$, the monotonicity of $f_*$, and the rapid convergence
$F_*(s),f_*(s)=1+O(e^{-s})$ as $s\to\infty$ \cite[Chapters~11 and 12]{FI}.
For $0<y<1/2$, set
\begin{equation}\label{upperfunction}
 \cU(y)=\frac{e^{-\eul}}{y}\,F_*\mkern1.5mu\Bigl(\frac1{2y}\Bigr).
\end{equation}

\begin{lemma}\label{roughlemma}
Let $t=t_i$, let $y$ be either $t_i$ or $122/800$, and put
\[
 a_\Phi(n)=(\log N)\,\1_{n\in I}\,\1_{\pmin(n)\ge N^t}\,\Phi\bigl(T(n)\bigr).
\]
For every reduced residue class $(r,Q)=1$, we have
\begin{equation}\label{mass}
 \sum_{n\equiv r\bmod Q}a_\Phi(n)\le
       \frac{N}{\varphi(Q)}\bigl(\av{\Phi}t+o(1)\bigr).
\end{equation}
If, in addition, $(r+l,Q)=1$, then uniformly for non-zero shifts $l$ with
$0<|l|\le N(\log N)^{-20}$,
\begin{equation}\label{roughupper}
 \begin{split}
 &\sum_{n\equiv r\bmod Q}a_\Phi(n)\,(\log N)\,
          \1_{\{n+l\in I,\ \pmin(n+l)\ge N^y\}}\\
 &\hspace{19mm}\le \frac{NQ}{\varphi(Q)^2}\SSQ(l)
                      \bigl(\cU(y)\,\av{\Phi}t+o(1)\bigr).
 \end{split}
\end{equation}
\end{lemma}

\begin{proof}
For each $1\le k\le1/t$, replace $a_\Phi(n)$ by the sum over ordered
prime $k$-tuples $(p_1,\ldots,p_k)$ satisfying $p_j\ge N^t$ and
$p_1\cdots p_k=n\in I$, assigning weight $(\log N)\,\Phi(T(n))/k!$ to each
ordered tuple. On squarefree integers $n$, the $k!$ permutations reproduce
$a_\Phi(n)$ exactly. Since at most $N\sum_{m\ge N^t}m^{-2}\ll N^{1-t}$
integers up to $N$ are divisible by the square of a prime $\ge N^t$, the
discrepancy on non-squarefree integers contributes at most
$O_\Phi(N^{1-t}\log^2 N)=o(N)$ to \eqref{mass} and \eqref{roughupper}. We
retain these ordered products with multiplicity throughout the sieve
argument below, thereby avoiding any need to sum squarefree-removal errors
over sieve moduli.

\subhead{The total weight}
Let $\vartheta(u)=\sum_{p\le u}\log p$ and
$T_0(u)=\sum_{p\le u}(\log p)/(p-1)=\log u+O(1)$ (for an elementary proof
of the latter see Appendix~\ref{localapp}). To evaluate the total ordered
mass $M$ asymptotically, associate to each admissible ordered tuple
$(p_1,\ldots,p_k)$ the $k$-dimensional box whose first coordinate lies in
$(A/N)(\vartheta(p_1-1),\vartheta(p_1)]$, where $A=p_2\cdots p_k$ (with
$A=1$ for $k=1$), and whose $j$-th coordinate ($2\le j\le k$) lies in
\[
 \frac1{\log N}\bigl(T_0(p_j-1),\,T_0(p_j)\bigr].
\]
As $(p_1,\ldots,p_k)$ varies, these boxes are pairwise disjoint, and
writing $x_j=\log_N p_j$, the volume of the box attached to
$(p_1,\ldots,p_k)$ is
\[
 \frac{\log N}{N}\,x_1\cdots x_k\prod_{j=2}^k\frac{p_j}{p_j-1}
 \ge\frac{\log N}{N}\,x_1\cdots x_k .
\]
Define a step function $F_N$ on $\R^k$ to take the value
$\Phi(x_1,\ldots,x_k)/(x_1\cdots x_k)$ on each such box and $0$ elsewhere,
so that the total ordered weight for fixed $k$, divided by $N$, is at most
$(k!)^{-1}\int_{\R^k}F_N$.

At any point $(v,u_2,\ldots,u_k)$ inside the box of $(p_1,\ldots,p_k)$, we
have $x_j=u_j+O(1/\log N)$ for $2\le j\le k$. Since $p_1\cdots p_k\in I$
and $p_1\ge N^t$, the prime number theorem yields
\[
 x_1=1-\sum_{j=2}^k u_j+o(1),\qquad
 0<v\le\frac{A\vartheta(p_1)}{N}\le1+o(1).
\]
Put $u_1=1-\sum_{j=2}^k u_j$, and define the limiting integrand $F$ by
$$F(v,u_2,\ldots,u_k)=\frac{\Phi(u_1,u_2,\ldots,u_k)}{u_1 u_2\cdots u_k},$$ when
$0<v<1$ and $\min_{1\le j\le k}u_j\ge t$, and $F=0$ otherwise. Because our
boundary hypothesis excludes cuts parallel to $u_1+\cdots+u_k=1$ near the
simplex section, the set of points where $\limsup_{N\to\infty}F_N>F$ is
contained in the boundary hyperplanes and finitely many lower-dimensional
cut hyperplanes on the section, which have Lebesgue measure zero (including
for $k=1$, where $\Phi$ is locally constant at $1$, and when $kt=1$ with
$k>1$, where the section itself has measure zero). Since $F_N$ and $F$ are
uniformly bounded by $t^{-k}\sup\Phi$ and supported in $[0,2]^k$ for large
$N$, Fatou's lemma (or dominated convergence applied to $\max(F_N,F)$),
followed by integration over $v\in(0,1)$ and summation over $k$, shows
that $M\le N(\av{\Phi}t+o(1))$ (noting that eliminating $u_1$ in place of
$u_k$ has unit Jacobian).

\subhead{A twisted prime sum}
To equidistribute these ordered prime products across arithmetic
progressions, we first bound Dirichlet-character twists of prime sums
under GRH. Let $\chi$ be a non-principal character modulo $m\le N$. We
claim that for any fixed $\delta,\nu>0$,
\begin{equation}\label{twist}
 \sum_{p\le N}\chi(p)\,p^{-w}\ll_{\delta,\nu}
       N^\nu(1+|\Im w|)^\nu\qquad
       \bigl(\tfrac12+\delta\le\mR w\le1\bigr),
\end{equation}
with no restriction on $\Im w$.

To establish \eqref{twist} without boundary discontinuities, define for
each integer $X\ge1$ the smoothed Mellin kernel
\[
 K_X(s)=\int_X^{X+1}\frac{v^s}s\dd v
       =\frac{(X+1)^{s+1}-X^{s+1}}{s(s+1)}.
\]
Its inverse Mellin transform is the continuous piecewise-linear function
equal to $1$ on $(0,X]$, decreasing linearly to $0$ on $[X,X+1]$, and
vanishing on $[X+1,\infty)$; evaluating at any positive integer $n$ gives
the exact formula
\[
 \frac1{2\pi i}\int_{\sigma-i\infty}^{\sigma+i\infty}
        K_X(s)\,n^{-s}\dd s=\1_{n\le X}\qquad(\sigma>0).
\]
Writing $H(v)=1+|v|$, the integral representation (for $\alpha=0$) and the
difference quotient (for $\alpha=1$) interpolate to give
\[
 |K_X(\sigma+iv)|\le \frac8{\sigma}
       (X+1)^{\sigma+\alpha}\,H(v)^{-1-\alpha}
       \qquad(0<\sigma\le1,\ 0\le\alpha\le1).
\]
Now fix $0<\epsilon<\min(1/2,\nu/8)$. For any integer $1\le X\le N$,
Mellin inversion yields
\[
 \sum_{n\le X}\Lambda(n)\,\chi(n)\,n^{-w}
 =-\frac1{2\pi i}\int_{1-i\infty}^{1+i\infty}
        K_X(s)\,\frac{L'}{L}(w+s,\chi)\dd s .
\]
Because $\chi$ is non-principal, GRH \eqref{dirichlet-grh} and the
nonvanishing of $L(z,\chi)$ on $\mR z=1$ ensure that $(L'/L)(w+s,\chi)$ is
analytic throughout the strip $\epsilon\le\mR s\le1$, where every zero of
$L(z,\chi)$ lies at distance at least $\delta$ from $w+s$. Shifting the
contour to $\mR s=\epsilon$ and applying the standard partial-fraction
estimate \cite{Dav} (with imprimitive Euler factors contributing at most
$\ll\sum_{p\mid m}(\log p)/(\sqrt p-1)\ll\log(2m)$), we have
\[
 \left|\frac{L'}{L}(w+s,\chi)\right|
 \ll_\delta \log\Bigl(2m\bigl(2+|\Im w+\Im s|\bigr)\Bigr)
 \ll_{\delta,\epsilon}\bigl\{m\,H(\Im w)\,H(\Im s)\bigr\}^{\epsilon}.
\]
Applying the kernel bound with $\sigma=\epsilon$ and $\alpha=2\epsilon$
renders the vertical integral convergent and bounds the shifted integral
by
\[
 \sum_{n\le X}\Lambda(n)\,\chi(n)\,n^{-w}
  \ll_{\delta,\epsilon}
    (X+1)^{3\epsilon}\,m^\epsilon\,H(\Im w)^\epsilon
  \ll_{\delta,\epsilon}N^{4\epsilon}\,H(\Im w)^\epsilon .
\]
Removing prime powers $p^j$ ($j\ge2$), which contribute at most
$\sum_{p\le\sqrt N}(\log p)\sum_{j\ge2}p^{-j/2}\ll\log^2(2N)$, and
applying partial summation with $1/\log u$ establishes \eqref{twist}.

\subhead{Imposing product conditions}
Consider now a multilinear character sum
\[
 \sum_{p_1,\ldots,p_k\le N} A(\mathbf p)
               \prod_{j=1}^k\chi(p_j)\,p_j^{-w_j}.
\]
When $A(\mathbf p)\equiv1$, the product of \eqref{twist} bounds this sum
by $O_{\delta,\nu,k}((NT)^\nu)$ for every $\nu>0$, uniformly for $T\ge1$,
$\tfrac12+\delta\le\mR w_j\le1-\delta$ and $H(\Im w_j)\le T$. We claim that
this family of bounds is preserved under finite linear combinations and
under successive insertion of any fixed number of partial-product
cutoffs
\[
 \prod_{j\in J}p_j\le X\qquad(0\le X\le N).
\]
Indeed, assuming the bound holds prior to inserting one such cutoff (with
$X\ge1$ an integer), choose $0<b_0<\min(\delta/2,1/2,\nu/4)$ and apply
Mellin inversion with $K_X(s)$ along $\mR s=b_0$, shifting $w_j\mapsto w_j+s$
for $j\in J$. Note that $\mR(w_j+s)\le1-\delta+b_0<1-\delta/2$, so the
induction hypothesis applies with $(\delta/2,b_0)$ in place of
$(\delta,\nu)$ and $TH(\Im s)$ in place of $T$, bounding the inner sum by
$O((NTH(\Im s))^{b_0})$. Combining this with the kernel bound at
$\alpha=2b_0$ leaves an integrable factor $H(\Im s)^{-1-b_0}$ and produces
the required bound $O(N^{4b_0}T^{b_0})\le O((NT)^\nu)$. Real thresholds
$\le U$ or $<U$ reduce immediately to integer thresholds $\lfloor U\rfloor$
or $\lceil U\rceil-1$, and lower cutoffs follow by subtraction.

Every linear cut in the definition of $\Phi(T(n))$, as well as each lower
bound $p_j\ge N^t$, has the form of a partial-product threshold. On the
support $p_1\cdots p_k\le N$ we can discard trivial comparisons with
thresholds outside $[1,N]$. Finally,
to impose the interval condition $p_1\cdots p_k\in I$, we take the
difference of the Mellin integrals at $X=N$ and
$X=\lfloor N(\log N)^{-10}\rfloor$ along the vertical line
$\mR s=\tfrac12+b_0$ with $0<b_0<\min(1/4,\nu/5)$ and all $w_j=s$.
Invoking the preceding multilinear bound at $\delta=b_0$, exponent $b_0$
and $\alpha=2b_0$ gives $O(N^{1/2+4b_0})$, so after multiplying by
$\log N$ the entire non-principal character contribution is
$O_\nu(N^{1/2+\nu})$.

Let $A_*(n)$ denote the sum of the ordered weights for tuples with product
$n$, and write $M=\sum_n A_*(n)$ for its total mass. Because
$A_*(n)\ll_\Phi\log N$ and every prime factor of $n$ in the support is at
least $N^t$, integers $n$ sharing a prime factor with a modulus $m\le N$
contribute at most $O_\Phi(N^{1-t}\log^2 N)$ to the principal character.
Character orthogonality modulo $m\le N$ therefore yields, for $(a,m)=1$,
\[
 \sum_{n\equiv a\bmod m}A_*(n)
    =\frac{M}{\varphi(m)}
      +O_\nu\Bigl(N^{1/2+\nu}+
          \frac{N^{1-t}\log^2 N}{\varphi(m)}\Bigr).
\]
Specializing to $m=Q$ and inserting our upper bound
$M\le N(\av{\Phi}t+o(1))$ immediately proves \eqref{mass}; for the
off-diagonal sieve we retain the exact mass $M$ until the final step.

\subhead{The translated sieve}
To prove \eqref{roughupper}, drop the interval constraint $n+l\in I$ (note
that $n+l>0$ on the support $n\in I$ for large $N$, even when $l<0$) and
sieve the shifted integers $n+l$ by all odd primes $p<N^y$ satisfying
$p\nmid Ql$. For each squarefree integer $d$ composed of such primes, the
conditions $n\equiv r\pmod Q$ and $d\mid(n+l)$ combine into a single
reduced residue class modulo $dQ$, with main term
$M/(\varphi(Q)\varphi(d))$. Choose a sieve level $D=N^{1/2-\eta}$ with
$0<\eta<1/2-y$ fixed, so that $DQ\le N$ for large $N$. Summing the
equidistribution remainders over $d\le D$, choosing $\nu<\eta$, and using
$\sum_{d\le D}1/\varphi(d)\ll\log^2 N$, we obtain a total remainder
\[
 \ll_{Q,\nu} D N^{1/2+\nu}+N^{1-t}\log^4 N
 \ll_B N(\log N)^{-B}
\]
for every fixed $B>0$.

To evaluate the sieve main term uniformly in $l$, put
$V(z)=\prod_{2<p<z}(1-1/(p-1))$ and write $V_l(z)$ for the subproduct
omitting primes dividing $Ql$. Since $l$ has at most $O_y(1)$ prime
divisors $\ge N^y$, Mertens' theorem yields
\begin{equation}\label{sieveprod}
 V_l(N^y)=\bigl(1+o(1)\bigr)\,\frac Q{\varphi(Q)}\,
               \frac{e^{-\eul}}{y\log N}\SSQ(l)
\end{equation}
uniformly in $l$. In fact, for the upper bound we need not even appeal to
uniformity in \eqref{sieveprod}: whenever $z$ exceeds all prime divisors
of $Q$, comparing Euler factors prime by prime gives the exact pointwise
inequality
\[
 2\prod_{p>2}\left(1-\frac1{(p-1)^2}\right)
       \frac{V_l(z)}{V(z)}\le\frac Q{\varphi(Q)}\SSQ(l),
\]
because the right-hand side differs from the left only by the extra
factors $(p-1)/(p-2)>1$ at primes $p\ge z$ dividing $l$ (and not $Q$). By
the prime-deletion monotonicity of the Rosser weights proved in
Appendix~\ref{lowersec}, omitting the primes dividing $Ql$ can only
decrease the ratio of the upper sieve sum to its product $V_l(z)$, so we
may apply the ordinary linear-sieve upper bound \eqref{rosse} for all odd
primes. Moreover, if $N^y>D^{1/3}$, the first Rosser support condition
$p_1^3<D$ leaves the upper sieve weights unchanged when $N^y$ is lowered
to $D^{1/3}$, and because $sF_*(s)$ is constant on $[1,3]$ this produces
the exact same main-term formula. Letting $\eta\downarrow0$, substituting
$M\le N(\av{\Phi}t+o(1))$, and noting that
$\SSQ(l)\ge\prod_{j\ge2}(1-1/j^2)=1/2$ allows additive $o(N)$ errors to be
absorbed into the relative $o(1)$ factor, we obtain \eqref{roughupper}.
\end{proof}

\subsection{Proof of Proposition \ref{restricted}}

For any tuple $T=(x_1,\ldots,x_k)$, define the sieve score
\begin{equation}\label{score}
 s(T)=\1_{k=1}-\sum_{J\subset\{1,\ldots,k\}}(-1)^{\#J}
                         c_*\Biggl(\sum_{j\in J}x_j\Biggr),
\end{equation}
where the empty subset $J=\emptyset$ contributes $-c_*(0)$. Its
arithmetic counterpart on positive integers is
\[
 s_n=\1_{\{n\ \text{prime}\}}-\sum_{d\mid n}\mu(d)\,c_*(\log_N d).
\]
For $n\in I$ with $\pmin(n)\ge N^t$ we have
$(P-W)(n)=(\log N)s_n$. Outside this set both $P(n)$ and $W(n)$ vanish
for $N$ so large that $N(\log N)^{-10}\ge N^t$. Among the sifted
integers in $I$, every squarefree $n$ satisfies $s_n=s(T(n))$.
All the sifted integers in $I$ have at most $1/t$ prime factors with
multiplicity, so both scores are bounded in terms of $t$ and $c_*$. The
$O_t(N^{1-t})$ non-squarefree integers among them therefore contribute
$O_{t,c_*}(N^{1-t}\log^2 N)=o(N)$ to \eqref{mass} and \eqref{roughupper}
with $\Phi=s^2$, uniformly in the shift. Thus we may apply
Lemma~\ref{roughlemma} to this non-negative weight and replace $s(T(n))^2$
by $s_n^2$ in the arithmetic sums. The same argument applies to
$\Phi=s^2/B_*$ below, with an additional factor at most $1/f$ in the
error for fixed $f>0$.

To exploit asymmetric sifting on the off-diagonal terms $j\ne k$, set
$y=122/800$ and choose a convex weight $0<f\le1$, subject to the rule
$f=1$ whenever $t\ge y$. For nonempty tuples $T$, put
\[
 B_*(T)=f+(1-f)\,\1_{\min T\ge y},\qquad
 d_t=\av{s^2}t,\qquad g_t=\av{s^2/B_*}t .
\]
Note that whenever $f<1$, our selection rule forces $t<y$; since
$1/B_*(T)=1/f-(1/f-1)\,\1_{\min T\ge y}$ and intersecting $\min T\ge t$ with
$\min T\ge y$ simply restricts to $\min T\ge y$, we have the exact
decomposition
\begin{equation}\label{complement}
 g_t=\frac{d_t}f-\Bigl(\frac1f-1\Bigr)\av{s^2}y\qquad(f<1),
\end{equation}
with the \emph{same} step function $c_*$ appearing in both section
integrals.

We now assemble the diagonal and off-diagonal parts of \eqref{replace}.
For the diagonal terms $j=k$ (which occur with proportion $1/L$),
averaging $w(n+2^j)^2$ over reduced classes modulo $Q$ and over
$1\le j\le L$ as in Section~\ref{glproof} and applying \eqref{mass} with
$\Phi=s^2$ bounds their contribution to \eqref{replace} by
\[
 \tfrac12(\log2)\,B_2 d_t+o(1).
\]
For the off-diagonal terms $j\ne k$, put $l=2^j-2^k\ne0$, so that
$a=n+2^j=(n+l)+2^k$. Whenever both $n$ and $n+l$ lie in $I$ and satisfy
$\pmin(n),\pmin(n+l)\ge N^t$, write $s_1=s_n$, $s_2=s_{n+l}$, and let
$B_1,B_2'>0$ denote the corresponding values of $B_*$. Expanding
$(s_1 B_2'-s_2 B_1)^2\ge0$ gives the weighted Cauchy inequality
\begin{equation}\label{amgm}
 s_1s_2\le\frac12\left(\frac{s_1^2}{B_1}B_2'
                          +\frac{s_2^2}{B_2'}B_1\right).
\end{equation}
In the first term on the right, the shifted variable $n+l$ enters only
through the two sifting indicators $\1_{\pmin(n+l)\ge N^t}$ (with weight
$f$) and, if $f<1$, $\1_{\pmin(n+l)\ge N^y}$ (with weight $1-f$).
In the latter case $y>t$, so the second condition implies the first. By
symmetry on interchanging $j$ and $k$, the second term in \eqref{amgm} has
the identical sum. Since $\pmin(n),\pmin(n+l)\ge N^t>50000$ for large $N$,
both $n$ and $n+l$ automatically lie in reduced classes modulo $Q$.
Applying \eqref{roughupper} with $\Phi=s^2/B_*$ (noting that our boundary
hypothesis holds because $c_*$ vanishes on $[h,\infty)$ and $h<1$, so the
full-set term $J=\{1,\ldots,k\}$ in \eqref{score} vanishes near
$x_1+\cdots+x_k=1$), multiplying by $w(a)^2$, and averaging the resulting
singular-series expression \eqref{diff} via $d_N\le A_2+o(1)$ and
Lemma~\ref{orders} just as in Section~\ref{glproof}, we conclude that
\begin{equation}\label{roughfinal}
 E_N(V)\le A_2\,\bigl\{f\cU(t)+(1-f)\cU(y)\bigr\}\,g_t
                   +\tfrac12(\log2)\,B_2 d_t+o(1).
\end{equation}
Substituting the certified upper bounds for $d_t$, $g_t$ and $\cU$ into
\eqref{roughfinal} yields Proposition~\ref{restricted}.\qed

\section{Proof of Theorem \ref{mainthm}}\label{conclusion}

\subsection{The constants}

For each level $1\le i\le104$ (with $t_i=(60+2(i-1))/800$),
Appendix~\ref{quadapp} specifies the parameter $f_i$ together with the
values of $c_*$ on the intervals $[j/800,(j+1)/800)$, and certifies
rational upper bounds $d_{t_i}\le D_i$ and $g_{t_i}\le G_i$. Combining
these with the certified upper bounds $\cU^+$ for $\cU$ constructed in
Appendix~\ref{verifyapp}, we define
\begin{equation}\label{upperrow}
 U_i=\bigl\{f_i\cU^+(t_i)+(1-f_i)\cU^+(122/800)\bigr\}\,G_i .
\end{equation}
For each $i$, all $65$ rows of \file{masks.txt} share the same radius
$r_i$ and satisfy the potential-theoretic inequalities \eqref{witness}. A
representative sample of the resulting parameters is displayed in
Table~\ref{tab}, where only the last two columns have been rounded to
eight decimal places.

\begin{table}[htbp]
\caption{Sampled parameters and bounds in Proposition \ref{restricted}}\label{tab}
\centering
\small
\renewcommand{\arraystretch}{1.12}
\begin{tabular}{@{}rrrrrr@{}}
\toprule
 $i$&$t_i$&$r_i$&$f_i$&$D_i$&$U_i$\\
\midrule
 1&0.0750 & 0.269393 & 0.30 & 0.40437853 & 2.37886479 \\
11&0.1000 & 0.291095 & 0.45 & 0.35505995 & 1.85126482 \\
21&0.1250 & 0.316428 & 0.75 & 0.31261373 & 1.42467464 \\
31&0.1500 & 0.347050 & 1.00 & 0.27575115 & 1.12800581 \\
41&0.1750 & 0.377514 & 1.00 & 0.24043203 & 0.96172811 \\
51&0.2000 & 0.408330 & 1.00 & 0.19156338 & 0.76625350 \\
61&0.2250 & 0.437521 & 1.00 & 0.12806088 & 0.51224352 \\
71&0.2500 & 0.465316 & 1.00 & 0.07475066 & 0.29900263 \\
81&0.2750 & 0.491894 & 1.00 & 0.04358396 & 0.17433583 \\
91&0.3000 & 0.517416 & 1.00 & 0.01754221 & 0.07016885 \\
101&0.3250 & 0.541939 & 1.00 & 0.00191580 & 0.00766320 \\
104&0.3325 & 0.549127 & 1.00 & 0.00005715 & 0.00022862 \\
\bottomrule
\end{tabular}
\end{table}

To illustrate the structure of $d_t$ in \eqref{sectionmeasure}, observe
that when $t=1/4$ (row $i=71$), primes ($k=1$) contribute
$(1-c_*(0))^2$, semiprimes ($k=2$) contribute the one-dimensional integral
\[
 \frac12\int_{1/4}^{3/4}
      \bigl\{c_*(x)+c_*(1-x)-c_*(0)\bigr\}^2\,\frac{\dd x}{x(1-x)},
\]
products of three primes ($k=3$) contribute a double integral, and
$k=4$ contributes a single point of measure zero. At the lowest threshold
$t_1=0.075$, products of up to $\lfloor 1/0.075\rfloor=13$ primes enter
\eqref{sectionmeasure}; in Appendix~\ref{quadapp} we show by an exact
convolution identity that every such sum of simplex integrals collapses to
dimension at most three.

With $r_{105}=1+b=1.024$ (so that the final step covers the interval from
$r_{104}=0.549127$ to $1.024$), exact rational summation across all $104$
layers gives
\begin{align}
 \sum_i\Delta_i U_i&=\frac{227060985479658604539304170530}{10^{30}},
       \label{sumU}\\
 \sum_i\Delta_i D_i&=\frac{507910193189410}{10^{16}} .\label{sumD}
\end{align}
Substituting \eqref{sumU}, \eqref{sumD} and $r_1=0.269393$ into
\eqref{KA} and \eqref{KB}, and using $\log2<0.693147181$, we obtain
\begin{align}
 K_A&\le1.901645081<1.9017,\notag\\
 K_B&\le0.064378441<0.064410579=1.9017(\lambda-\tau_0).
                  \label{coefficients}
\end{align}
In view of $A_2,B_2\ge0$ and \eqref{ab}, it follows that
$K_A A_2+K_B B_2\le1.9017 m$.

\subsection{The lower bound}

Inserting $K_A A_2+K_B B_2\le1.9017m$ and $m>0.9512$ into \eqref{combined}
yields
\begin{equation}\label{margin}
 \liminf_{\substack{N\to\infty\\2\mid N}}\cR(N)
 \ge m(2m-1.9017)>0.9512\cdot0.0007
          =\frac{8323}{12500000}>0.00064 .
\end{equation}
More explicitly, fix $\ep=10^{-5}$. For all sufficiently large even $N$,
each of the $o(1)$ remainders in \eqref{lower}, \eqref{full} and the $104$
inequalities \eqref{restrictedineq} has modulus at most $\ep$. Since
$r_1+\sum_{i=1}^{104}\Delta_i=r_{105}=1.024$, the accumulated error in
\eqref{combined} does not exceed $(1+r_{105})\ep=2.024\cdot10^{-5}$, whence
\[
 \cR(N)>\frac{8323}{12500000}-2.024\cdot10^{-5}
           =0.0006456>0.00064 .
\]

Denote by $r_3^\circ(N)$ the number of ordered five-tuples
$(p_1,p_2,\nu_1,\nu_2,\nu_3)$ satisfying \eqref{problem} with $k=3$,
$p_1,p_2\in I$ and $1\le\nu_j\le L$, with repetitions permitted. Since
$X(a)\ge0$, we have $w(a)=(X(a)+\lambda)^{-1}\le\lambda^{-1}$ everywhere,
so each ordered tuple contributes to $(A*A*D)(N)$ at most
\[
 \frac{(\log N)^2}{L^3}\,w(p_1+2^{\nu_1})\,w(p_2+2^{\nu_2})
 \le\frac{(\log N)^2}{\lambda^2 L^3}
\]
(with no symmetry factor, as tuples are already ordered). Dropping the
non-positive term $-b(A*A)(N)/(2N)$ in \eqref{signed}, we deduce that for
all sufficiently large even $N$,
\begin{equation}\label{rawcount}
 r_3^\circ(N)>2\cdot0.00064\,\lambda^2\frac{NL^3}{(\log N)^2}
       =0.0000015367968\,\frac{NL^3}{(\log N)^2}.
\end{equation}

\subsection{Equal summands}\label{equal}

It remains to remove equal summands from $r_3^\circ(N)$ and establish the
upper bound of Theorem~\ref{mainthm}. First note that for large $N$,
every prime $p\in I$ satisfies $p>N(\log N)^{-10}>2$ and is therefore
automatically odd. For any integer $M\ge1$, let $C_M(a)$ count the
representations of $a$ as $a=p+2^j$ with $p\in I$ and $1\le j\le M$. We
first note the Romanoff mean-square bound
\begin{equation}\label{roman}
 \sum_{0\le a\le N} C_L(a)^2\ll N .
\end{equation}
Indeed, $A(a)=w(a)\,C_L(a)\,(\log N)/L$; because $w$ has fixed period $q_0$ and
is strictly positive everywhere, $\min w>0$, and since $(\log N)/L\to\log2$,
\eqref{roman} follows immediately from \eqref{primeenergy} and
$d_N\le A_2+o(1)$.

For each fixed exponent $1\le\nu\le L$, Cauchy's inequality gives
\[
 (C_L*C_L)(N-2^\nu)
 =\sum_{a=0}^{N-2^\nu}C_L(a)\,C_L(N-2^\nu-a)
 \le\sum_{a=0}^N C_L(a)^2 .
\]
Summing over $1\le\nu\le L$ yields the upper bound
$r_3^*(N)\le r_3^\circ(N)\ll NL\ll N\log N$.

To bound the difference $r_3^\circ(N)-r_3^*(N)$, consider first those
representations in which two specified exponents coincide, say with common
value $i\in\{1,\ldots,L\}$, while the remaining exponent is
$\nu'\in\{1,\ldots,L\}$. Merging $2^i+2^i=2^{i+1}$ and grouping $2^{i+1}$
with $p_1$ (and $2^{\nu'}$ with $p_2$) produces a representation
$N=(p_1+2^{i+1})+(p_2+2^{\nu'})$ counted by $(C_{L+1}*C_{L+1})(N)$. Since
$i+1$ uniquely determines $i$, this map is injective for each of the three
choices of the equal pair of exponents. Observing that
$C_{L+1}(a)\le C_L(a)+1$ (as $a-2^{L+1}$ determines at most one prime),
Cauchy's inequality gives
\[
 (C_{L+1}*C_{L+1})(N)
 \le\sum_{a=0}^N C_{L+1}(a)^2
 \le 2\sum_{a=0}^N C_L(a)^2+2(N+1).
\]
Finally, any representation with $p_1=p_2$ is uniquely determined by its
three exponents $(\nu_1,\nu_2,\nu_3)$, giving at most $L^3$ tuples.
Combining the three equal-exponent cases with the equal-prime case and
invoking \eqref{roman}, we find that
\begin{equation}\label{removed}
 r_3^\circ(N)-r_3^*(N)
 \le L^3+6\sum_{a=0}^N C_L(a)^2+6(N+1)
      =O(N)
      =o\Bigl(\frac{NL^3}{(\log N)^2}\Bigr).
\end{equation}
For all sufficiently large even $N$, the right-hand side of
\eqref{removed} does not exceed
\[
 0.0000005367968\,\frac{NL^3}{(\log N)^2},
\]
and subtracting this bound from \eqref{rawcount} establishes \eqref{mainbound}.
Since $L/\log N\to1/\log2>1$, we have $L>\log N$ for large $N$, so
\eqref{mainbound} also implies $r_3^*(N)>10^{-6}N\log N$. Together with
$r_3^*(N)\ll N\log N$, this completes the proof of
Theorem~\ref{mainthm}.\qed

\medskip
\noindent\textbf{Acknowledgements.}
The author would like to thank Professor Jianya Liu for his kind support and encouragement. This work was completed while the author was working at Z.ai, and the author is grateful to the company for its generous support and warm working environment. ChatGPT and GLM were used to assist in the completion of this work.

\medskip
\appendix

\section{An upper bound for prime pairs in a fixed class}\label{pairapp}

In this appendix we establish Lemma~\ref{pairlemma}. Write $x=N$, fix
$Q=2\prod_{2<p\le Y}p$ as in that lemma, and let $r_0\bmod Q$ and $h$
satisfy $(r_0(r_0+h),Q)=1$, so that in particular $h$ is even. When
$h<0$, substituting $(n,r_0,h)\mapsto(n+h,r_0+h,-h)$ leaves the sum
$\sum_{n\equiv r_0\bmod Q}P(n)\,P(n+h)$, the reduced-class hypothesis and
the singular series $\SSQ(h)$ unchanged; we may therefore assume without
loss of generality that $0<h\le x(\log x)^{-20}$.

In Buchstab's identity \eqref{buch} in Section~\ref{buchstep}, the first
three terms on the right require only the progression estimate \eqref{pnt}
at level $x^{0.49}$. Because the fourth term is subtracted, applying a
lower linear sieve of level exceeding $x^{1/2}$ there improves the upper
bound for prime pairs; the extra saving needed for \eqref{pairend} comes
from choosing which of the three extracted primes $P_1>P_2>P_3$ to place in
the squarefree factor of the modulus.

For background on the distribution of primes to moduli beyond $x^{1/2}$,
see Maynard \cite{MayI,MayII} and Lichtman \cite{Lichtman}. The
moving-residue theorem of \cite{MR} treats triply well-factorable weights.
Here the residue $-h$ varies while $p$ also lies in a fixed class
$r_0\bmod Q$. We use the estimates for individual bilinear sums in
\cite{MR}, before the choice of a factorization of the modulus. This
allows the factorization to depend on the length of the short variable.

\subsection{Distribution with a variable residue}\label{distsec}

Throughout Sections~\ref{distsec} and \ref{primepass}, the argument applies
to any fixed positive even integer $Q$. Set
\[
  \Sigma(x)=\sum_{n\in I\cap\Z}\frac1{\log n},\qquad
  \Delta_d(k)=\1_{d\mid k+h}-\frac{\1_{(k,d)=1}}{\varphi(d)}.
\]
We begin by specifying the class of factorable modulus weights admissible
in our distribution estimate. Put $\delta=0.001$ and fix an arbitrary
roughness exponent $\eta_1>0$. For each parameter $\alpha$ in the range
$\delta\le\alpha\le1/3+\delta$, consider all triples of non-negative
exponents $(j,r',s')$ satisfying the five linear constraints
\begin{equation}\label{factorconditions}
\begin{aligned}
 j+r'+s'&\le0.60,                 &j+0.000012&\le\alpha,\\
 \alpha+r'+s'&\le0.5979,          &2\alpha+2r'+s'&\le0.99983,\\
 \alpha+r'+3s'&\le0.993 .
\end{aligned}
\end{equation}
Given any complex-valued function $E$ on positive integers, define
$\mathcal T_\alpha(E)$ to be the supremum of the trilinear form
\begin{equation}\label{factored}
 \Biggl|\sum_{q,r,s}\gamma_q\,\lambda_r\,\nu_s\,E(qrs)\Biggr|
\end{equation}
taken over all exponent triples $(j,r',s')$ obeying
\eqref{factorconditions} and all complex sequences
$\gamma_q,\lambda_r,\nu_s$ of modulus at most $(3\log x)^3$ supported on
positive integers satisfying
\[
 q\le x^j,\quad r\le x^{r'},\quad s\le x^{s'},\quad
 (qrs,Qh)=1,\quad \pmin(rs)\ge x^{\eta_1},\quad s\text{ squarefree}.
\]
Note that these support constraints are imposed on the three factors
independently; in particular, $q,r,s$ are not required to be pairwise
coprime.

\begin{lemma}\label{dist}
Let $Q$ be a fixed positive even integer and $k_0\ge0$ a fixed integer.
Suppose that $\zeta_d$ is supported on integers $1\le d\le x^{0.60}$ with
$(d,Qh)=1$, satisfies $|\zeta_d|\le(3\log x)^3$, and has the property that
for every $\alpha\in[\delta,1/3+\delta]$ and every function $E$,
\begin{equation}\label{factorbound}
 \Biggl|\sum_d\zeta_d\,E(d)\Biggr|
       \le (\log x)^{k_0}\,\mathcal T_\alpha(E).
\end{equation}
Then, uniformly in the weights $\zeta_d$, in even shifts
$0<h\le x(\log x)^{-20}$, and in reduced residue classes $(r_0,Q)=1$, we
have
\begin{equation}\label{distribution}
  \sum_d\zeta_d\Biggl\{
    \sum_{\substack{p\in I,\ p\equiv r_0\bmod Q\\p\equiv-h\bmod d}}1
       -\frac{\Sigma(x)}{\varphi(Q)\varphi(d)}\Biggr\}
        =o\Bigl(\frac{x}{\log^2 x}\Bigr).
\end{equation}
\end{lemma}

In particular, \eqref{factorbound} holds whenever $\zeta$ can be expressed
(for each given $\alpha$) as a linear combination of convolutions of the
type appearing in \eqref{factored} with sum of absolute coefficients at
most $(\log x)^{k_0}$. Below we match $\alpha$ to the logarithmic length
of the short variable in Heath-Brown's identity, and in
Section~\ref{lowersec} we construct the corresponding $\alpha$-dependent
factorization of the Rosser sieve weights.

\subhead{The bilinear estimate}
Let $H$ tend to infinity through powers of two and allow $Q$ to vary
with $H$ for this estimate. Put
\[
 Z_0=\left\lfloor\exp\frac{\log H}{(\log\log H)^2}\right\rfloor,
 \qquad \epsilon_*=10^{-6},\qquad \iota=10^{-9},
\]
and assume that $h$ is even with $0<h\le H^{1+0.30\epsilon_*}$ and
$1\le Q\le H^{\epsilon_*}$. Let $M,U\ge1$ be integers and let $J,R,S\ge1$
be powers of two; writing $u_0,j_0,r_1,s_1$ for the base-$H$ logarithms of
$U,J,R,S$, respectively, we assume the conditions
\begin{equation}\label{movecond}
\begin{aligned}
 H/10^7\le MU\le H,\qquad &0.024\le u_0\le0.334,\\
 j_0+0.000009&\le u_0,\\
 u_0+r_1+s_1+\iota&\le0.598,\\
 2(u_0+r_1+s_1+\iota)-1+0.00015+0.60\epsilon_*&\le s_1,\\
 s_1+(u_0-j_0)/2+0.675\epsilon_*&\le0.24694 .
\end{aligned}
\end{equation}

Write $q\sim J$ for $J\le q<2J$, and likewise $r\sim R$, $s\sim S$.
Let $\beta_m$ be real, supported on odd $m\in(M,2M]$, with
$|\beta_m|\le(\tau(m)\log H)^7$. For integers $U\le Y\le2U$, put
\[
 A_n=f(n)\,\1_{U<n\le Y}\1_{\pmin(n)>Z_0}\1_{(n,2h)=1},\qquad
 \alpha_n=A_n\,\1_{n\equiv c\bmod Q},
\]
where $f(n)$ is one of $1,\mu(n),\log n$ and $(c,Q)=1$. Suppose
$mn<H$ whenever $\beta_m\alpha_n\ne0$. For real sequences $a_r,b_s$ of
modulus at most $1$, supported on $r\sim R$ and squarefree $s\sim S$
with $(rs,h)=1$ and $\pmin(rs)>Z_0$, we claim that for each fixed $B>0$
\begin{equation}\label{movinginput}
 \sum_{\substack{q\sim J\\(q,Qh)=1}}\tau(q)^2
 \Biggl|\sum_{r,s}a_r b_s
          \sum_{m,n}\beta_m\,\alpha_n\,\Delta_{qrs}(mn)\Biggr|
 \ll_B H(\log H)^{-B}.
\end{equation}

\subhead{Dispersion and the fixed congruence}
Write $\mathcal Q=\{q\sim J:(q,Qh)=1\}$ and
$w_v=\sum_{rs=v}a_r b_s$. Split $v$ into the two ranges $v\sim V$ with
$V=RS,2RS$. We have $|w_v|\le\tau(v)$ and the nonzero coefficients
are supported on odd $v$ coprime to $h$ with $\pmin(v)>Z_0$.
For one such range put
\[
 T_q(m)=\sum_{v\sim V}w_v\sum_n\alpha_n\Delta_{qv}(mn),\qquad
 F_q(n)=\alpha_n\sum_{\substack{v\sim V\\(n,qv)=1}}\frac{w_v}{v}.
\]
For a finitely supported sequence $g$ write
\[
 \mathcal V_b(g)=\sum_{u\bmod b}^{*}
    \left|\sum_{n\equiv u\bmod b}g(n)
          -\frac1{\varphi(b)}\sum_{(n,b)=1}g(n)\right|^2 ,
\]
where the star indicates reduced residues. The dispersion estimates we
use from \cite{MR} give, for every fixed $D>0$,
\[
 \sum_{q\in\mathcal Q}\sum_{\substack{M<m\le 2M\\m\ {\rm odd}}}|T_q(m)|^2
 \ll_D M\sum_{q\in\mathcal Q}\frac{\mathcal V_q(F_q)}q+
      \frac{MU^2}{J(\log H)^D}.
\]
The distinction between $A_n$ and $\alpha_n$ matters here. A
non-principal character modulo a divisor of $Q$ may be constant on the
support of $\alpha_n$.

In the notation of \cite{MR} take $(N,Q,R,A,K)=(U,J,V,R,S)$,
$\epsilon=\epsilon_*$ and signed residue $-h$. A positive representative
simultaneously valid for all moduli up to $H^{10}$ is
$(H^{10})!\,(h+1)-h$. The hypotheses in \file{MrSpecDefs} follow from
\eqref{movecond}, since $\log_H V\le r_1+s_1+\iota$ for large $H$.
In particular $JV\le H^{0.598}$, $2V\le H$, $2J\le U$ and
$8JVH^{2\epsilon_*}\le M$, the last bound following from
$M\ge H^{0.666}/10^7$. The support and size conditions in
\file{MrCellDefs} hold since $U\le M$, $H\le4MU(\log H)^2$ for large
$H$, and $|\alpha_n|\le\log H$. There is just one choice of the
convolution $w_v$ for all $q$. Its second factor is squarefree.
These estimates concern this single block. For the auxiliary modulus weight in the definition of
a site in \cite{MR}, take the zero sequence at level one. It has a
trivial factorization at every allowed splitting.

More explicitly, replace the subtracted term in $\Delta_{qv}(mn)$ by
$\1_{(n,qv)=1}\1_{(m,q)=1}/(v\varphi(q))$ and denote the resulting sum
by $T'_q(m)$. The sum of squares of $T_q-T'_q$ over the displayed ranges
is $O_D(MU^2/(J(\log H)^D))$ by \file{MrRows}
(\file{difference\_energy}). Take the non-negative smooth weight
$\omega$ of \cite{MR}, supported in $[1/2,5/2]$ and equal to one on
$[1,2]$. In the expansion of
$\sum_{q\in\mathcal Q}\sum_m\omega(m/M)|T'_q(m)|^2$ in \file{MrCenter},
the zero term is
\[
 M\left(\int_{\R}\omega\right)
    \sum_{q\in\mathcal Q}\frac{\mathcal V_q(F_q)}q .
\]
Indeed, the kernel on reduced $n,n'\bmod q$ is
$\1_{n\equiv n'\bmod q}-1/\varphi(q)$. The remaining terms together
are bounded above by $O_D(MU^2/(J(\log H)^D))$. Here we use the
spectral moment estimate of \file{MrSpecFinal}, passed through \file{MrFullMoment},
\file{MrEntry} and \file{MrWindows} using the covering and strip
estimates in \file{MrSplit} and \file{MrStrip}. The exceptional and mixed
terms are estimated in \file{MrBad} and \file{MrMixed}. For the short sequence these bounds use only the indicated support
and size conditions. This proves the displayed dispersion
inequality by $|T_q|^2\le2|T_q-T'_q|^2+2|T'_q|^2$.

It remains to bound the zero term. For every fixed $D>0$, $1\le v\le H$
and $Y_1\ge1$ with $Y_1H^{\epsilon_*}\le U$, the rough-coefficient
Barban--Davenport--Halberstam estimate of \cite{MR} gives
\[
 \sum_{Y_1\le b\le8Y_1}\tau(b)^4\,
      \mathcal V_b\bigl(A_n\1_{(n,v)=1}\bigr)
       \ll_D U^2(\log H)^{-D}.
\]
Here $Y_1$ is integral. This is the estimate \file{budget} in
\file{MrMediumRect}, obtained from \eqref{dirichlet-grh} for the three
choices of $f$ followed by \file{R4ShortAt.bdh}. Here $U\ge H^{0.020}$ and
$2h\le H^2$, as required there. For $(q,Q)=1$ the Chinese
remainder theorem gives
\[
 \mathcal V_q(g\,\1_{n\equiv c\bmod Q})\le\mathcal V_{qQ}(g).
\]
In fact the reduced classes on the left correspond to the classes
$(u,c)$ on the right. Their own mean minimizes the sum of squared
deviations, so one may replace it by the mean on all reduced classes
modulo $qQ$ and then enlarge the sum. Taking $Y_1=JQ$ is permitted by
$j_0+0.000009\le u_0$ and $Q\le H^{\epsilon_*}$. Thus the last
mean-square estimate applies to the sum over $q\in\mathcal Q$ with
$\alpha_n$ in place of $A_n$, upon dropping the divisor weight on the
right-hand moduli $qQ$.

On reduced classes modulo $q$, the factor $\1_{(n,q)=1}$ in $F_q$ is
redundant. By Cauchy's inequality and
$\sum_{v\sim V}|w_v/v|^2\ll V^{-1}\log^3(2V)$,
\[
 \sum_{q\in\mathcal Q}\mathcal V_q(F_q)
 \ll \frac{\log^3(2V)}V
      \sum_{v\sim V}\sum_{q\in\mathcal Q}
        \mathcal V_q\bigl(\alpha_n\1_{(n,v)=1}\bigr)
 \ll_D U^2(\log H)^{3-D}.
\]
Here $2V\le H$. Finally,
$\sum_{q\in\mathcal Q}\tau(q)^4\sum_m|\beta_m|^2
 \ll JM(\log H)^{C_1}$ for an absolute $C_1$ by the divisor moment
bounds. Cauchy's inequality in $(q,m)$, $MU\le H$ and a sufficiently
large $D$ now give \eqref{movinginput} after summing the two ranges.
Taking real and imaginary parts extends the result to complex $a_r,b_s$
of modulus at most one at a cost of a factor of four.

\subhead{Application to the weights of Lemma~\ref{dist}}
Returning now to fixed $Q$, define the large-modulus discrepancy sum
\begin{equation}\label{highmodulus}
 X_0=x^{0.4995},\qquad
 D_>(k)=\sum_{d\ge X_0}\zeta_d\,\Delta_d(k).
\end{equation}
First, $\zeta_d=0$ for $d>x^{0.5979}$. Indeed,
$j+r'+s'\le0.5979-0.000012$ by \eqref{factorconditions}, so we may
test \eqref{factorbound} against the indicator of any such $d$.
Suppose $H\le4x$ and $|(\log x)/\log H-1|\le10^{-7}$. Then
$Q\le H^{\epsilon_*}$ and $h\le x\le H^{1+0.30\epsilon_*}$ for large
$x$. For $M,U,\beta_m,\alpha_n$ as above with $H/10^7\le MU\le H$,
$0.024\le u_0\le0.334$, and every fixed $A>0$, we have
\begin{equation}\label{mediumsum}
 \Biggl|\sum_{m,n}\beta_m\,\alpha_n\,D_>(mn)\Biggr|
       \ll_A H(\log H)^{-A}.
\end{equation}

To deduce \eqref{mediumsum} from \eqref{movinginput}, notice that
$u_0\in[0.024,0.334]\subset[\delta,1/3+\delta]$, and apply
\eqref{factorbound} with $\alpha=u_0$ and
$E(d)=\1_{d\ge X_0}\sum_{m,n}\beta_m\,\alpha_n\,\Delta_d(mn)$. Partitioning
$q,r,s$ into dyadic ranges $q\sim J$, $r\sim R$, $s\sim S$ and discarding
boxes that do not meet $qrs\ge X_0$, we have $8JRS\ge X_0$ and
$(\log 2)/\log H\le10^{-8}$ for large $x$, whence every retained box
satisfies
\[
 j_0\le j+10^{-7},\qquad r_1\le r'+10^{-7},\qquad
 s_1\le s'+10^{-7},\qquad j_0+r_1+s_1\ge0.499499 .
\]
With $\epsilon_*=10^{-6}$ and $\iota=10^{-9}$, the constraints
\eqref{factorconditions} at $\alpha=u_0$ imply
\begin{align*}
 j_0+0.000009&\le u_0-0.000012+10^{-7}+0.000009<u_0,\\
 u_0+r_1+s_1+\iota&\le0.5979+2\cdot10^{-7}+\iota<0.598,\\
 2u_0+2r_1+s_1+2\iota+0.00015+0.60\epsilon_*
   &\le0.99983+3\cdot10^{-7}+2\iota+0.00015+0.60\epsilon_*<1 ,
\end{align*}
while for the final inequality of \eqref{movecond} we have
\[
 u_0-j_0+2s_1=(u_0+r_1+3s_1)-(j_0+r_1+s_1)
          \le0.993+4\cdot10^{-7}-0.499499,
\]
half of which plus $0.675\epsilon_*$ is strictly below $0.24694$. Also
$x^{\eta_1}>Z_0$ for large $x$.

To separate the cutoff, let $T=\lceil X_0\rceil-1$, $C_0=8(T+1)$,
$b(n)=\lfloor C_0\log n\rfloor$ and
$b_*=\lfloor C_0\log(T+1/2)\rfloor$. Then
\[
 qrs\le T\quad\Longleftrightarrow\quad b(q)+b(r)+b(s)\le b_* .
\]
The forward implication follows by taking floors. In the other direction,
if $qrs\ge T+1$ then $C_0\log((T+1)/(T+1/2))\ge4$, whereas the sum of
the three rounding errors is less than $3$. For $1\le q,r,s\le x$ the
sum of the three indices lies in $[0,m_0)$ with
$m_0=32(T+1)(x+1)+2$. Expand the indicator of $[0,b_*]$ by finite Fourier
inversion modulo $m_0$ and subtract the expansion from one. The resulting
phases separate in $q,r,s$, and the normalized coefficients are
$O((1+|j|)^{-1})$ for least-modulus frequencies $j$. Their $\ell^1$-norm
is $O(\log x)$. We lose a further $(3\log x)^9$ on normalizing the three
sequences, $O(\log^3 x)$ for the boxes and $(\log x)^{k_0}$ in
\eqref{factorbound}. Hence \eqref{movinginput} with $\tau(q)^2\ge1$
and $B>A+k_0+14$ gives \eqref{mediumsum}.

\subsection{Passage to the primes}\label{primepass}

\begin{proof}[Proof of Lemma~\ref{dist}]
For moduli $d<X_0$, the congruences $p\equiv r_0\pmod Q$ and
$p\equiv-h\pmod d$ define a single reduced class modulo $Qd$; summing the
GRH error in \eqref{pnt} over $d<X_0$ gives $O_Q(x^{0.9995}\log^5 x)=o(x/\log^2 x)$.
For $d\ge X_0$ in the support of $\zeta_d$, we have $d\le x^{0.60}<p$ for
all $p\in I$ once $x$ is large, so $(p,d)=1$ automatically holds and the
remaining portion of \eqref{distribution} rewrites as
\begin{equation}\label{prefixdiff}
 \sum_{\substack{p\in I\\p\equiv r_0\bmod Q}}D_>(p)
 +\Biggl(\sum_{\substack{p\in I\\p\equiv r_0\bmod Q}}1
       -\frac{\Sigma(x)}{\varphi(Q)}\Biggr)
          \sum_{d\ge X_0}\frac{\zeta_d}{\varphi(d)} .
\end{equation}
By \eqref{pnt} modulo $Q$ and $\sum_{d\le x}1/\varphi(d)\ll\log^2 x$, the
second term in \eqref{prefixdiff} is $O_Q(\sqrt x\log^7 x)$.

Intersect $I$ directly with $(2^j,2^{j+1}]$, $j\ge0$, and put
$H=2^{j+2}$. Each nonempty piece lies in $(H/4,H/2]$ with
$x/(\log x)^{10}\le H\le4x$, so $|(\log x)/\log H-1|\le10^{-7}$
and $h\le H$ for large $x$. We shall prove for every fixed $A>0$,
uniformly for integers $H/4\le l<u\le H/2$,
\[
 \sum_{\substack{l<k\le u\\ k\equiv r_0\bmod Q\\(k,2h)=1}}
       \Lambda(k)D_>(k)\ll_A H(\log H)^{-A}.
\]
For the argument with real coefficients take the real and imaginary
parts of $\zeta_d$ separately, dividing by $(3\log x)^3$ and restoring
this factor at the end. Each real test sum is a projection of the
original sum, so its absolute value satisfies \eqref{factorbound}.
The normalized weights in $D_>$ vanish unless
$H^{0.499}<X_0\le d\le x^{0.5979}$, and on their support
$Qd\le H^{\epsilon_*+0.5979(1+10^{-7})}\le H^{0.598}$.

\subhead{Exceptional products}
For $1\le k\le H$ we have
$|D_>(k)|\ll(1+\tau(k+h))(\log H)^5$ by summing the two terms of
$\Delta_d(k)$ separately. For any fixed integer $b\ge0$ and any set
$\mathcal E\subset[1,H]\cap\Z$, this gives
\begin{equation}\label{smallproducts}
 \sum_{k\in\mathcal E}\tau(k)^b\,|D_>(k)|
   \ll_b (H\,\#\mathcal E)^{1/2}(\log H)^{C_b}.
\end{equation}
Indeed, apply Cauchy's inequality twice and use
$\tau(n)^a\le\tau_{2^a}(n)$ for integers $a\ge1$, together with the
elementary bound $\sum_{n\le2H}\tau_j(n)\ll_j H(\log H)^{j-1}$ for
the $j$-fold divisor function. Thus products belonging to a set of size
$O(H(\log H)^{-C})$ may be discarded with the desired saving by choosing
$C$ sufficiently large.
\subhead{The identity and the product boundary}
Denoting Dirichlet convolution temporarily by $*$, set
$M_0(n)=\mu(n)\,\1_{n\le\lfloor H^{0.334}\rfloor}$, $\boldsymbol1(n)=1$ and
$L_0(n)=\log n$. Since $L_0=\boldsymbol1*\Lambda$ and
$(\delta_1-M_0*\boldsymbol1)(m)=0$ for $1\le m\le\lfloor H^{0.334}\rfloor$,
the convolution cube $(\delta_1-M_0*\boldsymbol1)^{*3}$ vanishes below
$(\lfloor H^{0.334}\rfloor+1)^3>H$. Expanding this cube after convolving
with $\Lambda$ gives Heath-Brown's identity \cite{HB} for $1\le k\le H$,
\begin{equation}\label{HB}
 \Lambda(k)=\bigl\{(3M_0-3M_0^{*2}*\boldsymbol1
           +M_0^{*3}*\boldsymbol1^{*2})*L_0\bigr\}(k).
\end{equation}
The condition $(k,2h)=1$ restricts every convolution variable to
integers coprime to $2h$. Split each variable into three ranges, at
$H^{0.025}$ and $H^{0.334}$, including both cut points in the ranges
to their left. There are at most six variables. Each product $k$
has at most $\tau(k)^5$ ordered factorizations into six factors, by
choosing the first five successively.

We use a common subdivision for two of the cases below. Set
$\rho=(\log H)^{-B}$ with $B$ sufficiently large in terms of the desired
saving. Group the positive integers up to $H$ into intervals
$[(1+\rho)^i,(1+\rho)^{i+1})$, writing each nonempty group of integers
as $(U,Y]\cap\Z$. There are $O((\log H)^{B+1})$ groups. In tests on
products involving the grouped variable $n$, replace $n$ by the upper
endpoint $Y$, keeping the original $n$ in the coefficients and
congruences. A changed test at a positive integer threshold $T$ requires
a divisor $w$ of $k$ in $(T/(1+\rho)^2,T]$. All positive thresholds used here
satisfy $H^{0.020}\le T\le H$. The number of such $k\le H$ is at most
\[
 H\sum_{T/(1+\rho)^2<w\le T}\frac1w
      \ll H(\rho+1/T).
\]
Each factorization occurs in only one group. Hence \eqref{smallproducts}
bounds the total error across all groups, including the logarithmic
weight in \eqref{HB}.

\subhead{A variable of intermediate size}
If some variable $z$ satisfies $H^{0.025}<z\le H^{0.334}$, choose one
such position in the given term. Factor $z=ny$ uniquely with
$\pmin(n)>Z_0$ and $y$ composed of primes at most $Z_0$. We may restrict
$y\le H^{\epsilon_*}$. Indeed, with $\xi=1/\log Z_0$, the number of
integers $k\le H$ divisible by a larger such $y$ is at most
\[
 HH^{-\epsilon_*\xi}\prod_{p\le Z_0}(1-p^{\xi-1})^{-1}
       \ll H\exp\{-\epsilon_*(\log\log H)^2+O(\log\log H)\}.
\]
The product bound follows from $p^\xi\le e$ and Mertens' estimate,
treating the finitely many small primes separately. This suffices by
\eqref{smallproducts}. The coefficients $1$ and $\mu$ factor across
$n,y$ since $(n,y)=1$, and $\log z=\log n+\log y$.

Group $n$ as above and write $k=nm$, with $m$ the product of $y$ and
the other variables. In the tests on $z$ and $k$ we now require
\[
 \lfloor H^{0.025}\rfloor<Yy\le\lfloor H^{0.334}\rfloor,\qquad
 l<Ym\le u .
\]
Thus $Y>H^{0.025-\epsilon_*}$, $Y\le H^{0.334}$ and
$U\ge Y/(1+\rho)-1\ge H^{0.024}$ for large $H$, with $Y\le2U$.
Also $H/5<mn<H$ throughout the resulting support, since
$Y\le(1+\rho)n$. The combined coefficient of $m$ is supported on odd
integers and bounded by $(\tau(m)\log H)^7$. Split its support into
$O(\log H)$ intervals of ratio at most $5/4$. For each nonempty part
take $M$ one less than the least supported $m$. Since
$m>H^{0.666}/5$, the part lies in $(M,2M]$ and $H/10^7\le MU\le H$.
For each reduced class $c$ of $n\bmod Q$, require $cm\equiv r_0\bmod Q$.
Estimate \eqref{mediumsum} now applies with an arbitrarily large saving
to absorb the subdivisions and the $\varphi(Q)$ choices of $c$.

\subhead{One or two long variables}
In the absence of an intermediate variable, either one or two variables
exceed $H^{0.334}$, since $6\cdot0.025<1<3\cdot0.334$ and $H/4<k<H$.
They carry $1$ or $\log$, since $M_0$ vanishes there. With one such
variable the remaining product is at most $H^{0.125}$. With two it is
at most $H^{0.100}$. In the latter case group the first long variable,
freezing it in the test on $k$ as above. For a fixed remaining product
the two long variables then run over a rectangle, subject to the
coprimality and congruence conditions.

For $b\ge1$ and $(a,b)=1$ write
$\Delta_b^a(k)=\1_{k\equiv a\bmod b}-\1_{(k,b)=1}/\varphi(b)$.
Let $a_t\bmod Qd$ correspond to $(r_0\bmod Q,t\bmod d)$, with
$(t,d)=1$. We have the exact identity
\[
 \1_{k\equiv r_0\bmod Q}\Delta_d(k)
 =\Delta_{Qd}^{a_{-h}}(k)-
   \frac1{\varphi(d)}\sum_{t\bmod d}^{*}\Delta_{Qd}^{a_t}(k).
\]
Indeed the common centering terms cancel and the sum of the congruence
indicators in the average is $\1_{k\equiv r_0\bmod Q}\1_{(k,d)=1}$.
It suffices to bound each term for an arbitrary reduced target modulo
$b=Qd\le H^{0.598}$.

Use M\"obius inversion for the condition of coprimality to $2h$ on
each long variable, at a cost of at most $\tau(2h)^2=H^{o(1)}$ choices
of divisors. Combine the extracted divisors with the fixed small factors
into a multiplier $e_0$. If $(e_0,b)>1$ the discrepancy vanishes.
Otherwise one can divide out $e_0$ in the congruence. For one long
variable the unweighted discrepancy over an interval is $O(1)$, by
comparing counts in any two reduced classes. For two long variables
$v,w$ in arbitrary intervals we use
\begin{equation}\label{rect}
 \sum_{v,w}\Delta_b^{a_0}(vw)\ll_\ep b^{1/2+\ep},
          \qquad (a_0,b)=1.
\end{equation}
For $b=1$ the discrepancy is zero. Otherwise let $R(a)$ count pairs in
the rectangle with $vw\equiv a\bmod b$. Subtract $R(t)$ from $R(a_0)$
for any reduced $t$. On expanding both interval indicators by finite
Fourier inversion, the terms with either frequency zero cancel because
multiplication by a unit permutes the reduced classes. For nonzero
frequencies $i,j\bmod b$, Weil's bound \cite[Chapter~11]{IK} bounds the
difference of the complete Kloosterman sums by
$2\tau(b)\sqrt b\,(i,j,b)^{1/2}$. For least-modulus representatives
the normalized interval coefficients are $O(1/|i|)$ and $O(1/|j|)$.
Consequently
\[
 |R(a_0)-R(t)|\ll\tau(b)\sqrt b
          \sum_{0<|i|,|j|\le b/2}\frac{(i,b)}{|ij|}
   \ll\tau(b)^2\sqrt b\,\log^2(2b),
\]
using $(i,b)\le\sum_{g\mid(i,b)}g$. Averaging over $t$ proves
\eqref{rect}. Partial summation restores any logarithmic weight with
a loss $O(\log H)$.

For each $d$, the bounds in the two cases are therefore
$H^{0.125+o(1)}$ and $H^{0.100+0.299+o(1)}$, respectively, using the
divisor bound to count factorizations of the remaining product. Each is
$O(H^{0.401})$. Summing over at most $H^{0.598}$ moduli costs
$O(H^{0.999})$ for a normalized weight, which allows any fixed
logarithmic loss. This proves the asserted estimate for $\Lambda$.

Finally, partial summation with $1/\log k$ on the nonempty pieces of
$I$ and summation over $O(\log x)$ pieces still give an arbitrary
logarithmic saving. Every prime in $I$ is coprime to $2h$ for large $x$.
To remove higher powers, use $\psi(x)-\vartheta(x)\ll x^{0.5001}$ and
$|D_>(k)|\ll x^{0.1}(\log x)^3$ for $k\in I$, by the divisor bound.
This costs $O(x^{0.6001}(\log x)^3)$ in total. The first term in
\eqref{prefixdiff} is thus $o(x/\log^2 x)$, as required.
\end{proof}

\subsection{A lower sieve with three prescribed factors}\label{lowersec}

Throughout Sections~\ref{lowersec}--\ref{paircalc}, $t>u>v$ denote the
base-$x$ logarithms of three decreasing primes $P_1>P_2>P_3$. We set
\[
 \kappa=\frac{4999}{5000},\qquad c=\frac{25\kappa}{128},
 \qquad 0<a<v<u<t<c,\qquad s=u+v,
\]
where $a>0$ is a small lower cutoff that will eventually tend to zero. A
squarefree modulus factor of size $x^l$ in \eqref{factorconditions} leads
to two competing level limits, which meet at $l=c$:
\[
 \Theta(l)=\min\left\{\frac{\kappa+l}2,\,
                  \frac{243\kappa}{256}-\frac{9l}{5}\right\},
 \qquad \Theta(c)=\frac{153\kappa}{256}.
\]
Choosing either $l=t$ (placing $P_1$ in the squarefree slot) or $l=s=u+v$
(placing $P_2P_3$ in the squarefree slot) produces the effective level
exponent
\begin{equation}\label{levelsieve}
 \cD(t,u,v)=
 \begin{cases}
 \max\bigl\{\Theta(t),\,\Theta(s)\bigr\},&
   0.14<s<0.2191,\quad v>0.035,\\
 \Theta(t),&\text{otherwise}.
 \end{cases}
\end{equation}

Let $\mathcal A$ denote the finite sequence of shifted primes $p+h$ with
$p\in I$ and $p\equiv r_0\pmod Q$; write $\mathcal A_d$ for the subsequence
of multiples of $d$ divided by $d$, and $S(\mathcal A,z)$ for the number
of elements of $\mathcal A$ having no prime factor below $z$. Since
$p>x(\log x)^{-10}>h$ for large $x$ and $(r_0+h,Q)=1$, every element of
$\mathcal A$ is coprime to $Qh$. Let $P_1>P_2>P_3$ run over primes coprime
to $Qh$ whose base-$x$ logarithms lie in three disjoint open intervals
forming a small box $\mathcal B$ around $(t,u,v)$ (hereafter, interval
endpoints for $P_j$ denote the corresponding powers of $x$). Put
$P_*=P_1P_2P_3$ and
\[
 X_{\mathcal B}=\frac{\Sigma(x)}{\varphi(Q)}
                              \sum_{(P_1,P_2,P_3)\in\mathcal B}
                              \frac1{\varphi(P_*)}.
\]

\begin{lemma}\label{allocation}
Fix $(t,u,v)$ satisfying $a<v<u<t<c$. Then $\sum_{\mathcal B}S(\mathcal A_{P_*},P_3)$
is bounded below by
\begin{equation}\label{alloc}
 \frac{Q\SSQ(h)e^{-\eul}}{\varphi(Q)v\log x}\,
 X_{\mathcal B}\Bigl\{ f_*\mkern1.5mu\Bigl(\frac{\cD(t,u,v)-t-u-v}{v}\Bigr)
                          -o(1)\Bigr\}
\end{equation}
as $x\to\infty$ and the box $\mathcal B$ shrinks to $(t,u,v)$; more precisely,
the $o(1)$ term in braces may be replaced by any prescribed $\ep>0$ for
all sufficiently small boxes $\mathcal B$ around $(t,u,v)$ and all
sufficiently large $x\ge x_0(\mathcal B,\ep)$.
\end{lemma}
\begin{proof}
Since $f_*(s')=0$ for $s'\le2$, we need only consider points where
$(\cD(t,u,v)-t-u-v)/v>2$.

\subhead{The sieve weights}
Given any set $\mathcal P$ of odd primes, define the multiplicative
density $g_0$ on squarefree integers by $g_0(p)=1/(p-1)$, and put
$V_{\mathcal P}(z)=\prod_{p<z,\,p\in\mathcal P}(1-g_0(p))$. For $z\le D^{1/2}$,
the standard lower Rosser weights $\lambda_D^-(d)$ take the value
$\mu(d)$ on products $d=p_1\cdots p_k$ ($z>p_1>\cdots>p_k$,
$p_j\in\mathcal P$) satisfying the even-index conditions
\[
 p_1\cdots p_{j-1}p_j^3<D\qquad (1\le j\le k,\ j\ \text{even}),
\]
and vanish otherwise; the upper Rosser weights $\lambda_D^+(d)$ (defined
for $z\le D$) impose the same cubic test at odd indices $j$ instead, with
$\lambda_D^\pm(1)=1$. Every $d=p_1\cdots p_k$ in the support of either
$\lambda_D^-$ or $\lambda_D^+$ satisfies the quadratic prefix bounds
\begin{equation}\label{greedy}
 p_1\cdots p_{j-1}p_j^2\le D\qquad(1\le j\le k):
\end{equation}
this is immediate at tested indices, holds at $j=1$ for $\lambda_D^-$
because $p_1^2<z^2\le D$, and follows at untested indices $j\ge2$ from
$p_1\cdots p_{j-1}p_j^2<p_1\cdots p_{j-2}p_{j-1}^3<D$.

Writing $V_{\mathcal P}^\pm(D,z)=\sum_d\lambda_D^\pm(d)\,g_0(d)$ and
$s'=(\log D)/\log z$, the fundamental theorem of the linear sieve takes
the form
\begin{equation}\label{rosse}
 \frac{V_{\mathcal P}^-(D,z)}{V_{\mathcal P}(z)}\ge f_*(s')-o(1),
 \qquad
 \frac{V_{\mathcal P}^+(D,z)}{V_{\mathcal P}(z)}\le F_*(s')+o(1),
\end{equation}
uniformly on compact subsets of $s'\in[2,\infty)$ and $s'\in[1,\infty)$,
respectively. When $\mathcal P$ is the set of all odd primes, see
\cite[Chapter~12]{FI} and \cite[(3-1), (3-2), (4-9)]{Linear} (where
non-strict test inequalities are used); for completeness we give a
self-contained proof for our strict cutoffs in Section~\ref{ordinaryproof}.
Crucially, deleting primes from $\mathcal P$ preserves the one-sided
bounds \eqref{rosse} without loss of uniformity: in the full
inclusion--exclusion expansion of $V_{\mathcal P}(z)$, grouping the terms
discarded by $\lambda_D^\pm$ according to the first prefix $p_1\cdots p_j$
that violates its cubic test produces summands of uniform sign and
normalized magnitude $g_0(p_1\cdots p_j)\,V_{\mathcal P}(p_j)/V_{\mathcal P}(z)$,
and removing primes from $\mathcal P$ can only drop non-negative error
summands or shrink $V_{\mathcal P}(p_j)/V_{\mathcal P}(z)$. Replacing
$g_0(p)$ by the divisibility indicator $\1_{p\mid n}$ in the exact same
grouping proves the pointwise sieve inequalities
$\sum_{d\mid n}\lambda_D^-(d)\le\1_{(n,\prod_{p<z,\,p\in\mathcal P}p)=1}\le\sum_{d\mid n}\lambda_D^+(d)$.

\subhead{Separation of the small primes}
Set $\ell=\cD(t,u,v)-\delta_1$ with $0<\delta_1<\delta/10$ small, write
$P^+$ for the product of the three upper endpoints of $\mathcal B$, and let
$z$ be the upper endpoint of the $P_3$-interval. Sifting $(p+h)/P_*$ up to
$z\ge P_3$ yields a valid lower bound for $S(\mathcal A_{P_*},P_3)$. Pick
any fixed $\sigma$ with $2<\sigma<(\cD(t,u,v)-t-u-v)/v$; for sufficiently
small $\delta_1$ and $\mathcal B$, we may set
\[
 D=z^\sigma\le\frac{x^{\ell-2\delta_1}}{P^+},\qquad w=x^{\eta_1},\qquad
              0<2\eta_1<\min(\delta_1,a),
\]
taking all sifting primes to be coprime to $Qh$. Let $A$ and $B$ denote
the indicators of having no prime factor in $(2,w)$ and $[w,z)$ (coprime
to $Qh$), respectively, and let $A^\pm,B^\pm$ be their Rosser majorants
and minorants at levels $x^{\delta_1}$ and $D$. From the identity
\[
 AB-\bigl\{B^- A^+ - B^+(A^+-A^-)\bigr\}
 =(B-B^-)A^++(B^+-B)(A^+-A)+B^+(A-A^-)\ge0
\]
we obtain the decoupled lower bound $AB\ge B^-A^+-B^+A^++B^+A^-$.
Expanding each of these three products yields moduli of the form $P_*dm$,
where $m<x^{\delta_1}$ is $w$-smooth and $d<D$ has all its (at most
$1/\eta_1$) prime factors in $[w,z)$ and obeys \eqref{greedy}.

\subhead{Allocation to the three factors}
To apply Lemma~\ref{dist}, fix $\alpha\in[\delta,1/3+\delta]$ and put
$Z=x^\alpha$. When $\cD(t,u,v)=\Theta(t)$, let $Q_2$ be the upper endpoint
of the $P_1$-interval and put $l=t$; when $\cD(t,u,v)=\Theta(s)>\Theta(t)$,
let $Q_2$ be the product of the upper endpoints of the $P_2$- and
$P_3$-intervals and put $l=s$. Set
\[
 Q_1=Zx^{-\delta_2},\qquad Q_3=\frac{x^\ell}{Q_1 Q_2},
 \qquad \delta_2=0.000012.
\]
Observe that $Q_1,Q_3>1$: indeed, $\Theta(t)-t>0.40>1/3+\delta$ in the
first case, while $\Theta(s)-s>0.335>1/3+\delta$ in the second. Because
$\delta_1+\delta_2<\delta\le\alpha$, we may reserve $x^{\delta_1}$ inside
$Q_1$ to accommodate the smooth divisor $m$.

Starting from the remaining pair of capacities $(Q_1/x^{\delta_1},Q_3)$,
we first allocate the prescribed primes not already placed in $Q_2$,
testing each prime's interval upper endpoint against the first capacity
and placing it in the second capacity if it does not fit. Notice that
whenever the product of the two available capacities is at least the square
of the endpoint being inserted, at least one of the two capacities must
accommodate it:
\begin{itemize}
\item In the first case ($l=t$), we insert $P_2$ and then $P_3$. Prior to
inserting $P_2$, the base-$x$ logarithm of the capacity product is close
to $\Theta(t)-t=(\kappa-t)/2>2t\ge2u$, and after dividing by the
$P_2$-endpoint it still exceeds $\sigma v>2v$.
\item In the second case ($l=s$ with $\Theta(s)>\Theta(t)=(\kappa+t)/2$),
only $P_1$ needs to be inserted, and $\Theta(s)>\Theta(t)$ implies
\[
 s<\frac59\left(\frac{115\kappa}{256}-\frac t2\right),\qquad
 \frac{3t}2+s<\frac{11c}9+\frac{575\kappa}{2304}
                    =\frac{125\kappa}{256}<\frac{\kappa}2 ,
\]
whence $\Theta(s)-s>(\kappa+t)/2-s>2t$.
\end{itemize}
Because all these inequalities hold with strict slack at $(t,u,v)$, they
remain valid throughout $\mathcal B$ for small $\delta_1$ and $\mathcal B$,
and since only interval upper endpoints are tested, the resulting residual
capacities, say $C_1$ and $C_2$, do not depend on $(P_1,P_2,P_3)\in\mathcal B$
and satisfy $C_1 C_2\ge Dx^{\delta_1}$. We may then greedily insert the
prime factors $p_1>\cdots>p_k$ of $d$ one by one into whichever remaining
capacity is currently larger (breaking ties in favour of the first): by
\eqref{greedy}, just before $p_j$ is inserted the product of the two
remaining capacities is at least $(D/(p_1\cdots p_{j-1}))x^{\delta_1}\ge p_j^2 x^{\delta_1}$,
so the larger capacity always suffices.

Because an integer-by-integer greedy assignment must still be decoupled
into factored weights, we realize this partition of $d=d_1 d_2$ by
generating squarefree integers $d_1\le C_1$ and $d_2\le C_2$ (composed of
admissible primes in $[w,z)$) independently and filtering pairs $(d_1,d_2)$
through a deterministic merge history. Starting with running products
$u_1=u_2=1$, if $C_1/u_1\ge C_2/u_2$ we require the next prime $p$ to be
the largest remaining prime factor of $d_1$ and to exceed the largest
remaining prime factor of $d_2$ (treating an empty list as $0$), whereas
if $C_1/u_1<C_2/u_2$ we reverse the roles of the two lists; at tested
steps we also check $u_1 u_2 p^3<D$, after which $p$ is removed from its
list and multiplied into $u_1$ or $u_2$. This establishes a sign-preserving
bijection $\mu(d)=\mu(d_1)\mu(d_2)$ between admissible $d$ and accepted
pairs $(d_1,d_2)$. Moreover, along each of the $O_{\eta_1}(1)$ fixed choice
histories of length $\le1/\eta_1$, every step compares a function of $d_1$
alone against a function of $d_2$ alone (placing $p^3$ on the side supplying
$p$). Ranking the values on one side (using $\le$-ranks in $\{0,\ldots,x+1\}$
for ties) reduces each comparison to an integer inequality separated at
$\ell^1$-cost $O(\log x)$ by the binary identity of Section~\ref{transfer}.

In each resulting term the modulus $P_*dm$ is factored into three
independent variables $(q,r,s)$ bounded by $(Q_1,Q_3,Q_2)$, respectively.
Only $q$ can have prime factors below $w=x^{\eta_1}$, and $s$ is
squarefree, being either $P_1$ or $P_2P_3$. With the prescribed primes
fixed, $m$ is uniquely recovered as the part of $q$ supported on primes
below $w$. Division by these known factors recovers the remaining
divisors. The same recovery applies to the whole modulus $P_*dm$ before
separation, by first dividing out $P_*$. Each prescribed prime dividing
a given product $\le x$ has at most $\log_2 x$ possible values.
Consequently the individual factor coefficients and the original
modulus coefficient in each sieve product have modulus at most
$(\log_2 x)^3\le(3\log x)^3$, even when $P_3$ reappears in $d$.
Writing $j,r',s'$ for the base-$x$ logarithms of
$Q_1,Q_3,Q_2$, we have $j=\alpha-\delta_2$, $s'=l+\omega$ with
$0\le\omega\le\delta_1/10$, and $j+r'+s'=\ell=\Theta(l)-\delta_1$. Using
$\Theta(l)\le153\kappa/256$, $2\Theta(l)\le\kappa+l$,
$\Theta(l)+2l\le243\kappa/256+l/5$ and $l<0.2191$, we verify at once that
\begin{align*}
 \alpha+r'+s'&=\ell+\delta_2\le0.5979,\\
 2\alpha+2r'+s'&=2\ell-s'+2\delta_2\le\kappa+2\delta_2<0.99983,\\
 \alpha+r'+3s'&=\ell+\delta_2+2s'
   \le\frac{243\kappa}{256}+\frac l5+\delta_2<0.993 .
\end{align*}
Thus \eqref{factorconditions} and \eqref{factorbound} hold uniformly in
$\alpha$ for each of the three sieve products.

\subhead{The main term}
By Lemma~\ref{dist}, the distribution remainder on the fixed box
$\mathcal B$ is $o(x/\log^2 x)$, leaving the main term weighted by
$\Sigma(x)/(\varphi(Q)\varphi(P_*dm))$. The only prime capable of dividing
both $P_*$ and $dm$ is $r=P_3\in(w,z)$, which may divide $d$; accounting
for $\varphi(r^2)=r\varphi(r)$ gives the exact identity
\[
 \frac{1}{\varphi(P_*dm)}
  =\frac{1}{\varphi(P_*)\varphi(d)\varphi(m)}
    \left(\frac{r-1}{r}+\frac1r\,\1_{r\nmid d}\right).
\]
Factoring out $1/\varphi(P_*)$ therefore expresses the main term as a
convex combination of two decoupled sieve sums (in the second of which $r$
is deleted from the sifting range $[w,z)$, leaving all remaining Rosser
tests intact and slightly enlarging the sieve product). Normalizing
$A^\pm,B^\pm$ by their respective Euler products to form ratios
$a^\pm,b^\pm$, we see from \eqref{rosse} that $a^-\le1\le a^+$,
$a^+-a^-\ll(\eta_1/\delta_1)^2+o(1)$, $b^-\ge f_*(\sigma)-o(1)>0$ (since
$\sigma>2$) and $b^+\ll_\sigma1$. Choosing $\eta_1/\delta_1$ small enough
that $b^-a^+-b^+(a^+-a^-)\ge f_*(\sigma)-O_\sigma((\eta_1/\delta_1)^2)-o(1)>0$,
we may bound both parts of the convex combination below using the smaller
product $V_h(z)$ from \eqref{sieveprod}, obtaining at least
\[
 X_{\mathcal B}\,V_h(z)\,
     \bigl\{f_*(\sigma)-O_\sigma\bigl((\eta_1/\delta_1)^2\bigr)-o(1)\bigr\}.
\]
Since $X_{\mathcal B}\gg_{\mathcal B,Q}x/\log x$ and
$V_h(z)\gg_Q1/\log x$ on any fixed box of positive width, the
$o(x/\log^2 x)$ distribution remainder is absorbed into $o(1)$. Choosing
first $\sigma$ arbitrarily close to $(\cD(t,u,v)-t-u-v)/v$, next
$\delta_1$ and the box width sufficiently small (using throughout
$\mathcal B$ the allocation rule determined at its centre), and finally
$\eta_1/\delta_1$ sufficiently small, we obtain \eqref{alloc} via
\eqref{sieveprod}.
\end{proof}

\subsection{Three applications of Buchstab's identity}\label{buchstep}

Set $z_1=x^a$ and $z_2=x^c$, with $0<a\le0.03$ small enough that
$b=\log(c/a)\ge2$. Writing $P_1,P_2,P_3$ for primes in $[z_1,z_2)$ coprime
to $Qh$, three successive classifications by the least prime factor yield
Buchstab's identity
\begin{align}
 S(\mathcal A,z_2)
  ={}& S(\mathcal A,z_1)
      -\sum_{P_1}S(\mathcal A_{P_1},z_1)
      +\sum_{P_2<P_1}S(\mathcal A_{P_1P_2},z_1)\notag\\
     &-\sum_{P_3<P_2<P_1}S(\mathcal A_{P_*},P_3).
                                                    \label{buch}
\end{align}
To the first three terms on the right of \eqref{buch} we apply the upper,
lower and upper linear sieves, respectively, with combined modulus level
$x^{0.49}$ (so the auxiliary sifting level is $x^{0.49}$, $x^{0.49}/P_1$ or
$x^{0.49}/(P_1P_2)$, each of which lies between $x^{0.09}$ and $x^{0.49}$
because $0.49-2c>0.09$). By \eqref{pnt}, the sum of absolute progression
remainders across these three terms is $O(x^{0.9901+o(1)})=o(x/\log^2 x)$.

Normalize \eqref{buch} by dividing through by
$xQ\SSQ(h)/(\varphi(Q)^2\log^2 x)$, and put $E=e^{-\eul}$ and
\[
 R=\sum_{\substack{z_1\le p<z_2\\p\nmid Qh}}\frac1{p-1}
 \le\log\frac{V(z_1)}{V(z_2)}=b+o(1).
\]
Observe that for every $s\ge3$,
\[
 EF_*(s)\le E+\frac2{s^2},\qquad Ef_*(s)\ge E-\frac2{s^2} :
\]
indeed, $g(s)=Es(F_*(s)-f_*(s))$ satisfies $g'(s)=-g(s-1)/(s-1)$ for $s>3$
and decreases on $[2,3]$, so $(sg(s))'\le0$ for $s>3$ while
$3g(3)=6-6\log2<2$, and $f_*\le1\le F_*$ gives both bounds. Since every
sifting ratio in the first three terms satisfies $s\ge0.09/a\ge3$ (with
$2/s^2<300a^2$), combining \eqref{rosse} and \eqref{sieveprod} bounds the
normalized contribution of the first three terms by
\[
 \begin{aligned}
 &\frac1a\Bigl\{(E+300a^2)\Bigl(1+\frac{R^2}2\Bigr)-(E-300a^2)R\Bigr\}+o(1)\\
 &\qquad\le\frac Ea\Bigl(1-b+\frac{b^2}2\Bigr)+300a\Bigl(1+b+\frac{b^2}2\Bigr)+o(1),
 \end{aligned}
\]
because $u\mapsto1-u+u^2/2$ attains its maximum on $[0,b]$ ($b\ge2$) at
$u=b$.

To bound the normalized fourth sum from below, place each summand's
normalized mass at $(\log_x P_1,\log_x P_2,\log_x P_3)$, and let
$G_{x,\rho}(t,u,v)$ denote the total mass in the open cube of radius
$\rho$ centred at $(t,u,v)$, divided by $(2\rho)^3$, so that
$\int_{\R^3}G_{x,\rho}(t,u,v)\dd t\dd u\dd v$ equals the normalized fourth
sum. At every interior point $a<v<u<t<c$, Lemma~\ref{allocation} and
Mertens' theorem yield
\[
 \liminf_{\rho\downarrow0}\liminf_{x\to\infty}G_{x,\rho}(t,u,v)
 \ge\frac{e^{-\eul}}{tuv^2}\,
 f_*\mkern1.5mu\Bigl(\frac{\cD(t,u,v)-t-u-v}{v}\Bigr).
\]
Applying Fatou's lemma first as $x\to\infty$ (along any sequence of
admissible shifts and classes) and then as $\rho\downarrow0$ bounds the
$\liminf$ of the normalized fourth sum below by
\[
 E\int_{a<v<u<t<c} f_*\mkern1.5mu\Bigl(\frac{\cD(t,u,v)-t-u-v}{v}\Bigr)\,
                       \frac{\dd t\dd u\dd v}{tuv^2}.
\]
Using the elementary evaluation
\[
 \int_{a<v<u<t<c}\frac{\dd t\dd u\dd v}{tuv^2}
 =\frac1a\left\{1-\log(c/a)+\frac12\log^2(c/a)\right\}-\frac1c
\]
to cancel the divergent $a^{-1}(1-b+b^2/2)$ terms and letting
$a\downarrow0$ by monotone convergence (noting that
$300a(1+b+b^2/2)\to0$), we conclude that the normalized $\limsup$ of
$S(\mathcal A,z_2)$ does not exceed
\begin{equation}\label{cpair}
 C_{\rm pair}=e^{-\eul}\left\{\frac1c+
 \int_{0<v<u<t<c}
 \Bigl[1-f_*\mkern1.5mu\Bigl(\frac{\cD(t,u,v)-t-u-v}{v}\Bigr)\Bigr]\,
                             \frac{\dd t\dd u\dd v}{tuv^2}\right\}.
\end{equation}

\subsection{Evaluation of the constant}\label{paircalc}

If we first replace $\cD(t,u,v)$ everywhere in \eqref{cpair} by the
baseline level $\Theta(t)=(\kappa+t)/2$ and set
$s_0=(\kappa+c)/(2c)=3+3/50$, successive integration in $v$, $u$ and $t$
collapses the triple integral to
\begin{equation}\label{baseline}
 e^{-\eul}\left\{\frac1c+
     \int_0^c\Bigl[1-f_*\mkern1.5mu\Bigl(\frac{\kappa-t}{2t}\Bigr)\Bigr]\,
                         \frac{\dd t}{t^2}\right\}
       =\frac{e^{-\eul}}{\kappa}\bigl\{2s_0\,F_*(s_0)-1\bigr\}.
\end{equation}
Indeed, keeping a positive lower cutoff $a>0$ and putting
$B=(\kappa-t)/2$ and $A=B-u$ (so $A/u>1$ and $B/t>2$), the differential
identities \eqref{sieve} (with $(sF_*(s))'=0=f_*(s-1)$ on $(1,3]$) give
\begin{align*}
 \int_a^u\bigl\{1-f_*(A/v-1)\bigr\}\,\frac{\dd v}{v^2}
 &=\frac{F_*(A/u)-1}{u}-\frac{F_*(A/a)-1}{a}
  \le\frac{F_*(A/u)-1}{u},\\
 \int_a^t\bigl\{F_*(B/u-1)-1\bigr\}\,\frac{\dd u}{u^2}
 &=\frac{1-f_*(B/t)}t-\frac{1-f_*(B/a)}a .
\end{align*}
For fixed $A,B>0$ the terms at $a$ tend to zero by the decay in
Section~\ref{roughsec}. Passing to the limit in each inner integral by
monotone convergence gives the single integral in \eqref{baseline}.
Substituting $s=(\kappa+t)/(2t)$ ($\dd t/t^2=-2\dd s/\kappa$) and using
$s(F_*(s)-1)\to0$ yields the equality there. Since $3<s_0<4$ and
$e^{-\eul}f_*(r)=2\log(r-1)/r$ on $[2,4]$, integrating $(sF_*(s))'=f_*(s-1)$
from $3$ to $s_0$, bounding $\log(1+w)\le w$ for $w\ge0$, and invoking
$e^{-\eul}>0.56145$ from Appendix~\ref{verifyapp}, we bound the baseline
constant \eqref{baseline} by
\begin{equation}\label{pairbase}
 \frac1{\kappa}\left[4\left\{1+\int_0^{s_0-3}
        \frac{\log(1+w)}{2+w}\dd w\right\}-e^{-\eul}\right]
       \le \frac{4+(3/50)^2-0.56145}{\kappa}.
\end{equation}

\subhead{The gain from the second choice}
To capture the saving from $\Theta(s)>\Theta(t)$, define
$H(r)=2\log(r-1)/r$ on $[2,4]$, extended constantly by $0$ for $r<2$ and
by $H(4)=\tfrac12\log3$ for $r>4$. Because $e^{-\eul}f_*-H$ vanishes on $(-\infty,4]$
and is non-decreasing on $[4,\infty)$, replacing $e^{-\eul}f_*$ by $H$ can
only underestimate the gain whenever $\Theta(s)\ge\Theta(t)$. Under the
change of variables
\[
 y=1-\frac ts,\qquad z=\frac vs,\qquad w=\frac1s\qquad(s=u+v),
\]
so that $(t,u,v)=((1-y)/w,(1-z)/w,z/w)$ with Jacobian $w^{-4}$ (which
cancels the factor $w^4$ from $(tuv^2)^{-1}$), the arguments of $H$ under
$\Theta(t)$ and $\Theta(s)$ become
\[
 A=\frac{\kappa w-3+y}{2z},\qquad
 B=\min\left\{\frac{\kappa w-3+2y}{2z},\,
                    \frac{243\kappa w/256-19/5+y}{z}\right\}.
\]
Put $w_0=(128/25-128y/115)/\kappa$ and restrict to the subdomain
\[
 \frac1{512}\le y<z<\frac12,\qquad \frac14\le z,\qquad w_0\le w\le7.01 ,
\]
which lies inside the active region of \eqref{levelsieve} (as
$t\le(1-y)/w_0<c$, $0.14<1/w<0.2191$ and $v\ge1/(4\cdot7.01)>0.035$) and
satisfies $B\ge A$.

Set $D(r)=H(4)-H(r)$, $J(u)=\int_u^4 D(r)\dd r$ (noting that $D(r)=0$ for
$r\ge4$, so $J(u)=0$ whenever $u\ge4$), and
\[
 \alpha=\frac{53}{50}-\frac{13y}{230},\qquad
 \beta=\frac{53}{50}+y .
\]
At $w=w_0$ we have $A=B=\alpha/z$; as $w$ increases past $1/c$ (where
$B=\beta/z$), the slope of $B$ switches from $243\kappa/(256z)$ to
$\kappa/(2z)$ (matching that of $A$), while at $w=7.01$ both $A$ and $B$
exceed $4$. Integrating $D(A)-D(B)$ across the two affine pieces cancels
the portions above $\beta/z$ and gives
\begin{equation}\label{gain}
 \begin{split}
 I(y,z)&=\int_{w_0}^{7.01}\bigl\{H(B)-H(A)\bigr\}\dd w\\
       &=\frac{230z}{243\kappa}\bigl\{J(\alpha/z)-J(\beta/z)\bigr\}
        =\frac{230}{243\kappa}\int_\alpha^\beta D(r/z)\dd r.
 \end{split}
\end{equation}
Because $D$ is non-negative and non-increasing, $I(y,z)$ is non-decreasing
in both $y$ and $z$, allowing us to subtract from \eqref{pairbase} the
integral of $I(y,z)/((1-y)z^2(1-z))$ over our $(y,z)$-subdomain.

\subhead{A lower sum}
For $0\le r\le1/2$, introduce the degree-seven polynomial
\[
 W(r)=0.234r^2+0.748r^3+0.956r^4+1.080r^5+1.180r^6+1.278r^7 .
\]
Direct coefficient comparison on $[0,1/2]$ (using $\log3<1.099$) shows that
\[
 \frac{1-r}2 W'(r)
  \le\sum_{k=1}^6\frac{(4r/3)^k}k-1.099r
  \le-\log(1-4r/3)-r\log3
  =2(1-r)\,D\bigl(4(1-r)\bigr).
\]
Since $\alpha/z>2$, substituting $r=1-u/(4z)$ into \eqref{gain} gives
\[
 I(y,z)\ge\frac{230z}{243\kappa}
 \Bigl\{W\Bigl[\Bigl(1-\frac{\alpha}{4z}\Bigr)_+\Bigr]
       -W\Bigl[\Bigl(1-\frac{\beta}{4z}\Bigr)_+\Bigr]\Bigr\},
\]
where $u_+=\max(u,0)$. Discretizing at mesh $n=512$ over the $24\,384$
squares (up to boundaries) $[i/n,(i+1)/n]\times[j/n,(j+1)/n]$ with $1\le i<j<256$ and
$j\ge128$, we evaluate the numerator lower bound at the lower-left corner
$(i/n,j/n)$ and bound the denominator above using $1-y\le1-i/n$ and
$z^2(1-z)\le((j+1)/n)^2(1-(j+1)/n)$ (as $z^2(1-z)$ increases on
$[1/4,1/2]$). Setting
\[
 \begin{gathered}
 d=4600j,\qquad a_1=(d-1219n+65i)_+,\qquad
 a_2=(d-1219n-1150i)_+,\\
 P_d(a)=1000d^7W(a/d),
 \end{gathered}
\]
exact integer arithmetic (implemented in \file{pair.py}) yields, in units
of $10^{-12}$,
\[
 \sum_{i,j}\left\lfloor
 \frac{10^{12}\cdot230jn\bigl\{P_d(a_1)-P_d(a_2)\bigr\}}
 {243\kappa(j+1)^2(n-j-1)(n-i)\,1000d^7}\right\rfloor
 =28\,002\,170\,077 .
\]
Hence the gain exceeds $0.028$, and subtracting it from \eqref{pairbase}
gives
\begin{equation}\label{pairend}
 C_{\rm pair}\le\frac{4+(3/50)^2-0.56145}{\kappa}-0.028<3.415.
\end{equation}
Since every prime pair $(p,p+h)$ counted in \eqref{pair} has
$p+h>x(\log x)^{-10}>z_2$ for large $x$, it is counted by
$S(\mathcal A,z_2)$; multiplying by $(\log N)^2$ establishes
Lemma~\ref{pairlemma}.\qed

\subsection{The ordinary sieve limit}\label{ordinaryproof}

To complete Appendix~\ref{pairapp}, we prove the linear-sieve limits
\eqref{rosse} for the set of all odd primes under our strict cubic test
inequalities, by comparing Buchstab's discrete recursion directly with
\eqref{sieve}.

Dropping the subscript $\mathcal P$, put
\[
 C=2\prod_{p>2}\left(1-\frac1{(p-1)^2}\right),\qquad
 E=e^{-\eul},\qquad W(x)=V(e^x),
\]
so that $xW(x)\to CE$ as $x\to\infty$ by Mertens' theorem. For
$y=\log D>0$, $x=\log z>0$ and $u=x/y$, define the normalized discrete and
continuous defects
\begin{align*}
 D_\pm(y,x)&=\pm\frac yC\bigl\{V^\pm(e^y,e^x)-W(x)\bigr\},\\
 d_+(u)&=\frac{E\bigl\{F_*(1/u)-1\bigr\}}{u},\qquad
 d_-(u)=\frac{E\bigl\{1-f_*(1/u)\bigr\}}{u} .
\end{align*}
Here $0<u\le1$ for the upper sign and $0<u\le1/2$ for the lower sign.
Notice first that in the upper case we may reduce to $0<u\le1/3$: when
$1/3\le u\le1$, the strict first-prime condition $p_1^3<e^y$ implies
$V^+(e^y,e^x)=V^+(e^y,e^{y/3})$. Hence, uniformly as $y\to\infty$,
\[
 D_+(y,x)-D_+(y,y/3)=E(3-1/u)+o(1)
                   =d_+(u)-d_+(1/3)+o(1).
\]

For $0<u\le1/3$ (upper sign) and $0<u\le1/2$ (lower sign), the largest
prime $p<e^x$ is unrestricted by the Rosser condition at $j=1$, so
classifying subsets by their largest prime and writing $r=\log p$ gives
the exact discrete recursion
\[
 D_\pm(y,x)=
 \sum_{2<p<e^x}\frac{g_0(p)}{1-r/y}\,D_\mp(y-r,r),
\]
whose continuous counterpart, obtained by integrating \eqref{sieve} from
$1/u$ to $\infty$, is
\[
 d_\pm(u)=\int_0^1
       d_\mp\mkern1.5mu\Bigl(\frac{ut}{1-ut}\Bigr)\,\frac{\dd t}{t(1-ut)} .
\]
Note that $d_\pm(u)=O(u^{-1}e^{-1/u})=o(u^3)$ as $u\downarrow0$.

Introduce the comparison functions
\[
 h_+(u)=\min(1,27u^3),\qquad h_-(u)=23u^3 ,
\]
and for $a\in\{d,h\}$ consider the kernels
\[
 K_\pm^a(u,t)=
 \frac{a_\mp\bigl(ut/(1-ut)\bigr)}{h_\pm(u)t(1-ut)}
\]
on the closed rectangles $[0,1/3]\times[0,1]$ (upper sign) and
$[0,1/2]\times[0,1]$ (lower sign). Both $K_\pm^d$ and $K_\pm^h$ extend
continuously to the entire closed rectangle (with $K_\pm^d(0,t)=0$).
Because $\sum_{2<p\le X}(\log p)/(p-1)=\log X+O(1)$, the discrete measures
$\sum_{2<p<e^x}g_0(p)\,(r/x)\,\delta_{r/x}$ converge weakly to Lebesgue
measure on $[0,1]$ as $x\to\infty$, and uniform continuity on the compact
rectangle renders the convergence against $K_\pm^d$ and $K_\pm^h$ uniform
in $u$. Both integrals $\int_0^1 K_\pm^h(u,t)\dd t$ are bounded above
by $0.98$, as the following estimates show.
\begin{itemize}
\item For the upper sign ($0\le u\le1/3$), the integral evaluates to
$23/(81(1-u)^3)\le23/24$.
\item For the lower sign, when $0\le u\le1/4$ it evaluates to
$9/(23(1-u)^3)\le64/69<1$; when $1/4\le u\le1/2$, splitting at
$v=1/(4u)$ (where the integrand is $27t^2/(23(1-ut)^4)$ on $[0,v]$ and at
most $16/(69u^2)$ on $[v,1]$, as $t(1-ut)$ increases there) bounds the
integral by
\[
 \frac{9v^3}{23(1-uv)^3}+\frac{16(1-v)}{69u^2}
 =\frac{16u/3-1}{23u^3}\le\frac{16384}{729\cdot23}<0.98 ,
\]
the maximum occurring at $u=9/32$.
\end{itemize}

Let $B(y)$ denote the supremum of $|D_\pm(y,x)-d_\pm(u)|/h_\pm(u)$ over
both admissible ranges $0<x\le y$ (upper) and $0<x\le y/2$ (lower). For
bounded $x$, all squarefree subsets of odd primes $<e^x$ are eventually
admitted as $y\to\infty$, so $D_\pm(y,x)=0$ while $d_\pm(u)/h_\pm(u)\to0$;
for bounded $y$, $B(y)$ is bounded because only finitely many primes
occur and $D_\pm(y,x)=0$ whenever $x\le\log3$. Subtracting the discrete
and continuous recursions therefore yields, for every $\epsilon>0$ and all
sufficiently large $y$,
\[
 B(y)\le\epsilon+0.99
           \sup_{y/2\le y'\le y-\log3} B(y')
\]
(using the reduction to $y/3$ and $h_+(u)=1$ when $u>1/3$). Taking
$\epsilon=1$ and inducting in steps of $\log3$ shows that $B(y)$ is
globally bounded; taking $\limsup_{y\to\infty}$ and letting
$\epsilon\downarrow0$ then gives $B(y)\to0$, which combined with
$xW(x)\to CE$ proves \eqref{rosse}.\qed

\section{The local factors}\label{localapp}

In this appendix we prove Lemma~\ref{loc}. Given any finite set of odd
primes, write $K=\prod p/(p-1)$ and let $D$ denote the proportion of
exponents $j$ (over a common period) admissible modulo all primes in the
set, so that the product $KD$ equals the local density \eqref{density}.
When a new odd prime $p$ is adjoined, its congruence condition
$a'\not\equiv2^j\pmod p$ deletes proportions $y_1,\ldots,y_p$ from $D$ for
the $p$ possible lifts $a'\bmod p$. Because each previously admissible
exponent is excluded by precisely one residue modulo $p$, we have
$\sum_{j=1}^p y_j=D$, while by the Chinese remainder theorem each lift
$a'\bmod p$ carries conditional probability $1/p$ given the earlier
residues. Both assertions of Lemma~\ref{loc} follow from analyzing this
finite conditioning tree.

\subsection{The initial mean}

We begin with the five primes $3,5,7,13,17$, whose product is $23205$ and
whose orders $o_p$ are $2,4,3,12,8$, with least common multiple $M=24$
(note that $11$, which has order $10$, is deferred to the subsequent
primes). For each residue $a\bmod 23205$, form the initial admissible
exponent set
\[
 S_a=\bigl\{1\le j\le24:(a-2^j,23205)=1\bigr\},
\]
and write $n_I=\#\{a\bmod23205:|S_a|=I\}$. For each $I$ with $n_I>0$ and
each divisor $g\mid M$, let $R_{I,g}$ denote the maximum number of
elements of $S_a$ falling into a single residue class modulo $g$, taken
over all $a$ with $|S_a|=I$; because shifting $j\mapsto j+k\pmod{24}$ maps
$S_a$ onto $S_{2^k a}$ without changing its cardinality, it suffices to
test the zero class modulo $g$. Direct enumeration over the $23205\cdot24$
pairs in \file{local.cpp} partitions $\Z/23205\Z$ into $21$ non-empty
strata, corresponding to $I\in\{1,\ldots,24\}\setminus\{11,17,23\}$; in
particular, $S_a$ is never empty.

Fix $I>0$, and let $x\in[0,1]$ denote the fraction of the original $I$
positions surviving after a subset of the remaining odd primes up to
$P_0=50000$ has been adjoined. If the next prime $p$ has order $k=o_p$ and
$g=(k,M)$, the relative fractions $y'_1,\ldots,y'_p$ deleted at this step
(measured as proportions of the initial $I$-element set) satisfy
\begin{equation}\label{kill}
 \sum_{j=1}^p y'_j=x,\qquad
 0\le y'_j\le\min\left\{x,\,\frac{gR_{I,g}}{kI}\right\},
\end{equation}
because a residue class modulo $k$ meets only one residue class modulo
$g$, and within each of the (at most $R_{I,g}$) initial positions in that
class it accounts for a fraction $g/k$, regardless of intermediate
deletions.

Choose mesh size $G=256$ and set $a=l/G$, where
$l=\lceil GgR_{I,g}/(kI)\rceil\in\{1,\ldots,G\}$. For any convex function
$F$ on $[0,1]$, bounding $y\mapsto F(x-y)$ on $[0,\min(a,x)]$ by its
secant chord and summing over $1\le j\le p$ via \eqref{kill} gives
\begin{equation}\label{chord}
 \frac1p\sum_{j=1}^p F(x-y'_j)
 \le F(x)+\frac1p\,\mathcal L_l F(x),\qquad
 \mathcal L_l F(x)=\max\Bigl(1,\frac xa\Bigr)\,
                   \bigl\{F\bigl((x-a)_+\bigr)-F(x)\bigr\},
\end{equation}
with equality $F(0)=F(0)$ at $x=0$. Since
$K_{\rm end}=\prod_{2<p\le P_0}p/(p-1)$ lies in $(9.639,9.640)$ by direct
multiplication, the terminal weight $(X+\lambda)^{-1}$ at $P_0$ is bounded
above by the convex function
\[
 T(x)=\frac1{\lambda+9.639\,Ix/M}.
\]
We propagate convex piecewise-linear upper bounds on the uniform mesh
$\{j/G:0\le j\le G\}$ backwards from $T(x)$ to $x=1$ (prior to adjoining
any prime outside $\{3,5,7,13,17\}$), ordering the primes separately for
each stratum $I$ (as the terminal survivor set does not depend on deletion
order) and initializing by majorizing $T$ at the mesh nodes.

\subhead{Grouping equal widths}
To avoid storing a new polygon after every prime, we group primes sharing
the same discrete step width $l$ and set
\[
 b_p=10^{-14}\bigl\lceil10^{14}/p\bigr\rceil,\qquad
 B=\sum_{p\ \text{in the group}} b_p .
\]
If $V$ and $W$ are convex mesh polygons at the start and end of a backward
pass across the group satisfying $W\ge V$ and
\[
 B\mathcal L_l F\le W-V\qquad(F\in\{V,W\}),
\]
then by linearity the same inequality holds for every convex combination
$F_s=V+(s/B)(W-V)$ ($0\le s\le B$). Inducting over the primes in the group
(where $s$ is the cumulative weight treated so far), whenever
$\mathcal L_l F_s(x)\ge0$ the increment $\frac1p\mathcal L_l F_s(x)$ in
\eqref{chord} is at most $b_p\mathcal L_l F_s(x)\le(b_p/B)(W(x)-V(x))$,
while whenever $\mathcal L_l F_s(x)<0$ the monotonicity $V\le W$ gives
$F_s(x)+\frac1p\mathcal L_l F_s(x)\le F_s(x)\le F_{s+b_p}(x)$; thus $W$ is
a valid upper bound after the entire group (for a singleton group only
$F=V$ needs to be checked).

Writing $f_j=F(j/G)$ and $q_j=f_{(j-l)_+}-f_j$, the function
$\mathcal L_l F(x)$ on $[j/G,(j+1)/G]$ is affine when $j<l$, whereas for
$j\ge l$ its excess at $x=(j+u)/G$ ($0\le u\le1$) over the chord joining
its endpoint values is $u(1-u)(q_j-q_{j+1})/l\le(q_j-q_{j+1})_+/(4l)$. It
therefore suffices to verify at both endpoints $k\in\{j,j+1\}$ of every
mesh cell that
\[
 B\bigl\{4\max(k,l)q_k+\1_{j\ge l}(q_j-q_{j+1})_+\bigr\}
 \le 4l\bigl\{W(k/G)-V(k/G)\bigr\},
\]
which, along with convexity and the terminal node bounds $V(j/G)\ge T(j/G)$, reduces
entirely to exact integer inequalities upon clearing denominators. In
\file{local.cpp}, primes are processed backwards by increasing $l$ (and
decreasing $p$ within ties), starting a new group whenever adding the next
prime would push $B$ past $1/100$ (with any single prime having $b_p>1/100$
forming its own group); this produces $2550$ groups across the $21$
strata, with ordinates in units of $10^{-14}$. Weighting the resulting
bounds at $x=1$ by $n_I/23205$ yields
\begin{equation}\label{inverse}
 \E_0\frac1{X+\lambda}\le1.40788461654407<1.408 .
\end{equation}

\subsection{The remaining primes}

To establish the variance bound \eqref{variance}, adjoin the odd primes
$p>P_0$ up to $Y$ one by one in increasing order. Set
$K_p=\prod_{2<\ell\le p,\,\ell\ {\rm prime}}\ell/(\ell-1)$, and let
$X_-$ and $X_+$ denote the local
densities immediately before and after adjoining $p$. Conditionally on all
residues at primes $<p$, if $D$ is the admissible proportion before $p$
and $y$ is the proportion deleted at $p$, we have
\[
 X_-=K_p\left(1-\frac1p\right)D,\qquad X_+=K_p(D-y),\qquad
 \E y=\frac Dp,\qquad 0\le y\le\frac1{o_p} ,
\]
whence $\E y^2\le(1/o_p)\E y=D/(po_p)$ and therefore
\begin{equation}\label{onestep}
 \E X_+=X_-,\qquad
 \E (X_+-X_-)^2\le K_p^2\frac{D}{p o_p}
                  =\frac{K_p}{(p-1)o_p}X_- .
\end{equation}
Conditioned on a fixed residue class $a\bmod q_0$, these successive
martingale increments $X_+-X_-$ are pairwise orthogonal, and each $X_-$
has conditional expectation $X(a)$. Summing \eqref{onestep} over
$P_0<p\le Y$ bounds the left-hand side of \eqref{variance} by
\[
 X(a)\sum_{p>P_0}\frac{K_p}{(p-1)o_p},
\]
without any independence assumption across distinct exponents.

\subsection{An elementary bound for the tail}

Extend $K_n=\prod_{2<p\le n}p/(p-1)$ to all integers $n\ge3$, and set
$Y_0=P_0+2^{25}=33604432$. Exact integer computation over
$P_0<p\le Y_0$ in \file{local.cpp} gives
\begin{equation}\label{finiteorders}
 K_{Y_0}\le15.43489318324016<15.5,\qquad
 \sum_{P_0<p\le Y_0}\frac{K_p}{(p-1)o_p}\le0.00018212922994 .
\end{equation}
Specifically, after sieving up to $Y_0$, each order $o_p$ is certified by
initializing $e=p-1$, dividing out prime factors $q\mid e$ whenever
$2^{e/q}\equiv1\pmod p$, and verifying $2^e\equiv1\pmod p$ together with
$2^{e/q}\not\equiv1\pmod p$ for all primes $q\mid e$. Starting from
$K_{P_0}\le9.640$, the range $(P_0,Y_0]$ is partitioned into $2048$ blocks
of length $2^{14}$. Within each block $K$ is updated to
$\lceil 10^{14}(K+K/(p-1))\rceil\cdot10^{-14}$ at each prime. Its value at
the right endpoint bounds all $K_p$ in that block. Each summand in
\eqref{finiteorders}, calculated with this upper bound, is rounded
upwards to a multiple of $10^{-14}$. The checkpoints are recorded in
\file{local.txt}. In Lean the order tests use the prime factorization of
the proposed $e$. A bit mask verifies that each integer of the block is
either listed or divisible by an integer in $[2,5800]$.

To bound the infinite tail beyond $Y_0$ by elementary means, consider for
$n\ge2$ the sum $T_0(n)=\sum_{p\le n}(\log p)/(p-1)$ (including $p=2$). We
first verify that
\[
 \log n-1\le T_0(n)\le\log n+3.4 .
\]
Indeed, $\lfloor n/p\rfloor\le v_p(n!)\le n/(p-1)$ gives the lower bound
via $\log n!\ge n\log n-n$, while combining $\log n!\le n\log n$ with
Chebyshev's bound $\vartheta(n)=\sum_{p\le n}\log p\le n\log4<1.4n$ yields
\[
 \sum_{p\le n}\frac{\log p}p
 \le\frac{\log n!+\vartheta(n)}n\le\log n+1.4,
\]
and adding the telescoping bound $\sum_{p\le n}(\log p)/(p(p-1))\le2$
(which follows from $\log(j+1)/(j(j+1))\le(2+\log j)/j-(2+\log(j+1))/(j+1)$
for $j\ge1$, as $(j+1)\log(1+1/j)\le2$) gives the upper bound. Next,
induction on $n\ge Y_0$ shows that
\[
 K_n\le 1.2\bigl\{T_0(n)-3.4\bigr\}\le1.2\log n:
\]
at $n=Y_0$ this holds by \eqref{finiteorders} since
$1.2(\log Y_0-4.4)>1.2(25\log2-4.4)>15.5>K_{Y_0}$, and when $n+1=p$ is
prime we have $K_p-K_{p-1}=K_{p-1}/(p-1)\le1.2(\log p)/(p-1)$.

Now observe that $\prod_{o_p=k}p$ divides $2^k-1$ for every $k\ge1$, so for
any $a>0$ and $n\ge1$, separating orders $k<a$ from $k\ge a$ gives
\[
 a A(n):=a\sum_{2<p\le n}\frac{\log p}{o_p}
 \le\vartheta(n)+(\log2)\sum_{1\le k\le a}(a-k)
 \le1.4n+\tfrac12 a^2\log2 .
\]
Choosing $a=2\sqrt n$ yields $A(n)\le(0.7+\log2)\sqrt n\le1.4\sqrt n$.
Applying partial summation for $M\ge Y_0$ together with
$\sqrt j(1/j-1/(j+1))\le2(1/\sqrt j-1/\sqrt{j+1})$, we obtain
\[
 \sum_{Y_0<p\le M}\frac{\log p}{p\,o_p}
 \le\frac{A(M)}M+2.8\left(\frac1{\sqrt{Y_0}}-\frac1{\sqrt M}\right)
 \le\frac{2.8}{\sqrt{Y_0}}.
\]
Since $1.2p/(p-1)\le1.201$ for $p>Y_0$ and $\sqrt{Y_0}>5792$, the tail
beyond $Y_0$ is at most $1.201\cdot2.8/5792<0.00059$. Combining this with
\eqref{finiteorders} gives
\begin{equation}\label{ordertotal}
 \sum_{p>P_0}\frac{K_p}{(p-1)o_p}\le0.00077212922994<\tau_0 ,
\end{equation}
which together with \eqref{onestep} and \eqref{inverse} completes the
proof of Lemma~\ref{loc}.\qed

\section{The computation of the two quadratic means}\label{quadapp}

Each of the $104$ rows of \file{scores.txt} specifies integers
\[
 M,\ T_*,\ Y_*,\ 100f,\ C_0,\ldots,C_{H-1},
 \qquad M=800,\quad T_*=Mt,\quad Y_*=122,\quad H=\frac{M+T_*}{2},
\]
defining the step function $c_*(x)=2^{-22}C_j$ on $[j/M,(j+1)/M)$ for
$0\le j<H$, and $c_*(x)=0$ elsewhere (so the empty subset in \eqref{score}
uses $c_*(0)=2^{-22}C_0$). The certified upper bounds $D_i,G_i$ entering
\eqref{upperrow} are the final two integers in row $i$ of
\file{integrals.txt}, scaled by $10^{-10}$. Across the $104$ rows, the
$26$ rows having $f<1$ also require a lower bound for $\av{s^2}{Y_*/M}$ in
\eqref{complement}, giving $130$ section integrals in total.

\subsection{Reduction to three dimensions}

Fix $c_*$, and let $\tau=T_*/M=t$ (or $\tau=Y_*/M$ when $f<1$, so
$\tau\ge t$ in both cases). On $[0,\infty)$, introduce the cut logarithmic
measure and its signed exponential convolutions
\[
 L_\tau(\dd x)=\1_{x\ge\tau}\frac{\dd x}{x},\qquad
 R_\sigma=\delta_0+\sum_{k\ge1}\frac{\sigma^k}{k!}L_\tau^{*k}
         =\delta_0+f_\sigma(x)\dd x\qquad(\sigma=\pm1),
\]
where $*$ denotes additive convolution of measures on $[0,\infty)$ (note
that the series is finite on every bounded interval). Because
multiplication by $x$ distributes as a derivation over additive
convolutions and $xL_\tau(\dd x)=\1_{x\ge\tau}\dd x$, the densities
$f_\sigma$ satisfy the delay integral equation
\begin{equation}\label{dde}
 f_\sigma(x)=0\quad(0<x<\tau),\qquad
 x f_\sigma(x)=\sigma\left(1+\int_0^{x-\tau}f_\sigma(u)\dd u\right)
                    \quad(x\ge\tau).
\end{equation}
Define the collapsed four-component functional
\begin{equation}\label{gram}
 J_\tau=\int_{s+x+y+z=1} c_*(s+x)\,c_*(s+y)\,
         R_+(\dd s)\,R_-(\dd x)\,R_-(\dd y)\,R_+(\dd z),
\end{equation}
interpreted by expanding each of the four factors $R_\pm$ into its atom
$\delta_0$ plus its Lebesgue density $f_\pm$ (omitting the purely atomic
term $\delta_0^{\otimes4}$, which does not meet $s+x+y+z=1$) and
eliminating the last active continuous variable via $s+x+y+z=1$.

To connect $J_\tau$ with $\av{s(T)^2}{\tau}$, expand the square of the
subset sum in \eqref{score}: each pair of subsets $(J_1,J_2)$ partitions
$\{1,\ldots,k\}$ into four disjoint classes (indices in $J_1\cap J_2$,
$J_1\setminus J_2$, $J_2\setminus J_1$ and $(J_1\cup J_2)^{\mathrm c}$), with
coordinate sums $s,x,y,z$, respectively, sign $(-1)$ on each element of
the two middle classes, and multinomial weight converting $1/k!$ into the
product of the four reciprocal class factorials. Inserting
$1=x_1+\cdots+x_k$ into the integrand of \eqref{sectionmeasure} marks one
coordinate at a time, cancelling its $1/x_j$ factor and converting $1/k!$
to $1/(k-1)!$ across the $k$ choices; when the marked coordinate belongs to
the class of sum $s$, its value is fixed by the remaining coordinates and
integrating out the unmarked members of that class yields
$\sigma R_\sigma([0,s-\tau])=sf_\sigma(s)$ for $s\ge\tau$ (and $0$
otherwise). Summing this identity over the four classes reconstructs
$s+x+y+z=1$ times the integrand of \eqref{gram}. Finally, at $k=1$
($T=(1)$), the subset sum in \eqref{score} equals $c_*(0)-c_*(1)=c_*(0)$
because $h<1$, so $\1_{k=1}$ and the cross term contribute $1-2c_*(0)$,
yielding the exact identity
\begin{equation}\label{gramresult}
 \av{s(T)^2}{\tau}=1-2c_*(0)+J_\tau .
\end{equation}
Since at least one of the four variables in \eqref{gram} is eliminated by
$s+x+y+z=1$, every term of $J_\tau$ has dimension at most three.

\subsection{The densities}

Equation \eqref{dde} enjoys an elementary $L^\infty$-stability bound.
Put $m_0=M\tau\in\Z_{\ge60}$ and $B=M/m_0=\tau^{-1}$; inducting in steps
of $\tau$ gives $|f_\sigma(x)|\le B$ for all $x>0$, since
$1+B(x-\tau)=Bx$. On each mesh interval $x=(j+u)/M$ ($m_0\le j<M$,
$0\le u\le1$), we approximate $f_\sigma((j+u)/M)$ by a degree-five
polynomial
\[
 A_j(u)=\sum_{k=0}^5 a_{j,k}(2u-1)^k
\]
(with $A_j\equiv0$ for $0\le j<m_0$). The script \file{rough.py} constructs
$a_{j,k}\in2^{-56}\Z$ by cancelling the Taylor residual through degree
five, verifies $|a_{j,k}|\le B/(2m_0)^k$, and checks by exact integer
arithmetic (after multiplying by $120\cdot2^{56}$) that the degree-six
residual polynomial
\[
 (j+u)A_j(u)-\sigma\Biggl\{
 M+\sum_{0\le i<j-m_0}\int_0^1 A_i(v)\dd v
                +\int_0^u A_{j-m_0}(v)\dd v\Biggr\}
\]
has $\ell^1$-coefficient sum in powers of $2u-1$ at most $m_0 E$, where
$E=2^{-29}$. Inducting across cells $j\ge m_0$ then immediately gives
$(j+u)|f_\sigma((j+u)/M)-A_j(u)|\le m_0 E+(j-m_0+u)E=(j+u)E$, so
\[
 \bigl|f_\sigma\bigl((j+u)/M\bigr)-A_j(u)\bigr|\le E\qquad(m_0\le j<M,\ 0\le u\le1)
\]
(taking right limits at the jump $x=\tau$). Node evaluations passed to
\file{rough.cpp} are rounded to the nearest multiple of $2^{-23}$.

\subsection{Subdivision and quadrature}

Let $1\le l\le4$ denote the number of active continuous variables in a
component of \eqref{gram}. When $l=1$, because $c_*(1)=0$, only the
term $z=1$ survives, contributing $c_*(0)^2 f_+(1)$. For $2\le l\le4$,
write the active variables as $(i_j+r_j)/M$ with integers $i_j\ge m_0$ and
$0\le r_j\le1$; up to Lebesgue null sets, $s+x+y+z=1$ partitions into
cells with
\[
 \sum_{j=1}^l r_j=m\in\{1,\ldots,l-1\},\qquad \sum_{j=1}^l i_j=M-m .
\]
When $m=1$ or $m=l-1$, the section $\sum r_j=m$ in $[0,1]^l$ is a single
$(l-1)$-simplex with $\{0,1\}$-vertices, whereas in the remaining case
$l=4,m=2$ it is a regular octahedron: the affine map
\[
 r\longmapsto(r_s+r_x-1,\,r_s+r_y-1,\,r_s+r_z-1)
\]
sends its six vertices to $\pm e_1,\pm e_2,\pm e_3$, and bisecting along
the first two new coordinates partitions the octahedron into four
tetrahedra. Because those two coordinates track whether $r_s+r_x$ and
$r_s+r_y$ exceed $1$ (and in the simplex cases $m=1,l-1$ these comparisons
are already constant on the interior), both step factors $c_*(s+x)$ and
$c_*(s+y)$ are constant on every open simplex, and each simplex has
Euclidean volume $1/((l-1)!\,M^{l-1})$ after eliminating the final active
coordinate.

To integrate the product of $l$ degree-five polynomials over each simplex,
we employ a symmetric degree-five cubature rule: for $i\in\{0,1,2\}$, let
$\alpha=(\alpha_1,\ldots,\alpha_l)$ range over all non-negative integer
tuples with $\sum_{j=1}^l\alpha_j=2-i$, placing a node at barycentric
coordinates and weight
\[
 \frac{2\alpha_j+1}{l+4-2i}\quad(1\le j\le l),\qquad
 \frac{(-1)^i\,(l-1)!\,(l+4-2i)^5}{16\,i!\,(l+4-i)!}.
\]
Exactness for all polynomials of total degree $\le5$ is verified directly
against the simplex monomial averages $(l-1)!\,\prod m_j!/(l-1+\sum m_j)!$;
for $l=2,3,4$ the $\ell^1$-norm $L_1$ of the rule weights equals
$47/15$, $817/192$ and $197/35$, with common weight denominators
$D_l=120,5760,420$, respectively. For $l=1$ the nodes coincide.
Combining their weights gives $L_1=D_1=1$.

In centred cell coordinates $2r_j-1$, the product of the $l$ polynomials
$A_{i_j}(r_j)$ has at most $6^l\le\binom{2l+5}{6}$ monomials, and every
monomial of total degree $\ge6$ is bounded in modulus by
$B^l/(2m_0)^6$, so the degree-$\ge6$ tail has uniform bound
$R_l=\binom{2l+5}{6}B^l/(2m_0)^6$ for $l\ge2$, with $R_1=0$.
This contributes at most $(1+L_1)R_l$ to the cubature error. Write
$P_l(t)=(B+t)^l-B^l$. Replacing the exact densities by the polynomials
costs at most $P_l(E)$ in the average, and rounding the polynomial
values at the nodes costs at most
$L_1\{P_l(E+2^{-24})-P_l(E)\}$. Their sum is bounded by
$L_1P_l(2^{-23})$, since $L_1\ge1$ and $E+2^{-24}<2^{-23}$.
The four $2^{23}$-scaled factors (padding $4-l$ inactive slots by
$2^{23}$) are multiplied by the integer cubature weights and summed.
Rounding the result to the nearest multiple of $2^{70}$ and shifting
right by $70$ bits leaves scale $2^{22}D_l$. Thus the error in the
computed simplex average of the density product is at most
\begin{equation}\label{quader}
 (1+L_1)R_l+
 L_1\bigl\{(\tau^{-1}+2^{-23})^l-\tau^{-l}\bigr\}
       +\frac1{2\cdot2^{22}D_l}.
\end{equation}
Multiplying \eqref{quader} by $|c_*(s+x)\,c_*(s+y)|$ and the simplex volume
and summing across all simplices yields rigorous two-sided enclosures for
\eqref{gramresult} (using the lower enclosure for $\av{s^2}{Y_*/M}$ in
\eqref{complement}), after which $D_i$ and $G_i$ are rounded upwards to
multiples of $10^{-10}$. Because the four $2^{23}$-scaled integers have
modulus $<2^{27}$ (with $2^{23}$ in padded slots) and the integer rule
weights sum in modulus to at most $24510$ ($l=3$) or $2364$ ($l=4$), each
unshifted numerator is $<2^{120}$ and each shifted numerator is
$\le2^{50}$; multiplied by two $2^{22}$-scaled $c_*$ integers ($\le2^{23}$)
and summed over fewer than $2^{31}$ simplices, all accumulations fit
comfortably inside signed $128$-bit integers, while outer error sums use
exact arbitrary-precision rationals.

\subhead{The calculation in Lean}
In \file{Cubature.lean} and \file{SectionBounds.lean}, the independent Lean
kernel verification uses the same scores, simplex decomposition, degree-five rule and bounds $D_i,G_i$, rounding powers of $2u-1$ down in
units of $2^{-40}$ and node values to the nearest multiple of $2^{-26}$
without intermediate bit-shifting. Since $\sum_{k=0}^5|a_{j,k}|\le15$,
each node sample has total error at most
$2^{-29}+15\cdot2^{-40}+2^{-27}<2^{-26}$, and for $2\le l\le4$ (with
$m_0\ge60$, $3\le B\le14$ and $1+L_1<7$) the simplex average error is
bounded by
\[
  7\Bigl\{l\,2^{-26}(5B/4)^{l-1}+
              6^l B^l/120^6\Bigr\}\le l\,2^{-22}B^{l-1},
\]
while for $l=1$ it is at most $2^{-29}+2^{-26}<2^{-22}$.

\section{Verification of the numerical inequalities}\label{verifyapp}

To conclude, we document the exact rational and integer algorithms
certifying \eqref{witness}, \eqref{sumU} and \eqref{sumD}. The two primary
certificate inputs \file{masks.txt} and \file{scores.txt} reside in
\file{cert} in the accompanying repository, and the reference outputs
(including
\file{integrals.txt} and \file{local.txt}) reside in
\file{cert/results}.

\subsection{Elementary functions}

In the standalone integer verifiers we work at scale $U=2^{110}$. Cosines
of dyadic rational multiples of $\pi$ are enclosed via symmetry and the
half-angle recursion $\cos(x/2)=\sqrt{(1+\cos x)/2}$ ($0\le x\le\pi$),
using the floor integer square root for lower bounds and adding $1$ unit
for upper bounds. Any positive rational is written as $2^e v$ with
$1\le v\le2$ and $a=(v-1)/(v+1)\in[0,1/3]$, so that
\[
 \log v=2\sum_{j=0}^{39}\frac{a^{2j+1}}{2j+1}+R,\qquad
 0\le R\le \frac{2\cdot3^{-81}}{81(1-1/9)}<U^{-1}.
\]
Propagating powers of $a$ by multiplying by the exact rational $a^2$ and
rounding down in units of $U^{-1}$ incurs less than $9/8$ units per power
and less than $1$ additional unit on division by $2j+1$, so adding $256$
units to the accumulated lower bound furnishes a rigorous upper bound (used
for $\log2$ as well, according to the sign of $e$). In
\file{MaskTests.lean}, logarithms on $1\le p/q\le3$ instead put
$a=(p-q)/(p+q)\le1/2$, sum $24$ terms over the common denominator
$47!\,(p+q)^{47}$, and use $2a^{49}/(1-a^2)<10^{-14}$ to enclose the value
within two units on the $10^{-14}$ mesh.

For the lower bound $e^{-\eul}>0.56145$ used in \eqref{pairbase}, observe
that $H_n-\log n-1/(2n+1)$ decreases monotonically to $\eul$ because
\[
 \frac1{n+1}+\frac1{2n+1}-\frac1{2n+3}
 \le\frac2{2n+1}<\log\Bigl(1+\frac1n\Bigr).
\]
At $n=128$ we have $H_{128}\le5.4331471$ and hence
$\eul\le H_{128}-7\log2-1/257<0.57723$, so $\log2-\eul>0.115917$ and
\[
 2e^{-\eul}=e^{\log2-\eul}>\sum_{j=0}^{5}\frac{0.115917^j}{j!}
   >1.1229,\qquad e^{-\eul}>0.56145 .
\]

\subsection{Exponential moments}

In \eqref{exp}, the symmetry $(\theta,x)\mapsto(\pi-\theta,-x)$ reduces
$-2\le s<0$ to $0<s\le2$, while $P_\theta(0)=0$. For $0<s\le2$, writing
$w=(s/2)e^{-i\theta}e(x)$ gives $\exp(s\phi_\theta(x))=\exp(w)\,\exp(\bar w)$;
truncating both exponential series at degree $20$ and grouping terms by the
index difference $m$ (\file{pressure.py}) produces the trigonometric
coefficients
\[
 V_m=e^{-im\theta}\sum_{k=0}^{20-m}
      \frac{(s/2)^{2k+m}}{k!\,(k+m)!}\quad(0\le m\le20),\qquad
 V_{-m}=\overline{V_m},
\]
with omitted high-degree terms bounded in $\ell^1$ by
$\sum_{k\ge21}2^k/k!\le 8\cdot2^{21}/21!$. Approximating the real and
imaginary parts of $V_m$ by multiples $\widetilde V_m$ of $2^{-50}$ (verified
against both endpoints of the cosine/sine enclosures to lie within
$6\cdot2^{-50}$ per coordinate, hence within $9\cdot2^{-50}$ in complex
modulus across all $41$ frequencies) yields a trigonometric polynomial
approximating $\exp(s\phi_\theta(x))$ to uniform accuracy
\[
 \ep_0=\frac{8\cdot2^{21}}{21!}+9\cdot41\cdot2^{-50}.
\]

Given a real trigonometric polynomial $f(x)=\sum_{|j|\le10}v_j\,e(jx)$ with
$v_0=1$ and $v_{-j}=\overline{v_j}$ (obtained by at most $48$ power
iterations of the truncated operator rounded to $2^{-50}$), define
\[
 m_f=1-2\sum_{j=1}^{10}|v_j|,\qquad
 g_k=\sum_{j=-10}^{10}\widetilde V_{2k-j}v_j\quad(0\le k\le15).
\]
Only the final candidate $f$ enters the proof: we verify $m_f>0.01$, which
implies $m_f\le f(x)<2$ and $1\le f(x)/m_f\le200$. Because the doubling
average in $T$ annihilates odd frequencies and halves even frequencies
$2k\mapsto k$, the coefficients $g_k$ (and $\overline{g_k}$) approximate
$Tf$ to uniform error at most $2\ep_0$; subtracting $g_0 f$ cancels the
zero mode and gives
\[
 \sup_{x\in\T}\frac{Tf(x)}{f(x)}
 \le g_0+\frac{2\ep_0+2\sum_{k=1}^{15}|g_k-g_0v_k|}{m_f}
\]
(with $v_k=0$ for $k>10$). Rounding an upper bound for the logarithm of
the right-hand side upwards to $10^{-10}\Z$ produces $P_\theta(s)$ (in
Lean, the ratio upper bound is compared directly against the non-negative
truncated series $\sum_{j=0}^{24}P_\theta(s)^j/j!\le\exp(P_\theta(s))$,
avoiding logarithms altogether).

\subsection{The polynomials of Section \ref{polys}}

Each of the $104\cdot65$ lines of \file{masks.txt} records integers
\[
 800t,\quad10^6r,\quad j,\quad
 10^{10}c,\quad10^{10}d,\quad10^{10}a_2,\ldots,10^{10}a_{18}
\]
for $\theta=j\pi/64$ ($0\le j\le64$), from which $a_1$ and $\beta$ are
determined via \eqref{beta}. Both $V_0''$ and $W_0$ in \eqref{bern} have
degree at most $16$; on each half-interval $y=\sigma u$ ($\sigma=\pm1$,
$0\le u\le1$), writing $u^i=u^i(u+(1-u))^{16-i}$ expands $\sum_{i=0}^{16}v_i y^i$
in the Bernstein basis $u^k(1-u)^{16-k}$ with coefficients
\[
 \sum_{i\le k}\binom{16-i}{k-i}\sigma^i v_i ,
\]
all of which are checked to be strictly positive in every row.

To certify the exterior monotonicity and tangent majorization of $U(x)$,
fix $\sigma\in\{1,-1\}$, put $B_j=\sigma^j a_j$, and define
\[
 E_l=\sum_{j=l+1}^{18} jB_j,\qquad
 D=\sum_{l=0}^{17}E_l=\sum_{j=1}^{18}j^2B_j,\qquad
 S(u)=\sum_{l=0}^{17} E_l u^l ,
\]
noting that $E_0=2\beta$ by \eqref{beta}. Parameterizing the exterior ray
by $x=c+\sigma dY(u)$ with $Y(u)=(u+u^{-1})/2$ and $0<u\le1$, we have
$V(u):=U(c+\sigma dY(u))=-2\beta\log u+\sum_{j=1}^{18}B_j u^j$. Direct
integer arithmetic verifies in every row that
\[
 E_0+\sum_{l=1}^{17}\min(E_l,0)\ge0,\qquad
 D+2\sum_{l=0}^{17}l\min(E_l,0)\ge0 .
\]
The first inequality implies $S(u)\ge0$ on $(0,1]$, whence
$V'(u)=-(1-u)S(u)/u\le0$ (proving in particular for $\sigma=1$ that $U(x)$
is non-decreasing on $[c+d,\infty)$), while the second implies
$2uS(u)\le(1+u)D$ (via $0\le u(1-u^l)\le l(1-u)$), whence
\[
 \frac{\mathrm d}{\mathrm du}\bigl\{V(u)-D\bigl(Y(u)-1\bigr)\bigr\}
     =\frac{1-u}{2u^2}\bigl\{(1+u)D-2uS(u)\bigr\}\ge0 ,
\]
giving $V(u)\le V(1)+D(Y(u)-1)$, whose $x$-slope $\sigma D/d$ matches the
interior endpoint derivative $V_0'(\sigma)/d$ since
$T_j'(\sigma)=\sigma^{j-1}j^2$.

To upper-bound $\max_{[-1,1]}(U-I_\theta)$, we first check that the first
differences of $P_\theta(k/100)$ strictly increase with $k$, so the
piecewise-linear convex function $I_\theta$ has breakpoints at
$100\{P_\theta((k+1)/100)-P_\theta(k/100)\}$. On $[c-d,c+d]$,
$U-I_\theta$ is convex between breakpoints. We thus test both endpoints
and every interior breakpoint. On the ray starting at $x_\sigma=c+\sigma d$
and extending in direction $\sigma$, choose a grid slope $s$ satisfying
$\sigma s\ge\sigma U'(x_\sigma)$, as verified in each row. Since
$I_\theta(x)\ge sx-P_\theta(s)$, the tangent bound gives
\[
 U(x)-I_\theta(x)
 \le U(x_\sigma)-s x_\sigma+P_\theta(s)
       +(U'(x_\sigma)-s)(x-x_\sigma)
 \le U(x_\sigma)-s x_\sigma+P_\theta(s).
\]
We include these two upper bounds in the maximum. The chosen line need
not attain $I_\theta(x_\sigma)$.

Finally, to lower-bound $U(h_\theta)$, we round a lower enclosure for
$(h_\theta-c)/d$ down to the $2^{-110}$ mesh, verify that the rounded value
$y$ exceeds $1$, and round $u_+=y+\sqrt{y^2-1}>1$ down on the same mesh.
By right-monotonicity of $U$, evaluating
\[
 2\beta\log u_++\sum_{j=1}^{18}a_j u_+^{-j}
\]
via Horner's rule (multiplying at each step by the exact positive rational
$u_+^{-1}$ and flooring on the $2^{-110}$ mesh, which preserves lower
bounds regardless of the signs of $a_j$) furnishes a rigorous lower bound
for $U(h_\theta)$ (in Lean, exhibiting a rational witness $1<u_+\le3$ on
the $10^{-14}$ mesh with $(u_++u_+^{-1})/2\le(h_\theta-c)/d$ achieves the
same reduction without square roots). Combining this with interval bounds
for $\mathcal H(\beta)$ confirms that both margins
$J_\theta/\log2-t$ and $(J_\theta-\mathcal H(\beta))/\log2+t$ are at least
$\Delta=9791\cdot10^{-9}$ across all $104\cdot65$ entries, proving
\eqref{witness}.

\subsection{The final summation}

To compute the certified upper bounds $\cU^+(y)$ in \eqref{upperrow}, set
\[
 U_*(s)=\tfrac12 e^{-\eul}s F_*(s),\qquad
 V_*(s)=\tfrac12 e^{-\eul}s f_*(s),
\]
so that $U_*(s)=1$ and $V_*(s)=0$ on $[1,2]$, while $(s-1)U_*'(s)=V_*(s-1)$
and $(s-1)V_*'(s)=U_*(s-1)$ for $s>2$ by \eqref{sieve}. On each unit
interval $[j,j+1]$ ($1\le j\le6$), writing $x=j+1-s\in[0,1]$, we construct
degree-$16$ polynomial upper bounds $P_j(x)\ge U_*(s)$ and
$Q_j(x)\ge V_*(s)$ with coefficients in $10^{-12}\Z$, starting from
$P_1=1$, $Q_1=0$. By backward integration from $s=j$ ($x=1$), it suffices
to verify for each $j\ge2$ that
\[
 P_j(1)=P_{j-1}(0),\qquad
 -(j-x)P_j'(x)-Q_{j-1}(x)\ge0\quad(0\le x\le1),
\]
together with the symmetric pair of conditions interchanging $P$ and $Q$;
non-negativity of a polynomial $R(x)=\sum_{k=0}^n r_k x^k$ on $[0,1]$ is
certified by checking that all partial sums $S_k=\sum_{i=0}^k r_i$ are
non-negative, via Abel's identity
$R(x)=(1-x)\sum_{k=0}^{n-1}S_k x^k+S_n x^n$. Concretely, in \file{sieve.py}
($n=16$, integer units of $10^{-12}$), writing $a_k$ for the integer
coefficients of $P_j$ and $b_k$ for those of $Q_{j-1}$ and setting
$d_{-1}=0$, we define recursively for $0\le k<n$:
\[
 h_k=\left\lceil
       \frac{b_k+d_{k-1}}{(k+1)(j-\1_{k=n-1})}
       \right\rceil,\qquad
 a_{k+1}=-h_k,\qquad d_k=(k+1)h_k
\]
(replacing $h_{n-1}$ by $\max(h_{n-1},0)$), fix $a_0$ from
$P_j(1)=P_{j-1}(0)$, and construct $Q_j$ symmetrically. Since
$\cU(y)=4U_*(1/(2y))$, rounding $4P_j(j+1-s)$ ($s=1/(2y)$,
$j=\lfloor s\rfloor$) upwards to $10^{-12}\Z$ yields $\cU^+(y)$. Finally,
\file{verify.py} confirms strict monotonicity of $r_i$ and evaluates the
exact rational sums \eqref{sumU} and \eqref{sumD} with
$10^6 r_{105}=1024000$.

\par\bigskip\noindent
\begin{minipage}{\linewidth}
\small
\textit{Reproduction.}\enspace
From the root of \github{AolinHAN/Linnik-Goldbach-K3},
run the following commands.
\begin{center}
\begin{tabular}{@{}l@{}}
 \verb|python3 -B cert/run.py --sanitize|\\
 \verb|python3 -B cert/data.py|
\end{tabular}
\end{center}
The first script (requiring Python~3.9+ and a C++20 compiler with signed
128-bit integer support) regenerates all five certificate outputs from
\file{masks.txt} and \file{scores.txt} in a clean temporary directory and
verifies byte-for-byte agreement with \file{cert/results}. The second
script checks consistency against the seven Lean data modules. When it
finds the TeX source in \file{../Paper/} or in the parent directory (or
when the path is given via \file{-\kern0pt-paper}), it also verifies the
rounded entries of Table~\ref{tab} and equations \eqref{sumU}--\eqref{sumD}.
The Lean kernel checks the integer witnesses for the proof independently
of the two scripts.
\end{minipage}\par


\end{document}